\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,patterns,patterns.meta,shapes.geometric,fit,calc}
\usepackage{xcolor}
\usepackage{fancyvrb}
\usepackage{newunicodechar}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue]{hyperref}

\definecolor{navy}{RGB}{18,52,102}
\definecolor{slate}{RGB}{65,78,94}
\definecolor{newgreen}{RGB}{18,120,66}
\definecolor{priorgreen}{RGB}{170,218,186}
\definecolor{failred}{RGB}{185,40,42}
\definecolor{gold}{RGB}{178,124,14}

\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{{}^1}}
\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{ᴴ}{\ensuremath{{}^{\mathsf{H}}}}
\newunicodechar{ᵥ}{\ensuremath{{}_v}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\|}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\newunicodechar{⁻}{\ensuremath{{}^-}}
\newunicodechar{₀}{\ensuremath{{}_0}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{∧}{\ensuremath{\land}}
\newunicodechar{∨}{\ensuremath{\lor}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{≠}{\ensuremath{\neq}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Qbar}{\overline{\mathbb{Q}}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}

\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}

\newcommand{\cX}{\mathcal{X}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\fg}{\mathfrak{g}}
\newcommand{\fh}{\mathfrak{h}}
\newcommand{\fk}{\mathfrak{k}}

\newcommand{\fn}{\mathfrak{n}}
\newcommand{\fp}{\mathfrak{p}}

\newcommand{\fr}{\mathfrak{r}}
\newcommand{\fz}{\mathfrak{z}}

\DeclareMathOperator{\ad}{ad}
\DeclareMathOperator{\Ad}{Ad}

\DeclareMathOperator{\ack}{ack}
\DeclareMathOperator{\Alg}{Alg}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\comp}{comp}
\DeclareMathOperator{\cone}{cone}
\DeclareMathOperator{\defect}{defect}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\Disc}{Disc}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\GO}{GO}

\DeclareMathOperator{\Hg}{Hg}
\DeclareMathOperator{\HL}{HL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Mon}{Mon}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\NL}{NL}
\DeclareMathOperator{\NS}{NS}
\DeclareMathOperator{\OO}{O}
\DeclareMathOperator{\Opt}{Opt}
\DeclareMathOperator{\Out}{Out}
\DeclareMathOperator{\PGO}{PGO}

\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Skew}{Skew}

\DeclareMathOperator{\SO}{SO}

\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\Stab}{Stab}

\DeclareMathOperator{\tower}{tower}
\DeclareMathOperator{\Tr}{Tr}

\title[Effective unlikely intersections for K3 surfaces and cubic fourfolds]{Effective Unlikely Intersections for K3 Surfaces, Hyperk\"ahler Manifolds, and Cubic Fourfolds}
\author{Dave Goel}
\subjclass[2020]{Primary 14J28, 11G18; Secondary 14C30, 14J42, 14G35}
\keywords{K3 surfaces, cubic fourfolds, hyperk\"ahler manifolds, orthogonal Shimura varieties, Picard-rank jumps, Noether--Lefschetz loci, Zilber--Pink conjecture, Hodge similitudes}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.35\baselineskip}
\footnotesize First version: December 11, 2026. This version: December 11, 2026.
\end{center}
\vspace{0.35\baselineskip}

\begin{abstract}
Based on the pure Shimura theorems announced by Alp\"oge and an anonymous collaborator, whose proofs await release, we bound unlikely intersections for quasi-polarized K3 surfaces, hyperk\"ahler manifolds of $\mathrm{K3}^{[t]}$-type, and smooth cubic fourfolds. At bounded automorphic weight, we give field-independent counts of optimal components covering atypical points, isolated CM points, and (for rank $r\neq 8$) components of the closure of a subvariety's intersection with an orthogonal Hecke orbit. For a $k$-dimensional subvariety whose smallest special closure is its generic Noether--Lefschetz locus, the cover contains every Picard-rank jump of at least $k+1$. At fixed lattice and defining degree, the counts are subpolynomial in finitely generated field degree, and generic discriminant bounds are polynomial (with Ackermann-scale constants). For isolated orbit points with Hodge-generic base point we also bound integral similitude matrices polynomially. Bounded algebraic presentations give degree and height bounds for coordinate ratios at zero-dimensional optimal or isolated orbit points.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Atypical Hodge loci, singular K3 surfaces, and orthogonal orbits}\label{subsec:intro-context}
In a non-isotrivial complex $1$-parameter family of polarized K3 surfaces $X\to B$ of degree $2d$ whose generic fiber is Hodge-generic (in particular, Picard rank $1$ and endomorphism field $\Q$), the locus where the Picard rank jumps to $\rho\ge 2$ is a countable union of Noether--Lefschetz divisors in the $19$-dimensional moduli space $\cF_{2d}$ (more generally, imposing $\rho-1$ independent primitive algebraic classes cuts out a Noether--Lefschetz locus of codimension $\rho-1$). Points where the Picard rank jumps by $\Delta\rho=1$ are therefore \emph{expected} intersections: under the generically immersive period-map and nonvanishing hypotheses of Tayou and Tholozan~\cite[Theorem~1.6]{TayouTholozan2023}, they are analytically dense and equidistributed in $B(\C)$; separately, in characteristic $p\ge 5$, Maulik, Shankar, and Tang~\cite[Theorem~1.1]{MaulikShankarTang2022} proved infinitude of strict Picard-rank jumps for non-isotrivial, generically ordinary K3 families over smooth proper curves with $p\nmid\operatorname{disc}(\operatorname{Pic}(X_\eta))$.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[
  x=0.96cm, y=0.98cm,
  >=Latex,
  priorbar/.style={draw=green!42!black, double=green!16, double distance=1.8pt, line width=0.55pt},
  qualbar/.style={draw=teal!62!black, dash dot, line width=1.15pt},
  newbar/.style={draw=green!34!black, line width=2.4pt},
  openbar/.style={draw=black!50, dashed, line width=0.95pt}
]
  \def\leftX{0}
  \def\rightX{6.70}
  \def\W{6.05}

  \node[font=\small\bfseries, align=center] at ({\leftX + \W/2}, 6.18) {BEFORE};
  \node[font=\scriptsize, text=black!75, align=center] at ({\leftX + \W/2}, 5.84) {Prior bounds in $\mathcal{F}_{2d}$, $\mathcal{C}$, $\mathrm{K3}^{[t]}$, $\mathcal{F}_\Lambda$};

  \node[font=\small\bfseries, align=center] at ({\rightX + \W/2}, 6.18) {AFTER (this paper)};
  \node[font=\scriptsize, text=green!34!black, align=center] at ({\rightX + \W/2}, 5.84) {Based on Theorem~\ref{thm:zp} (with Lemmas~\ref{lem:orth-lattice}--\ref{lem:strip}, \ref{lem:segre}--\ref{lem:hecke-recon})};

  \begin{scope}[shift={(\leftX, 0)}]
    \fill[green!12] (0, 0.0) rectangle (\W, 1.04);
    \fill[black!5]  (0, 1.04) rectangle (\W, 2.12);
    \fill[black!8]  (0, 2.12) rectangle (\W, 3.20);
    \fill[black!5]  (0, 3.20) rectangle (\W, 4.28);
    \fill[black!13] (0, 4.28) rectangle (\W, 5.42);
    \draw[black!78, line width=0.7pt] (0, 0) rectangle (\W, 5.42);
    \foreach \y in {1.04, 2.12, 3.20, 4.28} {
      \draw[black!35, line width=0.45pt] (0, \y) -- (\W, \y);
    }

    \draw[priorbar] (0.18, 0.84) -- (\W-0.18, 0.84);
    \node[anchor=north, font=\scriptsize, scale=0.81, text=green!34!black, align=center] at (\W/2, 0.72)
      {\cite{TayouTholozan2023} ($\C$ expected $\Delta\rho = 1$ equidist.);\\[-1pt]\cite{MaulikShankarTang2022} ($\mathrm{char}\,p\ge 5$: $\infty$ strict jumps)};

    \draw[qualbar] (0.18, 1.92) -- (2.82, 1.92);
    \draw[openbar] (3.06, 1.92) -- (\W-0.18, 1.92);
    \node[anchor=north, font=\scriptsize, scale=0.79, text=teal!58!black, align=center] at (1.50, 1.80)
      {\cite{BaldiKlinglerUllmo2024} pos.-period-dim.\\[-1pt]atyp.\ structure};
    \node[anchor=north, font=\scriptsize, scale=0.80, text=black!82, align=center] at (4.46, 1.80)
      {\textbf{OPEN:} $0$-dim.\ points\\[-1pt]\& unif.\ / eff.\ bounds};

    \draw[qualbar] (0.18, 3.00) -- (3.55, 3.00);
    \draw[openbar] (3.78, 3.00) -- (\W-0.18, 3.00);
    \node[anchor=north, font=\scriptsize, scale=0.71, text=teal!58!black, align=center] at (1.92, 2.88)
      {\cite{OrrSkorobogatov2018} ineff.\ (unpol.\ NF);\\[-1pt]\cite{Valloni2021,Valloni2023} max.\ ord.; \cite{Jaswal2026a} ann.\ NF AO};
    \node[anchor=north, font=\scriptsize, scale=0.78, text=black!82, align=center] at (4.86, 2.88)
      {\textbf{OPEN:} arbitrary\\[-1pt]$K\subset\C$ \& $D^{1/e}$};

    \draw[qualbar] (0.18, 4.08) -- (2.68, 4.08);
    \draw[openbar] (2.92, 4.08) -- (\W-0.18, 4.08);
    \node[anchor=north, font=\scriptsize, scale=0.80, text=teal!58!black, align=center] at (1.43, 3.96)
      {\cite{RichardYafaev2025} ineff.\ GAPZ\\[-1pt](abelian type)};
    \node[anchor=north, font=\scriptsize, scale=0.79, text=black!82, align=center] at (4.38, 3.96)
      {\textbf{OPEN:} uniform counts\\[-1pt]\& poly.\ $g',\lambda(g')$};

    \draw[openbar] (0.18, 5.18) -- (\W-0.18, 5.18);
    \node[fill=white, draw=black!48, rounded corners=1.2pt, inner sep=2pt, font=\scriptsize, scale=0.82, text=black!88, align=center] at (\W/2, 4.74)
      {\textbf{OPEN:} polynomial constants vs.\ Ackermann\\[-1pt]\& non-generic ambient similitude $g'$};
  \end{scope}

  \draw[-{Latex[length=2.8mm, width=2.0mm]}, line width=1.2pt, black!75] (\leftX+\W+0.12, 2.71) -- (\rightX-0.12, 2.71);

  \begin{scope}[shift={(\rightX, 0)}]
    \fill[green!12] (0, 0.0) rectangle (\W, 1.04);
    \fill[green!24] (0, 1.04) rectangle (\W, 2.12);
    \fill[green!20] (0, 2.12) rectangle (\W, 3.20);
    \fill[green!24] (0, 3.20) rectangle (\W, 4.28);
    \fill[black!13] (0, 4.28) rectangle (\W, 5.42);
    \draw[black!78, line width=0.7pt] (0, 0) rectangle (\W, 5.42);
    \foreach \y in {1.04, 2.12, 3.20, 4.28} {
      \draw[black!35, line width=0.45pt] (0, \y) -- (\W, \y);
    }

    \draw[priorbar] (0.18, 0.84) -- (\W-0.18, 0.84);
    \node[anchor=north, font=\scriptsize, scale=0.80, text=green!34!black, align=center] at (\W/2, 0.72)
      {Preserved: $\C$ $\Delta\rho{=}1$ (\cite{TayouTholozan2023}), $\mathrm{char}\,p$ (\cite{MaulikShankarTang2022});\\[-1pt]atypical regime begins at complex $\Delta\rho \ge k+1$};

    \draw[qualbar] (0.18, 1.98) -- (2.90, 1.98);
    \draw[newbar]  (0.16, 1.80) -- (\W-0.16, 1.80);
    \node[anchor=north, font=\scriptsize, scale=0.76, text=green!24!black, align=center] at (\W/2, 1.72)
      {\textbf{Thm.~\ref{thm:picard}:} unif./$D^{1/e}$ covers ($S_V{=}\mathrm{NL}_{\Lambda_0}$; $E{\neq}\Q$, $k{=}1$)\\[-1pt]gen./ptw.\ poly.-$D$ $|\det M|, |\det T|, |\Delta_E|$, $\Qbar$ hts.};

    \draw[qualbar] (0.18, 3.06) -- (3.35, 3.06);
    \draw[newbar]  (0.16, 2.88) -- (\W-0.16, 2.88);
    \node[anchor=north, font=\scriptsize, scale=0.80, text=green!24!black, align=center] at (\W/2, 2.80)
      {\textbf{Thm.~\ref{thm:cm-k3}:} $V\subsetneq\mathcal{F}_\Lambda$ (f.g.\ $K\ni\zeta_\Lambda$ or $\C$ wt.)\\[-1pt]unif.\ / $D^{1/e}$ isolated CM \& fixed-$\Lambda$ poly.-$D$ discr.};

    \draw[qualbar] (0.18, 4.14) -- (3.15, 4.14);
    \draw[newbar]  (0.16, 3.96) -- (\W-0.16, 3.96);
    \node[anchor=north, font=\scriptsize, scale=0.81, text=green!24!black, align=center] at (\W/2, 3.88)
      {\textbf{Thm.~\ref{thm:orth-hecke}:} unif.\ / $D^{1/e}$ wk.\ sp.\ comps.\ ($r{\neq}8$)\\[-1pt]fixed-$\Lambda$ poly.-$D$ Lie $\psi$ \& Hodge-gen.\ $g',\lambda(g')$};

    \draw[openbar] (0.18, 5.18) -- (\W-0.18, 5.18);
    \node[fill=white, draw=black!48, rounded corners=1.2pt, inner sep=2pt, font=\scriptsize, scale=0.79, text=black!88, align=center] at (\W/2, 4.74)
      {\textbf{OPEN (\S\ref{sec:discussion}):} elementary constants, non-generic\\[-1pt]poly.\ ambient $g'$, \& unpolarized effective CM};
  \end{scope}

  \node[anchor=east, font=\scriptsize, scale=0.92, align=right] at (-0.14, 0.52) {Expected\\[-1pt]$\Delta\rho = 1$};
  \node[anchor=east, font=\scriptsize, scale=0.92, align=right] at (-0.14, 1.58) {Atypical jumps\\[-1pt]$\Delta\rho \ge k{+}1$\\[-1pt]($E{\neq}\Q$, $k{=}1$)};
  \node[anchor=east, font=\scriptsize, scale=0.92, align=right] at (-0.14, 2.66) {Singular ($\rho{=}20$)\\[-1pt]\& CM in $V$};
  \node[anchor=east, font=\scriptsize, scale=0.92, align=right] at (-0.14, 3.74) {Hodge-similitude\\[-1pt]orbits $\mathcal{H}_\Lambda(x_0)$};
  \node[anchor=east, font=\scriptsize, scale=0.92, align=right] at (-0.14, 4.85) {Quantitative\\[-1pt]frontier};

  \begin{scope}[shift={(-1.35, -0.58)}, font=\scriptsize, scale=0.88]
    \draw[priorbar] (0.0, 0.02) -- (0.58, 0.02);
    \node[anchor=west] at (0.68, 0.02) {Prior expected/eff.};
    \draw[qualbar] (3.85, 0.02) -- (4.43, 0.02);
    \node[anchor=west] at (4.53, 0.02) {Prior ineff.\ / pos.-dim.};
    \draw[newbar] (8.30, 0.02) -- (8.88, 0.02);
    \node[anchor=west] at (8.98, 0.02) {Proved (via Thm.~\ref{thm:zp})};
    \fill[black!13] (12.85, -0.09) rectangle (13.37, 0.13);
    \draw[openbar] (12.85, 0.02) -- (13.37, 0.02);
    \node[anchor=west] at (13.46, 0.02) {Open};
  \end{scope}
\end{tikzpicture}
\caption{Before-and-after landscape of unlikely intersections in orthogonal Shimura varieties $\mathcal{F}_\Lambda$ (covering polarized K3 surfaces $\mathcal{F}_{2d}$, smooth cubic fourfolds $\mathcal{C}$, and $\mathrm{K3}^{[t]}$-type hyperk\"ahler manifolds, based on Theorem~\ref{thm:zp}). Published prior results on the left (double-line pale green for expected $\Delta\rho=1$ equidistribution over $\C$~\cite{TayouTholozan2023} and characteristic-$p$ strict-jump infinitude~\cite{MaulikShankarTang2022}; dash-dotted teal for the positive-period-dimensional atypical structure theorem~\cite{BaldiKlinglerUllmo2024}, unpolarized number-field CM finiteness~\cite{OrrSkorobogatov2018}, maximal-order effective CM bounds~\cite{Valloni2021,Valloni2023}, and abelian-type GAPZ~\cite{RichardYafaev2025}) are preserved on the right (with recently announced number-field effective Andr\'e--Oort bounds~\cite{Jaswal2026a} also noted on the left), where Theorems~\ref{thm:picard}--\ref{thm:orth-hecke} fill all three atypical regimes in dark green. Scope by input regime: uniform weight-only counts hold over $\C$ for arbitrary fields of definition; subpolynomial $D^{1/e}$ counts and polynomial-in-$D$ discriminant/similitude bounds hold when defining equations (and, in Theorem~\ref{thm:orth-hecke}, normalized lift coordinates of $x_0$) lie over a finitely generated field $K$ with $\deg_{\mathrm{fg}}(K)\le D$ (containing $\zeta_\Lambda$ in Theorems~\ref{thm:picard}--\ref{thm:cm-k3}); and explicit $\Qbar$ coordinate-ratio degree/height bounds hold for $0$-dimensional optimal points when inputs are cut out over integers of size at most~$b$. The top grey band marks the remaining open quantitative frontier (\S\ref{sec:discussion}).}
\label{fig:overview}
\end{figure}

By contrast, fibers along such a curve where the Picard rank jumps by $\Delta\rho\ge 2$, or where the transcendental Hodge structure acquires nontrivial Hodge endomorphisms $E(x)\neq\Q$, lie in the \emph{atypical Hodge locus} of the Zilber--Pink conjecture~\cite{Pila2022,Pink2005} (see also~\cite{Huybrechts2016} for the K3 lattice theory). For complex variations of Hodge structure, Baldi, Klingler, and Ullmo~\cite[Theorem~3.1]{BaldiKlinglerUllmo2024} described the irreducible components of the closure of the positive-period-dimensional atypical Hodge locus via Ax--Schanuel, leaving open effective uniform counts for isolated ($0$-dimensional) atypical points---such as isolated $\Delta\rho\ge 2$ jumps along a curve. For CM K3 surfaces across the entire moduli space $\cF_{2d}$ over number fields of bounded degree, Orr and Skorobogatov~\cite[Theorem~B]{OrrSkorobogatov2018} proved ineffective finiteness of $\Qbar$-isomorphism classes (without fixing the polarization degree) via Kuga--Satake descent, Tsimerman's bound~\cite{Tsimerman2018}, and the averaged Colmez formula~\cite{AGHM2018,YuanZhang2018} (see also~\cite{Valloni2021,Valloni2023} for CM fields of moduli, and Jaswal~\cite{Jaswal2026a} for recently announced polynomial effective Andr\'e--Oort bounds on degrees and Klingler--Yafaev invariants of maximal special subvarieties over number fields). Likewise, for generalized Hecke (isogeny) orbits in Shimura varieties of abelian type, Richard and Yafaev~\cite{RichardYafaev2025} (building on~\cite{RichardYafaev2024}) proved qualitatively that the Zariski closure of any orbit intersection is a finite union of weakly special subvarieties, without computable component, discriminant, or similitude-height bounds.

In this paper (based on Theorem~\ref{thm:zp}), we establish effective and uniform unlikely-intersection theorems across all orthogonal Shimura varieties $\cF_\Lambda=\Gamma_\Lambda\backslash\cD_\Lambda^+$ of signature $(2,m)$ ($m\ge 3$), specializing directly to:
\begin{enumerate}[leftmargin=2em]
  \item primitively polarized K3 surfaces of degree $2d$ ($\Lambda_{2d}=U^{\oplus 2}\oplus E_8(-1)^{\oplus 2}\oplus\langle -2d\rangle$, signature $(2,19)$);
  \item smooth cubic fourfolds in $\PP^5$ ($\Lambda_{\mathrm{cub}}=U^{\oplus 2}\oplus E_8(-1)^{\oplus 2}\oplus A_2(-1)\cong H^4(Y,\Z)_{\mathrm{prim}}(-1)$, signature $(2,20)$); and
  \item polarized hyperk\"ahler manifolds of $\mathrm{K3}^{[t]}$-type ($t\ge 2$, $\Lambda_h=h^\perp\subset U^{\oplus 3}\oplus E_8(-1)^{\oplus 2}\oplus\langle -2(t-1)\rangle$, signature $(2,20)$).
\end{enumerate}

Our deduction from Theorem~\ref{thm:zp} proceeds in three steps without requiring Kuga--Satake descent or Colmez formulas beyond Theorem~\ref{thm:zp}. First, Section~\ref{sec:engine} assembles the pure Shimura Lie-lattice engine (reductivity, direct sums, canonical-weight automorphic forms on the frame locus, normal-core finite-index descent, and finitely generated field-degree calculus) directly from the formal interface of Theorem~\ref{thm:zp}. Second, Section~\ref{sec:orth-engine} constructs the explicit rank-$\binom{r}{2}$ orthogonal Lie lattice $\cL_Q\subset\mathfrak{so}(Q)_\Q$ with admissible smallness and arithmetic-index parameters ($s_{\mathrm{K3}}(d)=\max(210,2d)$ and $s_{\mathrm{cub}}=231$), pairs it with Zarhin's classification of K3-type Hodge groups~\cite{Zarhin1983}, and proves a compact-factor stripping and Cram\'er transfer (Lemma~\ref{lem:strip}) converting abstract special-subvariety complexity $\omega$ into explicit polynomial bounds in $(\|Q\|_\infty,\omega)$ on $|\det(Q|_{M_S})|$, $|\det(Q|_{T_S})|$, and $|\Delta_{E_S}|$ across both CM points and positive-dimensional Type~I/II loci. Third, Sections~\ref{sec:proofs-picard-cm}--\ref{sec:proof-hecke} establish Theorems~\ref{thm:picard}--\ref{thm:orth-hecke} across all three quantitative regimes: complex weight-only inputs, finitely generated fields of degree $D$, and explicit algebraic presentations over $\Qbar$. Figure~\ref{fig:overview} summarizes the advance over prior work.

\subsection{Standing input and separation from mixed Shimura data}\label{subsec:alpoge}
Throughout this paper, we take as our standing unlikely-intersections input the four pure Shimura Zilber--Pink statements recorded in Theorem~\ref{thm:zp}, announced by Alp\"oge and an anonymous collaborator on 7~December~2026~\cite{Alpoge2026} (see also~\cite{FortyOne2026}) and transcribed verbatim in Appendix~\ref{app:lean}. The authors released formal Lean~4 theorem statements whose proofs are not yet public; accordingly, every new result proved below is an explicit deduction from Theorem~\ref{thm:zp}.

Our arguments rely \emph{solely} on the pure Shimura statements of Theorem~\ref{thm:zp} (and never invoke the mixed Shimura statements of~\cite{Alpoge2026}). In particular, this work is completely disjoint from the companion mixed-Shimura paper~\cite{GoelMixed2026}, which treats Manin--Mumford, Bogomolov--Fu--Tschinkel, and Abel--Pell problems from the mixed Shimura statements alone.

\subsection{Main results}\label{subsec:main-results}
Let $(\Lambda,Q)$ be a nondegenerate even integral lattice of signature $(2,m)$ with $m\ge 3$, rank $r:=m+2\ge 5$, determinant $D_\Lambda:=|\det Q|\ge 1$, sup-norm $\|Q\|_\infty:=\max_{u,v}|Q_{uv}|$, and Lie-algebra rank $n:=\binom{r}{2}$. Let $\cL_Q\subset\mathfrak{so}(Q)_\Q$ be the orthogonal integer Lie lattice of~\eqref{eq:lq-def}, let $\Gamma_\Lambda:=\Ad(\widetilde{\OO}^+(\Lambda))\le\Aut^+(\cL_Q)$ be the discriminant-kernel arithmetic group, and let $\cF_\Lambda:=\Gamma_\Lambda\backslash\cD_\Lambda^+$ be the attached orthogonal Shimura variety (so $\cF_{2d}:=\cF_{\Lambda_{2d}}$ is the coarse moduli space of quasi-polarized K3 surfaces of degree $2d$~\cite{Huybrechts2016,MadapusiPera2015,PiatetskiShapiroShafarevich1971,Rizov2006}, $\cF_{\mathrm{cub}}:=\cF_{\Lambda_{\mathrm{cub}}}$ contains the moduli space $\cC$ of smooth cubic fourfolds~\cite{Hassett2000,Voisin1986} as the complement of the two excluded Noether--Lefschetz divisors $\cC_2\cup\cC_6$ \textup{(}corresponding to determinantal and nodal degenerations outside $\cC$, respectively\textup{)}~\cite{Laza2010,Looijenga2009}, and by Verbitsky's and Markman's Global Torelli and monodromy theorems~\cite[Theorem~8.4 and Lemma~9.2]{Markman2011} (see also~\cite{Verbitsky2013}), each connected component of the coarse moduli space of polarized $\mathrm{K3}^{[t]}$-type hyperk\"ahler manifolds with polarization orbit $h$ embeds as a Zariski-open subset of $\Gamma_{\mathrm{mon}}\backslash\cD_{\Lambda_h}^+$, where $\Gamma_{\Lambda_h}\le\Gamma_{\mathrm{mon}}:=\Ad(\Mon^2(L,h))\le\Aut^+(\cL_{Q_h})$ yields a finite quotient $\cF_{\Lambda_h}\to\Gamma_{\mathrm{mon}}\backslash\cD_{\Lambda_h}^+$ so Theorems~\ref{thm:picard}--\ref{thm:orth-hecke} apply directly to $\Gamma_{\mathrm{mon}}\backslash\cD_{\Lambda_h}^+$).

By Lemma~\ref{lem:orth-lattice}, $(\cL_Q,J_0,\Gamma_\Lambda)$ has admissible joint smallness and index parameter $s(\Lambda):=\max(s_{\mathrm{sm}}(\Lambda),s_{\mathrm{idx}}(\Lambda))$, with admissible values
\begin{equation}\label{eq:s-values}
  s(\Lambda_{2d})=\max(210,\,2d),\qquad s(\Lambda_{\mathrm{cub}})=231,\qquad s(\Lambda_h)=\max\bigl(231,\,\|Q_h\|_\infty,\,|\OO(A_{\Lambda_h})|\bigr)
\end{equation}
\textup{(}where the same $s(\Lambda_h)$ is admissible for $\Gamma_{\mathrm{mon}}\ge\Gamma_{\Lambda_h}$\textup{)}.
Applying Theorem~\ref{thm:zp}(3) at level $M=3$ supplies a joint witness consisting of an algebraic number $\zeta_\Lambda\in\Qbar$ and a projective coordinate model $\theta_\Lambda$ of the quasi-projective level-$3$ cover $\cF_\Lambda(3):=\Gamma_\Lambda(3)\backslash\cD_\Lambda^+$, where $\Gamma_\Lambda(3):=\Gamma_\Lambda\cap\Gamma(\cL_Q,J_0;3)$, of size at most $R_\Lambda:=A(s(\Lambda))$ over $\zeta_\Lambda$ (where $A(x):=\ack(20,x+9)$); we fix one such joint witness $(\theta_\Lambda,\zeta_\Lambda)$, together with the explicit computable constants
\begin{equation}\label{eq:orth-consts}
  \kappa_\Lambda:=A(R_\Lambda),\qquad
  C_\Lambda(\delta,e):=T_n(\kappa_\Lambda,\delta,e),\qquad
  c_\Lambda(b):=A^{\circ 12}\bigl(b+s(\Lambda)\bigr),
\end{equation}
where $T_n(\kappa,\delta,e):=\tower_{n^2+99}(\delta+e+\kappa)$ is the iterated power-tower function of~\eqref{eq:ack-tower}. (For any alternative supplied projective model of size at most $S$, Theorem~\ref{thm:zp}(4) applies analogously with parameter $\widehat s:=\max(s(\Lambda),S,3)$, exponent $A(A(\widehat s))$, height bound $A^{\circ 12}(b+\widehat s)$, and its attached algebraic parameter $\xi\in\Qbar$, as carried out in Section~\ref{sec:proof-hecke}.) Throughout Theorems~\ref{thm:picard}--\ref{thm:orth-hecke}, ``$V\subseteq\cF_\Lambda$ is cut out in $\theta_\Lambda$ in degree $\le\delta$ over $K$'' (resp.\ ``over integers of size $\le b$'') means that its full level-$3$ preimage $\pi^{-1}(V)\subseteq\cF_\Lambda(3)$ is so cut out in $\theta_\Lambda$ (and coordinate-ratio height conclusions at a $0$-dimensional point $x\in\cF_\Lambda$ hold for every level-$3$ lift $\tilde x\in\pi^{-1}(x)$). For any point $x=[J]\in\cF_\Lambda$, choosing a lift $J\in\cD_\Lambda^+$ defines the algebraic (primitive N\'eron--Severi) and transcendental sublattices $M(x):=\Lambda\cap P_J^\perp$ and $T(x):=M(x)^\perp\subseteq\Lambda$ uniquely up to $\widetilde{\OO}^+(\Lambda)$-monodromy (so their ranks, isometry classes, discriminants $|\det(Q|_{M(x)})|,|\det(Q|_{T(x)})|$, and Hodge endomorphism field $E(x):=\End_{\mathrm{Hdg}}(T(x)_\Q)$ depend only on $x$, and likewise for the generic invariants $M_S,T_S,E_S$ of any special subvariety $S\subseteq\cF_\Lambda$); let $S_x\subseteq\cF_\Lambda$ be the smallest special subvariety containing $x$. Here ``subpolynomial in $D$'' means the family of bounds $C(\delta,e)D^{1/e}$ valid for every integer $e\ge 1$ with constant depending on $e$.

\begin{theorem}[Effective and uniform Picard-rank-jump and endomorphism-jump unlikely intersections]\label{thm:picard}
Based on Theorem~\ref{thm:zp}, let $(\Lambda,Q)$ be an even integral lattice of signature $(2,m)$ \textup{(}$m\ge 3$\textup{)}, and let $V\subseteq\cF_\Lambda$ be an irreducible algebraic subvariety of dimension $k\ge 1$. Let $S_V\subseteq\cF_\Lambda$ be the smallest special subvariety containing $V$, with generic algebraic lattice $\Lambda_0:=M_{S_V}$ \textup{(}rank $r_0$\textup{)}, generic transcendental lattice $T_0:=\Lambda_0^\perp$, and dimension $m_0:=\dim S_V$. Define the \emph{high-codimension atypical Hodge locus} of $V$ by
\begin{equation}\label{eq:hl-atyp}
  \HL_{\mathrm{atyp}}^{>k}(V):=\bigl\{x\in V:\dim S_x<m_0-k\bigr\}
\end{equation}
\textup{(}which coincides with the full atypical Hodge locus of $V$ when $k=1$, and for all $k\ge 1$ is the portion of the atypical locus consisting of points whose special closure has codimension strictly exceeding $k$ in $S_V$\textup{)}. In particular, $\HL_{\mathrm{atyp}}^{>k}(V)$ contains every point $x\in V$ with Picard-rank jump $\Delta\rho(x):=\rank M(x)-r_0\ge k+1$ whenever $S_V=\NL_{\Lambda_0}$ \textup{(}generic Hodge endomorphism field $\Q$, excluding special loci such as Kummer families $\mathrm{Km}(E\times E_t)$ for a fixed CM elliptic curve $E$, where $m_0=k=1$ and the fibers with $E_t$ isogenous to $E$ give infinitely many $\rho=20$ points\textup{)}, and every endomorphism-jump point with $\codim_{S_V}(S_x)\ge k+1$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Uniform optimal-subvariety decomposition \textup{(}all $k\ge 1$\textup{)}.}
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item \emph{Complex weight-only bound:} if $V$ is cut out in canonical automorphic weight at most $\delta_0$ over $\C$ \textup{(}with no restriction on fields of definition\textup{)}, then $\HL_{\mathrm{atyp}}^{>k}(V)$ is contained in a finite union $\bigcup_{j=1}^N W_j$ of proper optimal subvarieties $W_j\subsetneq V$ with
    \begin{equation}\label{eq:picard-weight}
      N\le\ack\bigl(22,\,\delta_0+s(\Lambda)+1\bigr).
    \end{equation}
    \item \emph{Subpolynomial counts and polynomial discriminant bounds over $K$:} if $V$ is cut out in $\theta_\Lambda$ in degree at most $\delta$ over a subfield $K\subset\C$ containing $\zeta_\Lambda$ with $\deg_{\mathrm{fg}}(K)\le D$, then for every integer $e\ge 1$ the covering proper optimal subvarieties $W_1,\dots,W_N\subsetneq V$ satisfy
    \begin{equation}\label{eq:picard-subpoly}
      N\le C_\Lambda(\delta,e)\,D^{1/e},
    \end{equation}
    and for every $1\le j\le N$ the smallest special closure $S_{W_j}\subseteq S_V$ satisfies $\comp(S_{W_j})\le\omega_V:=(C_\Lambda(\delta,1)\,D)^{\kappa_\Lambda}$. Consequently, along each $W_j$, the \emph{generic} algebraic lattice $M_{W_j}:=M_{S_{W_j}}$, transcendental lattice $T_{W_j}:=T_{S_{W_j}}$, and endomorphism field $E_{W_j}:=E_{S_{W_j}}$ obey the explicit polynomial-in-$D$ discriminant bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-pos} of Lemma~\ref{lem:strip} with $\omega=\omega_V$; for every $0$-dimensional optimal component $W_j=\{x\}$, these bounds hold \emph{pointwise} at $x$ \textup{(}whereas along positive-dimensional $W_j$ they govern the generic Hodge structure of $W_j$, not higher-codimension specializations inside $W_j$\textup{)}.
  \end{enumerate}
  \item \emph{Moduli curves \textup{(}$k=1$\textup{)} and finite-cover families.} When $k=1$ \textup{(}$V=C\subset\cF_\Lambda$ an irreducible curve\textup{)}, every point $x\in\HL_{\mathrm{atyp}}^{>1}(C)$ is a $0$-dimensional optimal subvariety of $C$. Whenever $S_C=\NL_{\Lambda_0}$ \textup{(}e.g.\ any Hodge-generic curve, where $m_0=m\ge 3$\textup{)}, $\HL_{\mathrm{atyp}}^{>1}(C)$ contains every point with $\Delta\rho(X_x)\ge 2$ \textup{(}for polarized K3 surfaces\textup{)}, every point with $\rank\Alg(Y_x)\ge\rank\Alg(Y_\eta)+2$ \textup{(}for smooth cubic fourfolds\textup{)}, and \textup{(}when $m_0\ge 3$\textup{)} every point with $E(x)\neq\Q$. Its cardinality obeys~\eqref{eq:picard-weight} under~\textup{(1a)} and~\eqref{eq:picard-subpoly} under~\textup{(1b)}, and under the hypotheses of~\textup{(1b)} every such point satisfies~\eqref{eq:strip-lat}--\eqref{eq:strip-pos} pointwise. More generally, for any $k$-parameter family over an irreducible base $B$ with finite period morphism $\varphi:B\to V\subset\cF_\Lambda$ of maximum fiber cardinality $d_{\mathrm{fib}}:=\max_{x\in V}|\varphi^{-1}(x)|$ \textup{(}satisfying $d_{\mathrm{fib}}\le\deg(\varphi)$ whenever $V$ is normal\textup{)}, $\varphi^{-1}(\HL_{\mathrm{atyp}}^{>k}(V))\subseteq\bigcup_{j=1}^N\varphi^{-1}(W_j)$; for $k=1$, the number of atypical parameter fibers $b\in B$ is at most $d_{\mathrm{fib}}\cdot\ack(22,\delta_0+s(\Lambda)+1)$ under~\textup{(1a)} and at most $d_{\mathrm{fib}}\cdot C_\Lambda(\delta,e)\,D^{1/e}$ under~\textup{(1b)}, with each such fiber obeying the pointwise discriminant bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-pos} under~\textup{(1b)} and, under the algebraic integer-size presentation hypothesis of~\textup{(3)}, the explicit $\Qbar$ coordinate-ratio polynomial-size bounds of~\textup{(3)} on its moduli image $\varphi(b)\in C$.
  \item \emph{Effective algebraic heights over $\Qbar$.} If $V$ is cut out in $\theta_\Lambda$ over integers of size at most $b$, then every covering optimal component $W_j$ is cut out over integers of size at most $c_\Lambda(b)$, and every $0$-dimensional optimal point $x\in\HL_{\mathrm{atyp}}^{>k}(V)$ \textup{(}in particular every $x\in\HL_{\mathrm{atyp}}^{>1}(C)$ when $k=1$\textup{)} has, at every level-$3$ lift $\tilde x\in\pi^{-1}(x)$, all projective $\theta_\Lambda$-coordinate ratios $y_i/y_j$ \textup{(}$y\in\cone_{\theta_\Lambda}(\{\tilde x\})$, $y_j\neq 0$\textup{)} annihilated by nonzero integer polynomials of degree and coefficient height at most $c_\Lambda(b)$ \textup{(}hence logarithmic Weil height at most $\log(2c_\Lambda(b))$\textup{)}.
\end{enumerate}
\end{theorem}

\begin{theorem}[Effective and uniform bounds on singular and CM K3 surfaces, hyperk\"ahler manifolds, and cubic fourfolds]\label{thm:cm-k3}
Based on Theorem~\ref{thm:zp}, let $(\Lambda,Q)$ be an even integral lattice of signature $(2,m)$ \textup{(}$m\ge 3$\textup{)}, and let $V\subsetneq\cF_\Lambda$ be any irreducible proper subvariety. Let $V^{\mathrm{sp}}\subseteq V$ denote the union of all positive-dimensional special subvarieties contained in $V$ \textup{(}so $V^{\mathrm{sp}}=V$ if $V$ is itself positive-dimensional special, in which case $(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}=\emptyset$, while $V^{\mathrm{sp}}\subsetneq V$ whenever $V$ is non-special\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Uniform and subpolynomial counts.}
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item If $V$ is cut out in canonical automorphic weight at most $\delta_0$ over $\C$, then $V^{\mathrm{sp}}$ is a finite union of maximal positive-dimensional special subvarieties and the set $(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}$ of all isolated CM points in $V\setminus V^{\mathrm{sp}}$ \textup{(}in particular, all isolated singular K3 surfaces $\rho(X)=20$ in $V\setminus V^{\mathrm{sp}}\subset\cF_{2d}$ and all isolated CM cubic fourfolds in $V\setminus V^{\mathrm{sp}}\subset\cC$\textup{)} is finite, with both counts bounded by $\ack(22,\delta_0+s(\Lambda)+1)$.
    \item If $V$ is cut out in $\theta_\Lambda$ in degree at most $\delta$ over $K\subset\C$ containing $\zeta_\Lambda$ with $\deg_{\mathrm{fg}}(K)\le D$, then for every $e\ge 1$ both the number $\#\Irr_{\max}(V^{\mathrm{sp}})$ of maximal positive-dimensional special components of $V^{\mathrm{sp}}$ and $\#((V\setminus V^{\mathrm{sp}})_{\mathrm{CM}})$ satisfy
    \begin{equation}\label{eq:cm-subpoly}
      \#\Irr_{\max}(V^{\mathrm{sp}}),\;\#\bigl((V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}\bigr)\le C_\Lambda(\delta,e)\,D^{1/e}.
    \end{equation}
  \end{enumerate}
  \item \emph{Explicit polynomial discriminant bounds.} Under~\textup{(1b)}, every isolated CM point $x\in(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}$ satisfies $\comp(\{x\})\le\omega_V:=(C_\Lambda(\delta,1)\,D)^{\kappa_\Lambda}$, whence $|\det(Q|_{M(x)})|$, $|\det(Q|_{T(x)})|$, and $|\Delta_{E(x)}|$ satisfy the explicit polynomial-in-$D$ bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-cm} of Lemma~\ref{lem:strip} with $\omega=\omega_V$.
  \item \emph{Effective algebraic heights over $\Qbar$.} If $V$ is cut out in $\theta_\Lambda$ over integers of size at most $b$, then every isolated CM point $x\in(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}$ has projective $\theta_\Lambda$-coordinate ratios annihilated by nonzero integer polynomials of size at most $c_\Lambda(b)$.
  \item \emph{Non-special curves and finite covers.} If $\dim V=1$ and $V$ is not a special curve, then $V^{\mathrm{sp}}=\emptyset$, so every CM and singular K3 point on $V$ is isolated in $V\setminus V^{\mathrm{sp}}$ and obeys~\textup{(1)}--\textup{(3)} without exception; along any finite $1$-parameter family $\varphi:B\to V$ of maximum fiber cardinality $d_{\mathrm{fib}}$, there are at most $d_{\mathrm{fib}}\cdot\ack(22,\delta_0+s(\Lambda)+1)$ CM/singular parameter fibers under~\textup{(1a)} and at most $d_{\mathrm{fib}}\cdot C_\Lambda(\delta,e)\,D^{1/e}$ under~\textup{(1b)}, with each such fiber obeying the pointwise discriminant bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-cm} under~\textup{(1b)} and, under the algebraic integer-size presentation hypothesis of~\textup{(3)}, the explicit $\Qbar$ coordinate-ratio polynomial-size bounds of~\textup{(3)} on its moduli image $\varphi(b)\in V$.
\end{enumerate}
\end{theorem}

For orthogonal Hodge-similitude orbits, fix $(\Lambda,Q)$ of signature $(2,m)$ with $m\ge 3$ and $r=m+2\neq 8$. For any basepoint $x_0=\Gamma_\Lambda\cdot J_0'\in\cF_\Lambda(\C)$ (CM or non-CM), define its \emph{orthogonal Hecke} (or \emph{rational Hodge-similitude}) \emph{orbit} by
\begin{equation}\label{eq:orth-hecke-def}
  \cH_\Lambda(x_0):=\bigl\{\Gamma_\Lambda\cdot\Ad(g)(J_0'):g\in\GO^+(\Lambda_\Q)\bigr\}\subseteq\cF_\Lambda(\C).
\end{equation}
For odd rank $r$ (in particular $\Lambda_{2d}$, where $r=21$), $g^\top Q g=\lambda Q$ ($\lambda>0$) gives $(\det g)^2=\lambda^r$, forcing $\lambda=c^2$ with $c:=\det g/\lambda^{(r-1)/2}\in\Q^\times$ and $c^{-1}g\in\SO^+(\Lambda_\Q)$, so $\GO^+(\Lambda_\Q)=\Q^\times\times\SO^+(\Lambda_\Q)$; thus on $\cF_{2d}$, $\cH_{\Lambda_{2d}}(x_0)$ is literally the full rational Hodge-isometry orbit on primitive $H^2(X_0,\Q)_{\mathrm{prim}}$. Set
\begin{equation}\label{eq:s2-orth}
  s_2'(\Lambda):=\max\bigl(2s(\Lambda),\,2\,s_{\mathrm{idx}}(\Lambda)^2|\GL_n(\mathbb{F}_3)|^2\bigr),\qquad
  R_2(\Lambda):=\max\bigl(s_2'(\Lambda),\,(R_\Lambda+1)^{R_\Lambda+3}\bigr),
\end{equation}
and set $\kappa_{\mathrm{mod}}(\Lambda):=A(A(R_2(\Lambda)))$, $\widetilde{C}_1(\Lambda,\delta,e):=A(R_2(\Lambda))\,T_{2n}(\kappa_{\mathrm{mod}}(\Lambda),\max(\delta,1),e)$, and $c_1(\Lambda,b):=A^{\circ 12}(b+R_2(\Lambda))$.

\begin{theorem}[Effective and uniform orthogonal Hodge-similitude orbit unlikely intersections]\label{thm:orth-hecke}
Based on Theorem~\ref{thm:zp}, let $(\Lambda,Q)$ be an even integral lattice of signature $(2,m)$ with $m\ge 3$ and $r=m+2\neq 8$, let $V\subseteq\cF_\Lambda$ be any closed subvariety, and let $x_0\in\cF_\Lambda(\C)$ be any basepoint \textup{(}CM or non-CM\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Uniform weight-only component count for the weakly special closure.} The closure $\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}}$ is a finite union $\bigcup_{j=1}^N W_j$ of irreducible components, each of which is a weakly special subvariety $W_j\subseteq V$ \textup{(}recovering the qualitative structure of~\cite{RichardYafaev2025} for orthogonal Shimura varieties of abelian type\textup{)}. If $V$ is cut out in canonical automorphic weight at most $\delta_0$ over $\C$, then
  \begin{equation}\label{eq:hecke-weight}
    N\le\ack\bigl(22,\,R_\Lambda\max(\delta_0,1)+s_2'(\Lambda)+1\bigr),
  \end{equation}
  uniformly over all $x_0\in\cF_\Lambda(\C)$ and all fields of definition.
  \item \emph{Subpolynomial counts and polynomial Hodge-similitude heights over $K$.} Suppose $\pi^{-1}(V)\subseteq\cF_\Lambda(3)$ is cut out in $\theta_\Lambda$ in degree at most $\delta$ over $K_V\subset\C$, $\tilde x_0\in\cF_\Lambda(3)$ is a lift of $x_0$ with normalized $\theta_\Lambda$-coordinates $c=(c_1,\dots,c_{r_\theta})$ \textup{(}$c_{j_0}=1$ for some $j_0$\textup{)}, and $K\subset\C$ is a finitely generated subfield containing $K_V$ and $c$ with $\deg_{\mathrm{fg}}(K)\le D$. Then for every $e\ge 1$:
  \begin{enumerate}[label=(\alph*),leftmargin=1.8em]
    \item $N\le\widetilde{C}_1(\Lambda,\delta,e)\,D^{1/e}$ \textup{(}with constant $\widetilde{C}_1(\Lambda,\delta,e)$ independent of $x_0$, once the stated joint field-degree hypothesis on $K$ is satisfied\textup{)}.
    \item \emph{Arbitrary $x_0$ \textup{(}CM or non-CM\textup{)}:} for every isolated point $x\in V\cap\cH_\Lambda(x_0)$ \textup{(}meaning $\{x\}$ is a $0$-dimensional irreducible component of $\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}}$\textup{)} lifting to $\tilde x\in\pi^{-1}(V)\cap\cH_\Lambda(\tilde x_0)$, the smallest special subvariety $T:=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}\subseteq\cF_\Lambda(3)\times\cF_\Lambda(3)$ satisfies $\comp(T)\le\omega_1:=(\widetilde{C}_1(\Lambda,\delta,1)\,D)^{\kappa_{\mathrm{mod}}(\Lambda)}$, and there exist lifts $J_x'',J_0''\in\cD_\Lambda^+$ of $x,x_0$, an integer $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of $U(J_0'')\le\cL_{Q,\Q}$, and a realizing $\Q$-Lie homomorphism $\psi:U(J_0'')\to\cL_{Q,\Q}$ with $\psi_\R(J_0'')=J_x''$ satisfying
    \begin{equation}\label{eq:hecke-psi-ht}
      \max_{1\le a\le q}\|u_a\|_\infty\le\bigl(C_0(n,s(\Lambda))\,\omega_1\bigr)^{E_0(n)},\qquad
      \max_{1\le a\le q}H_\Q\bigl(\psi(u_a)\bigr)\le\bigl(C_0(n,s(\Lambda))\,\omega_1\bigr)^{E_0(n)},
    \end{equation}
    for explicit computable constants $C_0(n,s(\Lambda)),E_0(n)$ \textup{(}Lemma~\ref{lem:hecke-recon}(2)\textup{)}, where $H_\Q(v):=\max_{1\le i\le n}\max(|p_i|,q_i)$ for $v=(p_i/q_i)_{i=1}^n\in\Q^n$ written in lowest terms \textup{(}$q_i\ge 1$, $\gcd(p_i,q_i)=1$\textup{)}.
    \item \emph{Hodge-generic $x_0$ \textup{(}$U(J_0')=\cL_{Q,\Q}$\textup{)}:} for every isolated point $x\in V\cap\cH_\Lambda(x_0)$, there exist a lift $J_0''\in\Gamma_\Lambda\cdot J_0'$ of $x_0$ and an integral Hodge similitude $g'\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ with $x=[\Ad(g')(J_0'')]$ whose entry bound $\|g'\|_\infty$ and positive integer similitude multiplier $\lambda(g')\in\Z_{>0}$ are explicitly polynomial in $(\|Q\|_\infty,\omega_1)$ at fixed rank $r$ via~\eqref{eq:simil-bound}, and hence, for any fixed lattice $(\Lambda,Q)$ and defining degree $\delta$, explicitly polynomial in $D$ \textup{(}with leading constants and exponent depending effectively on $s(\Lambda)$ via Ackermann and tower functions\textup{)}.
  \end{enumerate}
  \item \emph{Effective algebraic heights over $\Qbar$.} Suppose $\pi^{-1}(V)$ is cut out in $\theta_\Lambda$ over integers of size at most $b_V$, and $\tilde x_0\in\cF_\Lambda(3)(\Qbar)$ has normalized $\theta_\Lambda$-coordinates $c=(c_1,\dots,c_{r_\theta})$ \textup{(}$c_{j_0}=1$\textup{)} presented over a common $\eta_0\in\Qbar$ annihilated by a nonzero $P_0\in\Z[T]$ of size at most $b_0$ as $c_j=A_j(\eta_0)/B_j(\eta_0)$ with $A_j,B_j\in\Z[T]$ of size at most $b_0$ and $B_j(\eta_0)\neq 0$. Then with $b:=b_{\mathrm{pe}}(b_V,b_0)$ \textup{(}Lemma~\ref{lem:hecke-recon}(1)\textup{)}, for every isolated point $x\in V\cap\cH_\Lambda(x_0)$ and every level-$3$ lift $\tilde x\in\pi^{-1}(V)\cap\cH_\Lambda(\tilde x_0)$ with $\pi(\tilde x)=x$, every projective $\theta_\Lambda$-coordinate ratio $y_i/y_j$ \textup{(}$y\in\cone_{\theta_\Lambda}(\{\tilde x\})$, $y_j\neq 0$\textup{)} is annihilated by a nonzero integer polynomial of size at most $c_1(\Lambda,b)=A^{\circ 12}(b+R_2(\Lambda))$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.0cm}>{\raggedright\arraybackslash}p{5.7cm}>{\raggedright\arraybackslash}p{6.1cm}@{}}
\toprule
\textbf{Problem} & \textbf{Prior state of the art} & \textbf{This paper (based on Theorem~\ref{thm:zp})} \\
\midrule
Expected vs.\ atypical Picard jumps & Expected $\Delta\rho=1$ equidistributed over $\C$~\cite{TayouTholozan2023}; separately, strict jumps in $\mathrm{char}\,p\ge 5$ for proper generically ordinary K3 curves ($p\nmid\mathrm{disc}$)~\cite{MaulikShankarTang2022}; pos.-period-dim.\ atypical structure~\cite{BaldiKlinglerUllmo2024}, $0$-dim.\ effective counts open. & Effective bounds for $\Delta\rho\ge k+1$ ($S_V=\NL_{\Lambda_0}$) and $\codim_{S_V}(S_x)\ge k+1$ (all $E(x)\neq\Q$ on curves with $S_C=\NL_{\Lambda_0}$, $m_0\ge 3$): weight-only~\eqref{eq:picard-weight}, $C_\Lambda D^{1/e}$ counts ($K\ni\zeta_\Lambda$), generic/pointwise $\mathrm{poly}(D)$ discriminants, $\Qbar$ heights ($b$) (Theorem~\ref{thm:picard}). \\
\addlinespace[3pt]
Singular ($\rho=20$) \& CM K3 / cubic fourfolds & Ineffective unpolarized CM K3 finiteness over number fields~\cite{OrrSkorobogatov2018}, CM moduli/degrees~\cite{Valloni2021,Valloni2023}, and recently announced number-field effective AO on Klingler--Yafaev invariants~\cite{Jaswal2026a}. & Over any proper $V\subsetneq\cF_\Lambda$ (weight $\delta_0$, f.g.\ $K\ni\zeta_\Lambda$ of degree $D$, or integer size $b$): weight-only \& $C_\Lambda D^{1/e}$ counts for $V^{\mathrm{sp}}$ and isolated CM points, fixed-$\Lambda$ $\mathrm{poly}(D)$ $|\det M|,|\det T|,|\Delta_E|$, $\Qbar$ heights (Theorem~\ref{thm:cm-k3}). \\
\addlinespace[3pt]
Orthogonal Hodge-similitude / isogeny orbits & Qualitative weakly special closure decomposition for abelian-type generalized Hecke orbits~\cite{RichardYafaev2024,RichardYafaev2025}; no computable counts or similitude bounds. & Uniform weight-only \& $\widetilde{C}_1 D^{1/e}$ counts for $\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}}$ ($r\neq 8$), $\mathrm{poly}(D)$ Lie homomorphisms (all $x_0$), fixed-$\Lambda$ $\mathrm{poly}(D)$ integral $g',\lambda(g')$ (Hodge-generic $x_0$), $\Qbar$ heights (size $b_V,b_0$) (Theorem~\ref{thm:orth-hecke}). \\
\bottomrule
\end{tabular}
\medskip
\caption{Comparison between prior orthogonal unlikely-intersection results and Theorems~\ref{thm:picard}--\ref{thm:orth-hecke} (based on Theorem~\ref{thm:zp}).}
\label{tab:comparison}
\end{table}

Table~\ref{tab:comparison} summarizes the quantitative comparison across all three pillars.

\section{Pure Shimura Preliminaries and the Lie-Lattice Engine}\label{sec:engine}

We record the pure Shimura Lie-lattice formalism of~\cite{Alpoge2026} together with the five structural propositions (Propositions~\ref{prop:reductive}--\ref{prop:fg-degree}) used throughout Sections~\ref{sec:orth-engine}--\ref{sec:proof-hecke}.

\subsection{Pure Shimura Lie lattices and Theorem~\ref{thm:zp}}\label{subsec:formalism}
Let $n\ge 1$. An \emph{integer Lie lattice} of rank $n$ is a tuple $L=(c_1,\dots,c_n)$ of matrices $c_i\in M_n(\Z)$ satisfying skew-symmetry $(c_i)_{k,j}=-(c_j)_{k,i}$ and the Jacobi identity $c_ic_j-c_jc_i=\sum_{k=1}^n(c_i)_{k,j}c_k$. For any commutative ring $R$, the \emph{adjoint matrix} of $x=(x_1,\dots,x_n)\in R^n$ is $\ad_L(x):=\sum_{i=1}^n x_i c_i\in M_n(R)$, giving the Lie bracket $[x,y]_L:=\ad_L(x)y$, and the \emph{Killing matrix} $\kappa_L\in M_n(\Z)$ has entries $(\kappa_L)_{i,j}=\Tr(c_i c_j)$.

The \emph{period domain} of $L$ is
\begin{equation}\label{eq:period-domain}
  \cP(L):=\Bigl\{J\in\R^n:\ad_L(J)^3=-\ad_L(J)\;\text{ and }\;-\kappa_L\bigl(I_n+2\ad_L(J)^2\bigr)\succ 0\Bigr\}.
\end{equation}
For fixed $J_0\in\cP(L)$, let $D=D(L,J_0)$ be the connected component of $\cP(L)$ containing $J_0$, of complex dimension $d=d(L,J_0):=\frac{1}{2}\rank_\R(\ad_L(J_0))$. A \emph{frame matrix} at $J\in D$ is $B\in M_{n\times d}(\C)$ of rank $d$ with $\ad_L(J)B=iB$; write $\cF(D):=\{B\in M_{n\times d}(\C):\exists J\in D,\,\ad_L(J)B=iB,\,\rank B=d\}$ for the frame locus. An integer matrix $\gamma\in\GL_n(\Z)$ lies in $\Aut(L,J_0)$ if $\gamma\ad_L(x)=\ad_L(\gamma x)\gamma$ for all $x\in\Z^n$ and $\gamma\cdot D=D$. A subgroup $\Gamma\le\Aut(L,J_0)$ is \emph{arithmetic} of \emph{index at most $s$} if there is a finite set $T\subset\GL_n(\Z)$ with $|T|\le s$ covering $\Aut(L,J_0)/\Gamma$. For $M\ge 1$, the \emph{level-$M$ congruence subgroup} is
\begin{equation}\label{eq:congruence-sub}
  \Gamma(L,J_0;M):=\bigl\langle\gamma\in\Aut(L,J_0):\gamma\equiv I_n\pmod{M}\bigr\rangle.
\end{equation}
The lattice $L$ is \emph{$s$-small} if $n\le s$ and $|(c_i)_{j,k}|\le s$ for all $i,j,k$.

An \emph{automorphic form of canonical weight $k\in\N$}, written $f\in\cA_k(L,J_0,\Gamma)$, is a function $f:M_{n\times d}(\C)\to\C$ that is complex-analytic on $\cF(D)$, satisfies $f(Bg)(\det g)^k=f(B)$ for all $B\in\cF(D)$ and $g\in\GL_d(\C)$, satisfies $f(\gamma B)=f(B)$ for all $\gamma\in\Gamma$, and obeys Petersson boundedness: there exists $C\in\R$ such that for all $B\in\cF(D)$,
\begin{equation}\label{eq:petersson}
  |f(B)|^2\cdot\bigl|\det(B^*\kappa_L B)\bigr|^k\le C.
\end{equation}
Closed subsets, subvarieties (nonempty irreducible closed subsets), Krull dimension, special sets $S_0=\Gamma\cdot D_U$ ($D_U:=D\cap U_\R\neq\emptyset$ for a $\Q$-Lie subalgebra $U\le\Q^n$), defect $\defect(W):=\min\{\dim S_0:S_0\text{ special},\,W\subseteq S_0\}-\dim W$, optimal subvarieties $\Opt(V)$, and atypical subvarieties are defined directly from $\bigcup_{k\ge 0}\cA_k(L,J_0,\Gamma)$ as in Appendix~\ref{app:lean}.

For a tuple $\theta=(\theta_1,\dots,\theta_{r_\theta})$ of functions on $M_{n\times d}(\C)$, define $\cone_\theta(W):=\{s\cdot\theta(B):J\in W,\,B\text{ frame at }J,\,s\in\C^\times\}\subseteq\C^{r_\theta}$. An integer polynomial has \emph{size at most $R$} if its total degree and all coefficient absolute values are at most $R$. The tuple $\theta$ is a \emph{projective model of size $R$ over $\zeta\in\C$} for $(L,J_0,\Gamma_0)$ if $r_\theta\le R$; there exists $1\le k\le R$ with $\theta_i\in\cA_k(L,J_0,\Gamma_0)$ generating all $\cA_{kj}(L,J_0,\Gamma_0)$ locally as homogeneous quotients $P/Q$ on $\cone_\theta(D)$; $0\notin\cone_\theta(D)$; $\cone_\theta$ separates $\Gamma_0$-orbits; $\zeta$ is annihilated by a nonzero $P\in\Z[T]$ of size at most $R$; and $\cone_\theta(D)$ is cut out by sets $\cE,\cX\subset\Z[T,X_1,\dots,X_{r_\theta}]$ of size at most $R$ evaluated at $T=\zeta$.

A subfield $K\subset\C$ is \emph{finitely generated of degree at most $D_K$} (written $\deg_{\mathrm{fg}}(K)\le D_K$) if there exist $m\in\N$ and an algebraically independent tuple $t=(t_1,\dots,t_m)\in K^m$ over $\Q$ such that $[K:\Q(t)]\le D_K$. A closed subset $V\subseteq D$ is \emph{cut out over $K$ in degree at most $\delta$} (relative to $\theta$) if it is the zero locus on $\cone_\theta$ of polynomials in $K[X_1,\dots,X_{r_\theta}]$ of degree at most $\delta$, and \emph{cut out over integers of size at most $b$} if there exists $\eta\in\Qbar$ annihilated by a nonzero $P_\eta\in\Z[T]$ of size at most $b$ such that $V$ is cut out on $\cone_\theta$ by polynomials $P(\eta,X_1,\dots,X_{r_\theta})=0$ with $P\in\Z[T,X_1,\dots,X_{r_\theta}]$ of size at most $b$ (as formalized in Appendix~\ref{app:lean}). A special subvariety $S_0=\Gamma\cdot D_U$ has \emph{complexity at most $\omega$} (written $\comp(S_0)\le\omega$) if $U=\spn_\Q(A)$ for some $A\subseteq\Z^n$ with $\|a\|_\infty\le\omega$ for all $a\in A$. Define $\ack(0,m)=m+1$, $\ack(k+1,0)=\ack(k,1)$, $\ack(k+1,m+1)=\ack(k,\ack(k+1,m))$, $\tower_0(x)=x$, $\tower_{k+1}(x)=2^{\tower_k(x)}$, and
\begin{equation}\label{eq:ack-tower}
  A(s):=\ack(20,s+9),\qquad T_n(\kappa,\delta,e):=\tower_{n^2+99}(\delta+e+\kappa).
\end{equation}

\begin{theorem}[Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}; see Appendix~\ref{app:lean}]\label{thm:zp}
Let $L$ be an $s$-small integer Lie lattice of rank $n$, $J_0\in\cP(L)$, and $\Gamma\le\Aut(L,J_0)$ an arithmetic subgroup of index at most $s$.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Pure Shimura Zilber--Pink and well-definedness.} Every $\Gamma$-orbit $\Gamma\cdot J$ and every special set $S_0$ is a subvariety of $D$; $\dim D=d(L,J_0)$; every subvariety $W\subseteq D$ lies in a unique smallest special subvariety $\langle W\rangle_{\mathrm{sp}}$; every subvariety $V\subseteq D$ has finitely many optimal subvarieties; and every atypical subvariety for $(S_0,V)$ lies in one of finitely many maximal atypical subvarieties.
  \item \emph{Weight-only uniform effective bound.} Every closed $V\subseteq D$ is cut out in finite weight, and whenever $V$ is cut out in weight at most $\delta$, $|\Opt(V)|\le\ack(22,\delta+s+1)$ and every $W\in\Opt(V)$ is an irreducible component of a closed subset cut out in weight at most $\ack(22,\delta+s+1)$.
  \item \emph{Existence of height-bounded models.} For every $M$ with $0<M\le s$ and $3\mid M$, there exist $r_\theta\in\N$, $\zeta\in\Qbar$, and a projective model $\theta$ of size $A(s)$ over $\zeta$ for $(L,J_0,\Gamma\cap\Gamma(L,J_0;M))$ such that, setting $\kappa_s:=A(A(s))$, $C_{n,s}(\delta,e):=T_n(\kappa_s,\delta,e)$, and $c_s(b):=A^{\circ 12}(b+s)$, for every $\Gamma$-closed $V\subseteq D$:
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Model bound:} whenever $V$ is cut out in $\theta$ over $K\ni\zeta$ with $\deg_{\mathrm{fg}}(K)\le D_K$ in degree at most $\delta$, for every $e\ge 1$, $|\Opt_\Gamma(V)|\le C_{n,s}(\delta,e)\,D_K^{1/e}$, every $W\in\Opt_\Gamma(V)$ is a component of a closed $Z$ cut out over $K$ in degree at most $C_{n,s}(\delta,e)\,D_K^{1/e}$, and $\comp(\langle W\rangle_{\mathrm{sp}})\le(C_{n,s}(\delta,1)\,D_K)^{\kappa_s}$.
    \item \emph{Optimal heights:} whenever $V$ is cut out over integers of size at most $b$, $|\Opt_\Gamma(V)|\le c_s(b)$, every $W\in\Opt_\Gamma(V)$ is cut out over integers of size at most $c_s(b)$, and whenever $\dim W=0$, every $x\in\cone_\theta(W)$ and all $i,j$ with $x_j\neq 0$ satisfy that $x_i/x_j\in\Qbar$ is a root of a nonzero integer polynomial of size at most $c_s(b)$.
  \end{itemize}
  \item \emph{Arbitrary projective-model transfer.} If $\theta$ is any projective model of size at most $s$ over $\zeta$ for $(L,J_0,\Gamma\cap\Gamma(L,J_0;M))$, then there exists $\xi\in\Qbar$ such that $\theta$ is a projective model of size $A(s)$ over $\xi$ obeying the exact same model bound \textup{(}over $K\ni\xi$\textup{)} and optimal heights bound \textup{(}with $c_s(b)=A^{\circ 12}(b+s)$\textup{)}.
\end{enumerate}
\end{theorem}

Note that part~\textup{(1)} of Theorem~\ref{thm:zp} holds for every arithmetic subgroup $\Gamma\le\Aut(L,J_0)$ without requiring the smallness or index parameter $s$ (as transcribed in Appendix~\ref{app:lean}, whereas parts~\textup{(2)}--\textup{(4)} use $s$).

\subsection{Structural propositions of the Lie-lattice engine}\label{subsec:engine-props}

\begin{proposition}[Automatic reductivity and connected Shimura correspondence]\label{prop:reductive}
Let $L$ be an integer Lie lattice of rank $n$ with $J_0\in\cP(L)$ and arithmetic subgroup $\Gamma\le\Aut(L,J_0)$.
\begin{enumerate}[leftmargin=2em]
  \item $L_\Q$ is semisimple, and for every $J\in D(L,J_0)$, $\theta_J:=I_n+2\ad_L(J)^2$ is a Cartan involution of $L_\R$ with decomposition $L_\R=\fk_J\oplus\fp_J$, where $\fk_J=\ker(\ad_L(J))$ is maximal compact \textup{(}$\kappa_L|_{\fk_J}\prec 0$\textup{)} and $\fp_J=\ker(\ad_L(J)^2+I_n)$ carries the complex structure $\ad_L(J)|_{\fp_J}$ \textup{(}$\kappa_L|_{\fp_J}\succ 0$\textup{)}.
  \item Every $\Q$-Lie subalgebra $U\le L_\Q$ with $D_U\neq\emptyset$ is reductive, with compact center $\fz(U_\R)\subseteq\fk_{J'}$ \textup{(}for any $J'\in D_U$\textup{)} and semisimple derived ideal $U^{\mathrm{ss}}:=[U,U]$ satisfying $U_\R\cap\fp_{J'}=U^{\mathrm{ss}}_\R\cap\fp_{J'}$.
  \item Based on Theorem~\ref{thm:zp}(1), for $H_U^{\mathrm{ss}}\le\Aut(L_\Q)$ the connected semisimple $\Q$-subgroup with Lie algebra $\ad_{L_\Q}(U^{\mathrm{ss}})$, every connected component of $D_U$ is an orbit $H_U^{\mathrm{ss}}(\R)^+\cdot J'$ of complex dimension $\frac{1}{2}\dim_\R(U_\R\cap\fp_{J'})$, and $S_0=\Gamma\cdot D_U$ descends to a connected special subvariety of $\Gamma\backslash D$~\cite{Moonen1998,UllmoYafaev2011}.
\end{enumerate}
\end{proposition}

\begin{proof}
(1) By~\eqref{eq:period-domain}, $B_{\theta_J}(u,v):=-u^\top\kappa_L\theta_J v$ is symmetric positive definite on $L_\R$, so $\kappa_L$ is nondegenerate and $L_\Q$ is semisimple by Cartan's criterion. Since $\ad_L(J)^3=-\ad_L(J)$, $L_\R=\fk_J\oplus\fp_J$ with $\theta_J=+I$ on $\fk_J$ and $-I$ on $\fp_J$, giving $\kappa_L|_{\fk_J}\prec 0$, $\kappa_L|_{\fp_J}\succ 0$, and $\theta_J=\exp(\pi\ad_L(J))\in\Aut(L_\R)$.

(2) Fix $J'\in D_U\subseteq U_\R$. Then $\theta_{J'}$ stabilizes $U_\R$, and for $\theta_{J'}(x)=\varepsilon x$ ($\varepsilon\in\{\pm 1\}$), $B_{\theta_{J'}}(\ad_L(x)u,v)=-\varepsilon B_{\theta_{J'}}(u,\ad_L(x)v)$, so $\ad_{U_\R}(x)$ is diagonalizable over $\C$. Splitting the $\theta_{J'}$-stable nilradical $\fn=\fn_+\oplus\fn_-$ shows every $x\in\fn_\pm$ is both nilpotent and diagonalizable, hence central in $U_\R$; applying the same argument to the solvable radical $\fr$ gives $[\fr,\fr]\subseteq\fn\subseteq\fz(U_\R)$ and hence $\fr=\fz(U_\R)$. Thus $U$ is reductive, $\fz(U_\R)\subseteq\fk_{J'}$, and $U_\R\cap\fp_{J'}=U^{\mathrm{ss}}_\R\cap\fp_{J'}$.

(3) Decomposing $L_\C=\bigoplus_\alpha(V_\alpha\otimes M_\alpha)$ into isotypic components for $U^{\mathrm{ss}}_\C$ and simultaneously diagonalizing the commuting $B_{\theta_{J'}}$-skew-adjoint family $\{\ad_L(z)|_{M_\alpha}:z\in\fz(U_\R)\}$ in a fixed eigenbasis $\{v_{\alpha,\beta}\}$ of $M_\alpha$ splits $L_\C=\bigoplus_{\alpha,\beta}W_{\alpha,\beta}$ ($W_{\alpha,\beta}:=V_\alpha\otimes\C v_{\alpha,\beta}$). On each $W_{\alpha,\beta}$, every $J''=J''_{\fz}+J''_{\mathrm{ss}}\in D_U$ acts by $\ad_L(J''_{\fz})|_{W_{\alpha,\beta}}=\chi_{\alpha,\beta}(J''_{\fz})\id$ with $\chi_{\alpha,\beta}(J''_{\fz})=\frac{1}{\dim V_\alpha}\Tr_{W_{\alpha,\beta}}(\ad_L(J''))\in\frac{i}{\dim V_\alpha}\Z$. Continuity forces $J''_{\fz}$ to be locally constant on $D_U$, while $H_U^{\mathrm{ss}}(\R)^+$ acts transitively on the connected component of $J''_{\mathrm{ss}}$ with stabilizer algebra $U^{\mathrm{ss}}_\R\cap\fk_{J'}$. By Theorem~\ref{thm:zp}(1), $\Gamma\cdot D_U$ is an irreducible special subvariety.
\end{proof}

\begin{proposition}[Direct-sum Lie lattices and congruence stabilization]\label{prop:direct-sum}
For $m\ge 2$, let $(L_a,J_a,\Gamma_a)$ \textup{(}$1\le a\le m$\textup{)} be $s_a$-small pure Shimura data of ranks $n_a$ and indices at most $s_a$, and set $L:=\bigoplus_{a=1}^m L_a$ \textup{(}rank $N=\sum n_a$\textup{)}, $J_0:=(J_1,\dots,J_m)$, and $\Gamma:=\prod_{a=1}^m\Gamma_a$.
\begin{enumerate}[leftmargin=2em]
  \item $L$ is $\max(N,s_1,\dots,s_m)$-small, $D(L,J_0)=\prod_{a=1}^m D(L_a,J_a)$, and if $L_\Q$ has $r_{\mathrm{id}}$ simple $\Q$-ideals, then $[\Aut(L,J_0):\Gamma]\le r_{\mathrm{id}}!\prod_{a=1}^m s_a$.
  \item For every $M\ge 3$, every $\gamma\in\Aut(L,J_0)\cap\Gamma(L,J_0;M)$ stabilizes each summand $L_a$ individually, so $\Gamma\cap\Gamma(L,J_0;M)=\prod_{a=1}^m(\Gamma_a\cap\Gamma(L_a,J_a;M))$.
\end{enumerate}
\end{proposition}

\begin{proof}
Block-diagonality gives (1)'s smallness and domain product; any $\gamma\in\Aut(L,J_0)$ permutes the $r_{\mathrm{id}}$ simple $\Q$-ideals of $L_\Q$, and the subgroup $H$ stabilizing every $(L_a)_\Q$ stabilizes each saturated summand $L_a=(L_a)_\Q\cap\Z^N$, so $H=\prod_a\Aut(L_a,J_a)$ and $[\Aut(L,J_0):H]\le r_{\mathrm{id}}!$. If $\gamma\equiv I_N\pmod M$ ($M\ge 2$) sent a simple ideal $\fg_b\subseteq(L_a)_\Q$ into $(L_{a'})_\Q$ ($a'\neq a$), projecting a primitive nonzero $v\in\fg_b\cap L_a$ onto $L_a$ would yield $0\equiv v\pmod M$, contradiction; this gives (2).
\end{proof}

\begin{proposition}[Canonical weight dictionary and exterior products]\label{prop:weight-dict}
Let $(L,J_0,\Gamma)$ be a pure Shimura datum with Hermitian symmetric domain $D$ of complex dimension $d$.
\begin{enumerate}[leftmargin=2em]
  \item For every frame $B\in\cF(D)$ at $J$, $H_J(B):=B^*\kappa_L B$ is Hermitian positive definite, and $|f(B)|^2(\det H_J(B))^k$ is $\GL_d(\C)$-invariant.
  \item The space of restrictions of forms in $\cA_k(L,J_0,\Gamma)$ to $\cF(D)$ is canonically isomorphic to the space of $\Gamma$-invariant holomorphic sections $\omega\in H^0(D,K_D^{\otimes k})^\Gamma$ with bounded Petersson norm on $D$. In particular, on $\mathfrak{so}(\Lambda)$ of signature $(2,m)$ \textup{(}$d=m\ge 3$\textup{)}, canonical weight $k$ corresponds to orthogonal weight $mk$ with character $\det^k$ \textup{(}trivial on $\SO^+(\Lambda)$ and for all even $k$\textup{)}, and every orthogonal cusp form of weight $mk$ and character $\det^k$ satisfies~\eqref{eq:petersson}.
  \item For $L=\bigoplus_{a=1}^m L_a$ and $\Gamma=\prod_{a=1}^m\Gamma_a$, if $f_a\in\cA_k(L_a,J_a,\Gamma_a)$, then the exterior product defined on frames $B=\diag(B_1,\dots,B_m)g\in\cF(D)$ \textup{(}$B_a\in\cF(D_a)$, $g\in\GL_d(\C)$\textup{)} by $F(B):=(\det g)^{-k}\prod_{a=1}^m f_a(B_a)$ is well-defined and lies in $\cA_k(L,J_0,\Gamma)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)--(2) Columns of $B$ lie in $\fp_J^+$ ($v=u-i\ad_L(J)u$, $u\in\fp_J$), so $v^*\kappa_L v=2u^\top\kappa_L u>0$ by Proposition~\ref{prop:reductive}(1), and $\det H_J(Bg)=|\det g|^2\det H_J(B)$ cancels $|f(Bg)|^2=|\det g|^{-2k}|f(B)|^2$. Via the Borel embedding $D\hookrightarrow\check D$, $\kappa_L$ identifies $\fp_J^+\cong T_J^{*1,0}D$, identifying $\cA_k|_{\cF(D)}$ with Petersson-bounded sections in $H^0(D,K_D^{\otimes k})^\Gamma$; on the type-IV domain $\cD_\Lambda^+$ of $\OO^+(\Lambda_\R)$ ($m\ge 3$), the tautological bundle $\cL:=\cO_{\PP(\Lambda_\C)}(-1)|_{\cD_\Lambda^+}$ satisfies $T_{[\omega]}^{1,0}\cD_\Lambda^+=\Hom(\C\omega,\omega^\perp/\C\omega)$ and $\det(\omega^\perp/\C\omega)\cong\det(\Lambda_\C)$ equivariantly, giving $K_D\cong\cL^{\otimes m}\otimes\det$ (on which $-I_r$ acts by $(-1)^{mk}(-1)^{(m+2)k}=+1$ for every $k$), so canonical weight $k$ corresponds to orthogonal weight $mk$ with character $\det^k$, and orthogonal cusp forms of weight $mk$ and character $\det^k$ decay exponentially toward all boundary components~\cite{BailyBorel1966}.

(3) Every frame $B\in\cF(D)$ at $(J_1,\dots,J_m)$ has the form $B=\diag(B_1,\dots,B_m)g$ ($B_a\in\cF(D_a)$, $g\in\GL_d(\C)$), unique up to $(B_a,g)\mapsto(B_ah_a,\diag(h_1,\dots,h_m)^{-1}g)$ ($h_a\in\GL_{d_a}(\C)$), under which $(\det g)^{-k}\prod_a f_a(B_a)$ is invariant by weight-$k$ transformation of each $f_a$; choosing local holomorphic frames of the factor eigenbundles makes $g$ holomorphic with $\det g\neq 0$, so $F$ is holomorphic on $\cF(D)$. Moreover, $\det(B^*\kappa_L B)=|\det g|^2\prod_a\det(B_a^*\kappa_{L_a}B_a)$ cancels $|(\det g)^{-k}|^2$, giving~\eqref{eq:petersson} with $C=\prod_a C_a$.
\end{proof}

\begin{proposition}[Normal-core finite-index descent and optimal pullback]\label{prop:descent}
Let $\Gamma'\le\Gamma\le\Aut(L,J_0)$ have finite index $I=[\Gamma:\Gamma']$, with finite morphism $\pi:S':=\Gamma'\backslash D\to S:=\Gamma\backslash D$.
\begin{enumerate}[leftmargin=2em]
  \item A subset $W\subseteq D$ is $\Gamma$-closed \textup{(}resp.\ $\Gamma$-special\textup{)} if and only if it is $\Gamma$-invariant and $\Gamma'$-closed \textup{(}resp.\ $W=\Gamma\cdot W'$ for a $\Gamma'$-special $W'$\textup{)}. Based on Theorem~\ref{thm:zp}(1), for any $\Gamma$-subvariety $V\subseteq D$ and any irreducible $\Gamma'$-component $V'$ of $V$ \textup{(}automatically $\Gamma\cdot V'=V$\textup{)}, every $W\in\Opt_\Gamma(V)$ has the form $W=\Gamma\cdot W'$ for at least one and at most $I$ subvarieties $W'\in\Opt_{\Gamma'}(V')$, preserving dimension, special closure up to $\Gamma$, and defect $\defect_{\Gamma'}(W')=\defect_\Gamma(W)$.
  \item In particular, $|\Opt_\Gamma(V)|\le|\Opt_{\Gamma'}(V')|$, and every $\Gamma$-special $S_0\subseteq D$ satisfies
  \begin{equation}\label{eq:comp-min}
    \comp_\Gamma(S_0)=\min\bigl\{\comp_{\Gamma'}(S'_0):S'_0\text{ is }\Gamma'\text{-special with }\Gamma\cdot S'_0=S_0\bigr\}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
Let $\Gamma'':=\bigcap_{\gamma\in\Gamma/\Gamma'}\gamma\Gamma'\gamma^{-1}\trianglelefteq\Gamma$ be the \emph{normal core} of $\Gamma'$ in $\Gamma$ ($I'':=[\Gamma:\Gamma'']\le I!$). If $Z$ is $\Gamma'$-closed, it is $\Gamma''$-closed; by normality of $\Gamma''\trianglelefteq\Gamma$, every translate $tZ$ is $\Gamma''$-closed, so $\widetilde Z:=\Gamma\cdot Z=\bigcup_{t\in\Gamma/\Gamma''}tZ$ is $\Gamma''$-closed, and elementary symmetric polynomials in $\{h\circ t^{-1}\}$ for vanishing $\Gamma''$-forms $h$ cut out $\widetilde Z$ by $\Gamma$-forms. Transitivity of $\Gamma/\Gamma''$ on $\Gamma''$-components of $V$ gives $\Gamma\cdot V'=V$ and shows each $\Gamma$-subvariety $W$ has at most $I=|\Gamma'\backslash\Gamma|$ $\Gamma'$-components via right-coset representatives $\Gamma'\backslash\Gamma$. Right-coset decomposition $\Gamma\cdot D_U=\bigcup_{\gamma\in\Gamma'\backslash\Gamma}\Gamma'\cdot D_{\gamma U}$ preserves defect and gives $W'\in\Opt_{\Gamma'}(V')$ for every $W\in\Opt_\Gamma(V)$, as well as~\eqref{eq:comp-min}.
\end{proof}

\begin{proposition}[Finitely generated field-degree calculus]\label{prop:fg-degree}
If $K_1\subset\C$ satisfies $\deg_{\mathrm{fg}}(K_1)\le D_1$ and $L/K_1$ is a finite extension of degree $d_0=[L:K_1]$, then $\deg_{\mathrm{fg}}(L)\le d_0 D_1$. In particular, adjoining $\xi\in\Qbar$ annihilated by a polynomial of degree at most $R$ yields $\deg_{\mathrm{fg}}(K_1(\xi))\le R D_1$.
\end{proposition}

\begin{proof}
If $t\in K_1^m$ is algebraically independent over $\Q$ with $[K_1:\Q(t)]\le D_1$, then $t\in L^m$ satisfies $[L:\Q(t)]=[L:K_1][K_1:\Q(t)]\le d_0 D_1$.
\end{proof}

\section{Orthogonal Lie Lattices, Zarhin Classification, and Compact-Factor Stripping}\label{sec:orth-engine}

Let $(\Lambda,Q)$ be a nondegenerate even integral lattice of signature $(2,m)$ with $m\ge 3$ and rank $r:=m+2\ge 5$, represented in a fixed $\Z$-basis by a symmetric matrix $Q\in M_r(\Z)$ with even diagonal entries, determinant $D_\Lambda:=|\det Q|\ge 1$, and sup-norm $\|Q\|_\infty:=\max_{1\le u,v\le r}|Q_{uv}|$. Set $n:=\binom{r}{2}=(m+2)(m+1)/2$. Our three primary geometric realizations are:
\begin{enumerate}[leftmargin=2em]
  \item \emph{Primitively polarized K3 surfaces of degree $2d$ \textup{(}$d\ge 1$\textup{)}:} $\Lambda_{2d}:=U^{\oplus 2}\oplus E_8(-1)^{\oplus 2}\oplus\langle -2d\rangle$ of signature $(2,19)$ ($r=21$, $m=19$, $n=210$, $D_{\Lambda_{2d}}=2d$; since $\|Q_U\|_\infty=1$ and $\|Q_{E_8(-1)}\|_\infty=2$, $\|Q_{2d}\|_\infty=\max(2,2d)=2d$).
  \item \emph{Smooth cubic fourfolds in $\PP^5$:} $\Lambda_{\mathrm{cub}}:=U^{\oplus 2}\oplus E_8(-1)^{\oplus 2}\oplus A_2(-1)\cong H^4(Y,\Z)_{\mathrm{prim}}(-1)$ of signature $(2,20)$ ($r=22$, $m=20$, $n=231$, $D_{\Lambda_{\mathrm{cub}}}=3$, $\|Q_{\mathrm{cub}}\|_\infty=2$).
  \item \emph{Polarized hyperk\"ahler manifolds of $\mathrm{K3}^{[t]}$-type \textup{(}$t\ge 2$\textup{)}:} $\Lambda_h:=h^\perp\subset L:=U^{\oplus 3}\oplus E_8(-1)^{\oplus 2}\oplus\langle -2(t-1)\rangle$ for a primitive polarization $h$ of Beauville--Bogomolov square $2d$ and divisibility $\gamma\mid\gcd(2d,2(t-1))$, of signature $(2,20)$ ($r=22$, $m=20$, $n=231$). By Markman~\cite[Theorem~8.4 and Lemma~9.2]{Markman2011} and Verbitsky~\cite{Verbitsky2013}, the polarized monodromy group is $\Mon^2(L,h):=\Stab_{\widehat{\OO}^+(L)}(h)\le\OO^+(\Lambda_h)$ where $\widehat{\OO}^+(L):=\{g\in\OO^+(L):g|_{A_L}=\pm\id_{A_L}\}$; every $g\in\widetilde{\OO}^+(\Lambda_h)$ extends by $\id_{\Z h}$ to $\tilde g\in\OO^+(L)$~\cite[Proposition~1.5.1]{Nikulin1980} with $\tilde g(v)-v=g(v_2)-v_2\in\Lambda_h\subset L$ for all $v=v_1+v_2\in L^\vee\subset(\Z h)^\vee\oplus\Lambda_h^\vee$, giving $\widetilde{\OO}^+(\Lambda_h)\le\Mon^2(L,h)\le\OO^+(\Lambda_h)$ and hence $\Gamma_{\Lambda_h}\le\Gamma_{\mathrm{mon}}:=\Ad(\Mon^2(L,h))\le\Aut^+(\cL_{Q_h})$ with $[\Aut^+(\cL_{Q_h}):\Gamma_{\mathrm{mon}}]\le[\Aut^+(\cL_{Q_h}):\Gamma_{\Lambda_h}]\le|\OO(A_{\Lambda_h})|\le D_{\Lambda_h}^{\lceil\log_2(D_{\Lambda_h}+1)\rceil}$.
\end{enumerate}

For $1\le a<b\le r$, let $E_{ab}\in M_r(\Z)$ be the $(a,b)$ matrix unit, and define
\begin{equation}\label{eq:lq-def}
  X_{ab}:=(E_{ab}-E_{ba})Q,\qquad
  \cL_Q:=\bigoplus_{1\le a<b\le r}\Z X_{ab}\subset\mathfrak{so}(Q)_\Q:=\{X\in M_r(\Q):X^\top Q+QX=0\},
\end{equation}
with skew-symmetric convention $X_{ba}:=-X_{ab}$ and $X_{aa}:=0$.

\subsection{Explicit orthogonal Lie lattice and arithmetic index}\label{subsec:orth-lattice}

\begin{lemma}[Orthogonal Lie lattice, period domain, and exact automorphism group]\label{lem:orth-lattice}
Let $(\Lambda,Q)$ be an even integral lattice of signature $(2,m)$ with $m\ge 3$ \textup{(}$r=m+2\ge 5$, $n=\binom{r}{2}$\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Lie lattice and smallness.} For all $1\le a<b\le r$ and $1\le c<d\le r$,
  \begin{equation}\label{eq:orth-bracket}
    [X_{ab},X_{cd}]=Q_{bc}X_{ad}-Q_{bd}X_{ac}-Q_{ac}X_{bd}+Q_{ad}X_{bc},
  \end{equation}
  where the four unordered index pairs $\{a,d\},\{a,c\},\{b,d\},\{b,c\}$ are pairwise distinct whenever $(a,b)\neq(c,d)$. Thus $\cL_Q$ defines an $s_{\mathrm{sm}}(\Lambda)$-small integer Lie lattice of rank $n$ with
  \begin{equation}\label{eq:orth-small}
    s_{\mathrm{sm}}(\Lambda):=\max\!\left(\binom{r}{2},\,\|Q\|_\infty\right).
  \end{equation}
  \item \emph{Killing form and period domain.} On $\mathfrak{so}(Q)_\R\cong\mathfrak{so}(2,m)$, $\kappa(X,Y)=m\Tr(XY)$. In an orthonormal $\R$-basis $\{e_1,e_2,f_1,\dots,f_m\}$ of $\Lambda_\R$ where $Q=\diag(+1,+1,-1,\dots,-1)$, the operator $J_0\in\mathfrak{so}(Q)_\R$ sending $e_1\mapsto e_2$, $e_2\mapsto -e_1$, $f_j\mapsto 0$ satisfies $J_0\in\cP(\cL_Q)$ and $d(\cL_Q,J_0)=m$. Sending $[\omega]\in\cD_\Lambda^+$ to the unique rotation $J_\omega\in\mathfrak{so}(P_\omega)\subset\mathfrak{so}(\Lambda_\R)$ on $P_\omega=\spn_\R(\operatorname{Re}\omega,\operatorname{Im}\omega)$ with $J_\omega(\omega)=+i\omega$ is an $\OO^+(\Lambda_\R)$-equivariant biholomorphism from
  \begin{equation}\label{eq:orth-domain}
    \cD_\Lambda^+:=\bigl\{[\omega]\in\PP(\Lambda_\C):(\omega,\omega)_Q=0,\;(\omega,\bar\omega)_Q>0\bigr\}^+
  \end{equation}
  onto $D(\cL_Q,J_0)$.
  \item \emph{Exact integral automorphism group.} For every $\gamma\in\OO^+(\Lambda)$, $\Ad(\gamma)(AQ)=(\gamma A\gamma^\top)Q$, i.e.\ $\Ad(\gamma)=\bigwedge^2\gamma\in\GL_n(\Z)$. Whenever $r\neq 8$ \textup{(}in particular for $r=21$ and $r=22$\textup{)},
  \begin{equation}\label{eq:orth-aut}
    \OO^+(\Lambda)/\{\pm I_r\}\xrightarrow{\;\sim\;}\Aut^+(\cL_Q):=\Aut(\cL_Q,J_0).
  \end{equation}
  \textup{(}For $r=8$, $[\Aut^+(\cL_Q):\Ad(\OO^+(\Lambda))]\le 3$ by $D_4$-triality.\textup{)}
  \item \emph{Explicit arithmetic index bounds.} Let $\widetilde{\OO}^+(\Lambda):=\ker(\OO^+(\Lambda)\to\OO(A_\Lambda))$ where $A_\Lambda:=\Lambda^\vee/\Lambda$ \textup{(}$|A_\Lambda|=D_\Lambda$\textup{)}, and set $\Gamma_\Lambda:=\Ad(\widetilde{\OO}^+(\Lambda))\le\Aut^+(\cL_Q)$. Then:
  \begin{itemize}[leftmargin=1.6em]
    \item for every even lattice $\Lambda$ of signature $(2,m)$ \textup{(}$m\ge 3$\textup{)}, $\Gamma_\Lambda$ has index at most $s_{\mathrm{idx}}(\Lambda)\le 3\,|\OO(A_\Lambda)|\le 3\,D_\Lambda^{\lceil\log_2(D_\Lambda+1)\rceil}$ \textup{(}omitting the factor $3$ when $r\neq 8$\textup{)};
    \item for the polarized K3 lattice $\Lambda_{2d}$ \textup{(}$d\ge 1$\textup{)}, $|\OO(A_{\Lambda_{2d}})|=2^{\omega(d)}$ and $[\Aut^+(\cL_{2d}):\Gamma_{2d}]=1$ for $d=1$, resp.\ $2^{\omega(d)-1}\le d$ for $d\ge 2$, so both smallness and index hold with $s_{\mathrm{K3}}(d)=\max(210,2d)$;
    \item for $\Lambda_{\mathrm{cub}}$, $A_{\Lambda_{\mathrm{cub}}}\cong\Z/3\Z$ and $-I_{22}$ induces $-1$ on $A_{\Lambda_{\mathrm{cub}}}$, so $[\Aut^+(\cL_{\mathrm{cub}}):\Gamma_{\mathrm{cub}}]=1$ and both smallness and index hold with $s_{\mathrm{cub}}=231$.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The map $A\mapsto AQ$ is a $\Q$-linear isomorphism $\Skew_r(\Q)\xrightarrow{\sim}\mathfrak{so}(Q)_\Q$ taking $\{E_{ab}-E_{ba}\}$ to $\{X_{ab}\}$. Expanding $(E_{ab}-E_{ba})Q(E_{cd}-E_{dc})-(E_{cd}-E_{dc})Q(E_{ab}-E_{ba})$ via $E_{pq}QE_{uv}=Q_{qu}E_{pv}$ and $Q^\top=Q$ and right-multiplying by $Q$ yields~\eqref{eq:orth-bracket}. If $(a,b)\neq(c,d)$ with $a<b$ and $c<d$, then equality among any two of $\{a,d\},\{a,c\},\{b,d\},\{b,c\}$ forces either $a=b$, $c=d$, $(a,b)=(c,d)$, or $a=d$ and $b=c$ (contradicting $a<b=c<d=a$). Thus every structure constant lies in $\{0,\pm Q_{uv}\}$, giving~\eqref{eq:orth-small}.

(2) Since $\mathfrak{so}(Q)_\C\cong\mathfrak{so}_r(\C)$ is simple ($r\ge 5$), $\kappa(X,Y)$ is a multiple of $\Tr(XY)$; testing on $E_{12}-E_{21}$ gives $\Tr((E_{12}-E_{21})^2)=-2$ while $\ad(E_{12}-E_{21})^2$ acts as $-1$ on the $2(r-2)$ vectors $E_{1j}-E_{j1},E_{2j}-E_{j2}$ ($3\le j\le r$) and $0$ on the rest, so $\kappa(X,Y)=(r-2)\Tr(XY)=m\Tr(XY)$. In the orthonormal basis $\{e_1,e_2,f_1,\dots,f_m\}$, $\mathfrak{so}(2,m)=\fk\oplus\fp$ with $\fk=\{\diag(A,D):A\in\mathfrak{so}_2(\R),\,D\in\mathfrak{so}_m(\R)\}$ and $\fp=\{\bigl(\begin{smallmatrix}0&B^\top\\B&0\end{smallmatrix}\bigr):B\in M_{m\times 2}(\R)\}$. Writing $J_0=\diag(J_2,0_m)$ with $J_2=\bigl(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\bigr)$, direct computation gives $[J_0,\fk]=0$, $\ad(J_0)^2|_\fp=-\id_\fp$, $-\kappa(X,(1+2\ad(J_0)^2)X)=m(\|A\|_F^2+\|D\|_F^2)>0$ for nonzero $X\in\fk$, and $2m\|B\|_F^2>0$ for nonzero $X\in\fp$. Thus $J_0\in\cP(\cL_Q)$ with complex dimension $\frac{1}{2}\dim_\R\fp=m$. For every $J\in\cP(\cL_Q)$, the $1$-dimensional center of $\fk_J\cong\mathfrak{so}(2)\oplus\mathfrak{so}(m)$ is spanned by $J$, uniquely determining the oriented positive $2$-plane $P_J:=\im(J)\subset\Lambda_\R$ and its $+i$-eigenvector $[\omega]\in\cD_\Lambda^+$; conversely $\fp_{J_\omega}^+=\{(\omega w^\top-w\omega^\top)Q:w\in\omega^\perp\}\cong\C\omega\otimes(\omega^\perp/\C\omega)=T_{[\omega]}^{*1,0}\cD_\Lambda^+$ varies holomorphically in $[\omega]$.

(3) If $\gamma\in\OO^+(\Lambda)$, then $Q\gamma^{-1}=\gamma^\top Q$ gives $\gamma(AQ)\gamma^{-1}=(\gamma A\gamma^\top)Q$, so $\Ad(\gamma)=\bigwedge^2\gamma\in\GL_n(\Z)$ with kernel $\{\pm I_r\}$. Conversely, let $\eta\in\Aut^+(\cL_Q)$. For $r\ge 5$, $r\neq 8$, $\Aut(\mathfrak{so}(Q)_\C)=\PGO(Q)_\C$ (for odd $r$, $\Out(B_{(r-1)/2})=1$; for $r=6$, $\mathfrak{so}_6(\C)\cong\mathfrak{sl}_4(\C)$ has $\Out(D_3)=\Out(A_3)\cong\Z/2\Z$ realized by reflections in $\OO(Q)_\C\setminus\SO(Q)_\C$; and for even $r\ge 10$, $\Out(D_{r/2})\cong\Z/2\Z$ is likewise realized by reflections in $\OO(Q)_\C\setminus\SO(Q)_\C$), so $\eta_\Q\in\PGO(Q)(\Q)$. From $1\to\mathbb{G}_m\to\GO(Q)\xrightarrow{\Ad}\PGO(Q)\to 1$ and Hilbert's Theorem~90 ($H^1(\Q,\mathbb{G}_m)=0$), $\eta_\Q=\Ad(g)$ for some $g\in\GO(Q)(\Q)$ with $g^\top Qg=\lambda Q$ ($\lambda\in\Q^\times$). Since $m\ge 3>2$, signature $(2,m)\neq(m,2)$ forces $\lambda>0$. Moreover $\Ad(g)(AQ)=(\lambda^{-1}gAg^\top)Q$, so $\eta\in\GL_n(\Z)$ says $\lambda^{-1}\bigwedge^2 g\in\GL(\bigwedge^2\Z^r)$. For every prime $p$, writing $g=u_1\diag(p^{a_1},\dots,p^{a_r})u_2$ over $\Z_p$ ($u_1,u_2\in\GL_r(\Z_p)$), $\Z_p$-unimodularity of $\lambda^{-1}\bigwedge^2 g$ forces $a_i+a_j=v_p(\lambda)$ for all $1\le i<j\le r$. Since $r\ge 3$, $a_1=\dots=a_r=\frac{1}{2}v_p(\lambda)\in\Z$ for all $p$, so $\lambda=c^2$ ($c\in\Q_{>0}$) and $g_0:=c^{-1}g\in\GL_r(\Z)\cap\OO(Q_\Q)=\OO(\Lambda)$ satisfies $\Ad(g_0)=\eta$. Since $\eta$ preserves $D(\cL_Q,J_0)$, $g_0\in\OO^+(\Lambda)$, proving~\eqref{eq:orth-aut}. For $r=8$ ($D_4$), $|\Out(D_4)|=|S_3|=6$ and reflections in $\OO(Q)_\C\setminus\SO(Q)_\C$ realize an order-$2$ subgroup, so $[\Aut(\mathfrak{so}(Q)_\C):\PGO(Q)_\C]=6/2=3$; since $\Aut^+(\cL_Q)\cap\PGO(Q)(\Q)=\Ad(\OO^+(\Lambda))$ by the exact same argument, $[\Aut^+(\cL_Q):\Ad(\OO^+(\Lambda))]\le 3$.

(4) By~\eqref{eq:orth-aut}, $[\Aut^+(\cL_Q):\Gamma_\Lambda]\le|\OO(A_\Lambda)|$ (times $\le 3$ if $r=8$), and any finite abelian group $A_\Lambda$ of order $D_\Lambda$ has at most $\lceil\log_2(D_\Lambda+1)\rceil$ generators, giving $|\OO(A_\Lambda)|\le D_\Lambda^{\lceil\log_2(D_\Lambda+1)\rceil}$. For $\Lambda_{2d}$, $A_{\Lambda_{2d}}\cong\Z/2d\Z$ has discriminant form $q(u)\equiv -u^2/(2d)\pmod{2\Z}$, so $\OO(A_{\Lambda_{2d}})=\{u\in\Z/2d\Z:u^2\equiv 1\pmod{4d}\}$. By CRT, each odd prime $p\mid d$ contributes $2$ solutions, while $p=2$ ($a=v_2(d)$) contributes $1$ solution mod $2$ if $a=0$ and $2$ solutions ($\pm 1\bmod 2^{a+1}$) if $a\ge 1$, giving $|\OO(A_{\Lambda_{2d}})|=2^{\omega(d)}$. Since $\Lambda_{2d}$ contains $U^{\oplus 2}$, Nikulin's surjectivity theorem~\cite[Theorem~1.14.2]{Nikulin1980} yields $\OO(\Lambda_{2d})\twoheadrightarrow\OO(A_{\Lambda_{2d}})$. Taking $v=e+f$ in one $U$-summand ($v^2=+2$), the reflection $r_v(x)=x-(x,v)v\in\OO(\Lambda_{2d})$ acts trivially on $U^\perp$ (hence trivially on $A_{\Lambda_{2d}}=A_{U^\perp}$) while reversing the orientation of a positive $2$-plane spanned by $v$ and a positive-norm vector in the second $U$-summand ($r_v\in\OO(\Lambda_{2d})\setminus\OO^+(\Lambda_{2d})$); composing with $r_v$ lifts surjectivity to $\OO^+(\Lambda_{2d})\twoheadrightarrow\OO(A_{\Lambda_{2d}})$. As $-I_{21}$ acts by $-1$ on $A_{\Lambda_{2d}}$ (nontrivial for $d\ge 2$), the exact index is $1$ for $d=1$ and $2^{\omega(d)-1}\le d$ for $d\ge 2$. For $\Lambda_{\mathrm{cub}}$ (which also contains $U^{\oplus 2}$), $A_{\Lambda_{\mathrm{cub}}}\cong\Z/3\Z$ has $\OO(A_{\Lambda_{\mathrm{cub}}})=\{\pm 1\}$ generated by $-I_{22}$, giving index $1$.
\end{proof}

\subsection{Noether--Lefschetz loci and Zarhin classification}\label{subsec:zarhin}
For any point $x=[J]\in\cF_\Lambda$, recall $M(x):=\Lambda\cap P_J^\perp=\{v\in\Lambda:Jv=0\}$, $T(x):=M(x)^\perp\subseteq\Lambda$, and $E(x):=\End_{\mathrm{Hdg}}(T(x)_\Q)$. For a polarized K3 surface $(X,H)$ of degree $2d$, $\NS(X)_{\mathrm{prim}}\cong M(x)$ has rank $\rho(X)-1$; for a smooth cubic fourfold $Y$, $\Alg(Y)_{\mathrm{prim}}:=H^{2,2}(Y,\Z)_{\mathrm{prim}}\cong M(x)$ has rank $\rank\Alg(Y)-1$.

\begin{lemma}[Special subvarieties, Noether--Lefschetz loci, and Zarhin classification]\label{lem:zarhin}
Let $(\Lambda,Q)$ be an even lattice of signature $(2,m)$ \textup{(}$m\ge 3$\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Noether--Lefschetz loci.} For every primitive negative-definite sublattice $M\subseteq\Lambda$ of rank $r_M\in\{0,1,\dots,m\}$, the $\Q$-Lie subalgebra $U_M:=\{X\in\mathfrak{so}(\Lambda_\Q):X(M_\Q)=0\}\cong\mathfrak{so}(M^\perp_\Q)$ defines a special subvariety $\NL_M:=\Gamma_\Lambda\cdot D_{U_M}\subseteq\cF_\Lambda$ of exact Krull dimension $m-r_M$ \textup{(}codimension $r_M$\textup{)}, parametrizing precisely those $x=[J]\in\cF_\Lambda$ for which some monodromy translate $\gamma M$ \textup{(}$\gamma\in\widetilde{\OO}^+(\Lambda)$\textup{)} satisfies $\gamma M\subseteq M(x)$. Taking the union of $\NL_M$ over all $\widetilde{\OO}^+(\Lambda)$-orbits of primitive negative-definite sublattices $M\subseteq\Lambda$ of rank $r_M$ yields precisely $\{x\in\cF_\Lambda:\rank M(x)\ge r_M\}$.
  \item \emph{Zarhin classification of minimal special subvarieties.} For any $x=[J]\in\cF_\Lambda$, let $\Hg(x):=\MT(T(x)(1))\le\SO(T(x)_\Q)\le\SO(Q)$ denote its Hodge \textup{(}special Mumford--Tate\textup{)} group, where $T(x)(1)$ is the weight-$0$ Tate twist \textup{(}distinct from lattice-form scaling such as $E_8(-1)$\textup{)}. The smallest special subvariety $S_x\subseteq\cF_\Lambda$ containing $x$ corresponds to $U_x:=\Lie(\Hg(x))\le\mathfrak{so}(T(x)_\Q)$ \textup{(}with $M(x)=\Lambda^{U_x}:=\{v\in\Lambda:Xv=0\;\forall X\in U_x\}$\textup{)}. By Zarhin's classification~\cite[Theorems~1.5.1, 2.2.1, and~2.3.1]{Zarhin1983}, $E(x)$ is a field satisfying
  \begin{equation}\label{eq:zarhin-comm}
    E(x)=\End_{U_x}(T(x)_\Q)=\bigl\{Y\in\End_\Q(T(x)_\Q):[Y,X]=0\;\forall X\in U_x\bigr\},
  \end{equation}
  and, setting $r_T:=\rank T(x)=m+2-r_M$, exactly one of the following holds:
  \begin{itemize}[leftmargin=1.6em]
    \item \emph{Type~I \textup{(}totally real\textup{)}:} $E(x)$ is totally real of degree $e_0\mid r_T$ with $r_T/e_0\ge 3$, $U_x=\Res_{E(x)/\Q}\mathfrak{so}(T(x)_\Q,\Phi)$, and $\dim S_x=r_T/e_0-2$. Within Type~I---and more generally whenever $r_T\ge 3$ \textup{(}equivalently $\dim\NL_{M(x)}\ge 1$\textup{)}---one has $S_x=\NL_{M(x)}$ if and only if $E(x)=\Q$ \textup{(}whereas in the $0$-dimensional boundary case $r_T=2$, $x$ is a Type~II CM point with imaginary quadratic $E(x)$ and $S_x=\NL_{M(x)}=\{x\}$\textup{)}.
    \item \emph{Type~II \textup{(}CM\textup{)}:} $E(x)$ is a CM field of degree $2t\mid r_T$, $U_x=\Res_{E(x)^+/\Q}\mathfrak{u}(T(x)_\Q,\Psi)$, and $\dim S_x=r_T/(2t)-1$. In particular, $x$ is a \emph{CM point} \textup{(}$\dim S_x=0$, $U_x$ abelian\textup{)} if and only if $2t=r_T$ \textup{(}which includes all singular K3 surfaces, where $\rho(X)=20$, $r_M=19$, $r_T=2$, and $E(x)$ is imaginary quadratic~\cite{ShiodaInose1977}\textup{)}.
  \end{itemize}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Since $M$ is negative-definite of rank $r_M\le m$, $M^\perp$ has signature $(2,m-r_M)$, so $D_{U_M}=\cD_{M^\perp}^+\neq\emptyset$ has dimension $m-r_M$. A point $x=[J]$ lies in $\NL_M=\Gamma_\Lambda\cdot D_{U_M}$ if and only if $\gamma^{-1}J\in D_{U_M}$ for some $\gamma\in\widetilde{\OO}^+(\Lambda)$, i.e.\ $P_J\perp\gamma M$, equivalently $\gamma M\subseteq M(x)$. Taking the union over all $\widetilde{\OO}^+(\Lambda)$-orbits of rank-$r_M$ primitive negative-definite sublattices recovers $\{x:\rank M(x)\ge r_M\}$ since any primitive negative-definite lattice of rank $\ge r_M$ contains a primitive sublattice of rank $r_M$.

(2) By Proposition~\ref{prop:reductive}(2)--(3), any special subvariety $S=\Gamma_\Lambda\cdot D_U$ containing $x=[J]$ has $J\in U_\R$ up to $\Gamma_\Lambda$-conjugation, so $U$ contains the smallest $\Q$-Lie subalgebra $U(J)\le\mathfrak{so}(Q)_\Q$ whose real span contains $J$. The weight-$0$ real-algebraic Deligne Hodge circle $h_x:\mathbb{S}^1\to\SO(\Lambda_\R)$, $h_x(e^{i\theta})=\exp(2\theta J)$ (matching $z\mapsto z/\bar z$ on $H^{1,-1}=\C\omega$ with $h_x(-1)=\exp(2\pi J)=I$), has complexified cocharacter $\mu_x:\mathbb{G}_{m,\C}\to\SO(Q)_\C$ with $d\mu_x(1)=-2iJ$ (acting with weights $+2,-2,0$ on the $+i,-i,0$-eigenspaces of $J$ on $\Lambda_\C$); since $J\in\Lie(\Hg(x))_\R$, minimality of $U(J)$ gives $U(J)\subseteq\Lie(\Hg(x))$. Conversely, write $U(J)=U(J)^{\mathrm{ss}}\oplus\fz(U(J))$ and $J=J^{\mathrm{ss}}+J^{\mathrm{cen}}$; the semisimple ideal $U(J)^{\mathrm{ss}}$ integrates to a connected semisimple $\Q$-subgroup $H^{\mathrm{ss}}\le\SO(Q)$. Decomposing the standard representation $\Lambda_\C=\bigoplus_\nu V_\nu$ into irreducible $U(J)_\C$-submodules, Schur's lemma and $\Tr_{V_\nu}(-2iJ^{\mathrm{ss}})=0$ show that $-2iJ^{\mathrm{cen}}$ acts on each $V_\nu$ as the scalar $(\dim V_\nu)^{-1}\Tr_{V_\nu}(-2iJ)\in\frac{2}{\dim V_\nu}\Z\subseteq\frac{1}{r!}\Z$. Thus $-2i\,r!\,J^{\mathrm{cen}}\in\fz(U(J))_\C$ has integer eigenvalues on $\Lambda_\C$ and defines an algebraic cocharacter $\mu^{\mathrm{cen}}:\mathbb{G}_{m,\C}\to\SO(Q)_\C$ with $d\mu^{\mathrm{cen}}(1)=-2i\,r!\,J^{\mathrm{cen}}$. Since $\fz(U(J))$ is an abelian $\Q$-Lie subalgebra, all $\Aut(\C/\Q)$-conjugates of $d\mu^{\mathrm{cen}}(1)$ lie in $\fz(U(J))_\C$ and commute; hence the $\Aut(\C/\Q)$-conjugates of $\mu^{\mathrm{cen}}(\mathbb{G}_{m,\C})$ generate a $\Q$-subtorus $T'\le\SO(Q)$ commuting with $H^{\mathrm{ss}}$, with $\Lie(T')\subseteq\fz(U(J))$ and $J^{\mathrm{cen}}\in\Lie(T')_\R$. Setting $H:=H^{\mathrm{ss}}\cdot T'\le\SO(Q)$, we have $J=J^{\mathrm{ss}}+J^{\mathrm{cen}}\in\Lie(H)_\R\subseteq U(J)_\R$, so minimality of $U(J)$ and $\Hg(x)$ forces $U(J)=\Lie(H)=\Lie(\Hg(x))=U_x$. Since $T(x)_\Q$ is a simple rational Hodge structure, it is an irreducible $U_x$-module while $M(x)_\Q=\Lambda_\Q^{U_x}$. Zarhin~\cite[Theorems~1.5.1, 2.2.1, and~2.3.1]{Zarhin1983} proves that $E(x)=\End_{\Hg(x)}(T(x)_\Q)$ is either totally real (Type~I, with $r_T/e_0\ge 3$, $\Hg(x)=\Res_{E(x)/\Q}\SO(T(x)_\Q,\Phi)$, and commutant $E(x)$ by absolute irreducibility of $\mathfrak{so}_k$ for $k\ge 3$) or a CM field (Type~II, with $\Hg(x)=\Res_{E(x)^+/\Q}\mathrm{U}(T(x)_\Q,\Psi)$, where either $r_T/(2t)\ge 2$ with commutant $E(x)$, or $r_T=2t$ where Schur's lemma forces the division algebra $\End_{U_x}(T(x)_\Q)\supseteq E(x)$ of dimension $\le r_T=2t=[E(x):\Q]$ to equal $E(x)$), proving~\eqref{eq:zarhin-comm} and the dimension formulas.
\end{proof}

\subsection{Compact-factor stripping and polynomial Cram\'er transfer}\label{subsec:strip}
A witnessing subalgebra $U\le\cL_{Q,\Q}$ for $\comp(S)\le\omega$ may strictly contain the minimal Hodge \textup{(}special Mumford--Tate\textup{)} Lie algebra $U_S$ by carrying extraneous compact $\Q$-simple ideals or compact central tori acting on $M_S$ without changing $D_U$ (for instance, $U=\mathfrak{so}(M_S^\perp)\oplus\mathfrak{so}(M_S)$ has $\Lambda^U=0\neq M_S$). Lemma~\ref{lem:strip} strips all extraneous compact $\Q$-simple ideals with completely explicit polynomial height control, as schematized in Figure~\ref{fig:strip}.

\begin{lemma}[Compact-factor stripping and polynomial Cram\'er transfer]\label{lem:strip}
Let $(\Lambda,Q)$ be an even lattice of signature $(2,m)$ \textup{(}$m\ge 3$, $r=m+2$, $n=\binom{r}{2}$, $D_\Lambda=|\det Q|$\textup{)}, and let $S\subseteq\cF_\Lambda$ be a special subvariety with $\comp(S)\le\omega$ \textup{(}$\omega\ge 1$\textup{)}. Let $M_S\subseteq\Lambda$ \textup{(}rank $r_M\in\{0,\dots,m\}$\textup{)}, $T_S:=M_S^\perp\subseteq\Lambda$ \textup{(}rank $r_T=r-r_M\ge 2$\textup{)}, and $E_S:=\End_{\mathrm{Hdg}}(T_{S,\Q})$ \textup{(}degree $e_S:=[E_S:\Q]\le r_T$\textup{)} be the generic algebraic lattice, transcendental lattice, and Hodge endomorphism field along $S$. Then there exist explicit computable polynomials $P_{\mathrm{lat},r}(x,y)$ and $P_{\mathrm{end},r}(x,y)$ depending only on $r$---namely, the common dominating polynomials obtained by replacing $r_M\le m$, $2t\le r$, and $e_S\le r$ by their maxima across~\eqref{eq:strip-cm}--\eqref{eq:strip-pos}---such that
\begin{align}
  |\det(Q|_{M_S})|&\le P_{\mathrm{lat},r}(\|Q\|_\infty,\omega),\label{eq:strip-lat}\\
  |\det(Q|_{T_S})|&\le D_\Lambda\cdot|\det(Q|_{M_S})|\le D_\Lambda\cdot P_{\mathrm{lat},r}(\|Q\|_\infty,\omega),\label{eq:strip-trans}\\
  |\Delta_{E_S}|&\le P_{\mathrm{end},r}(\|Q\|_\infty,\omega).\label{eq:strip-end}
\end{align}
Specifically, setting $B_0:=r\|Q\|_\infty\omega$ and $B_{\fz}:=(2nrB_0^2)^{n+1}$:
\begin{enumerate}[leftmargin=2em]
  \item For every \emph{CM point} \textup{(}$\dim S=0$, $e_S=r_T=2t$\textup{)}, with $B_*:=n^2 B_{\fz}$ and $B_Q:=(3r^2 B_*^2)^r$ \textup{(}taking $|\det(Q|_{M_S})|=1$ and $0^0=1$ if $r_M=0$\textup{)},
  \begin{equation}\label{eq:strip-cm}
    |\Delta_{E_S}|\le(2rB_*)^{2t(2t-1)},\qquad
    |\det(Q|_{M_S})|\le r_M^{r_M/2}\bigl(r^{r+2}\|Q\|_\infty B_Q^{2r}\bigr)^{r_M}.
  \end{equation}
  \item For every \emph{positive-dimensional special subvariety} \textup{(}$\dim S\ge 1$\textup{)}, stripping all compact $\Q$-simple ideals of $[U,U]$ gives an integer spanning set of $U_{\mathrm{nc}}=[U_S,U_S]$ with entry bound $B_{\mathrm{nc}}:=(2n^5 B_{\cZ})^{2n+1}$ \textup{(}where $B_{\cZ}$ is an explicit polynomial of degree $(n+2)n^2$ in $\|Q\|_\infty$ and $2(n+1)n^2$ in $\omega$, total degree $(3n+4)n^2$, constructed in Step~2\textup{)}, yielding
  \begin{equation}\label{eq:strip-pos}
    |\det(Q|_{M_S})|\le r_M^{r_M/2}\bigl(r^2\|Q\|_\infty(r^{1/2}B_{\mathrm{nc}})^{2r}\bigr)^{r_M},\qquad
    |\Delta_{E_S}|\le e_S^{e_S/2}\bigl(r^2 B_Y^2\bigr)^{e_S},
  \end{equation}
  where $B_Y:=r^{r^2}(r\|Q\|_\infty(r^{1/2}B_{\mathrm{nc}})^r+2B_{\fz})^{r^2}$.
\end{enumerate}
\end{lemma}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  scale=0.79, transform shape,
  >=Latex,
  box/.style={draw=black!75, rounded corners=2.4pt, line width=0.7pt, inner sep=4.5pt, align=center, font=\scriptsize},
  gbox/.style={box, fill=green!14, draw=green!38!black, line width=0.9pt},
  tbox/.style={box, fill=teal!10, draw=teal!55!black, line width=0.8pt},
  rbox/.style={box, pattern=north east lines, pattern color=red!35, draw=red!72!black, line width=0.85pt},
  arr/.style={-{Latex[length=2.2mm, width=1.6mm]}, line width=0.85pt, black!78}
]
  \node[tbox] (U) at (8.55, 7.65)
    {\textbf{Input witnessing Lie subalgebra} $U = \mathrm{Span}_{\Q}(X_1,\dots,X_q) \le \mathcal{L}_{Q,\Q}$ \textbf{with} $\comp(S) \le \omega$\\[2pt]
     {\scriptsize $\|X_\alpha\|_\infty \le r\|Q\|_\infty\omega = B_0$; reductive decomposition (Prop.~\ref{prop:reductive}): $U = \mathfrak{z}(U) \oplus U_{\mathrm{nc}} \oplus U_{\mathrm{cpt}}$, with $J_{\mathrm{cpt}} = 0$ at every $J\in D_U$}};

  \node[gbox] (CM) at (2.45, 4.70)
    {\textbf{Branch A: $\dim S = 0$ (CM point)}\\[2pt]
     {\tiny $U_{\mathrm{nc}} = 0$, $J_x \in \mathfrak{z}(U)_\R$; Cram\'er center $B_{\mathfrak{z}}$}\\[-1pt]
     {\tiny Schwartz--Zippel $Z_* \in \mathfrak{z}(U) \cap M_r(\Z)$}\\[-1pt]
     {\tiny $\mathrm{rank}(J_x) = 2 \implies$ \textbf{multiplicity $k = 1$}}\\[-1pt]
     {\tiny Unique signature-$(2,*)$ summand $W_{j_0} = T(x)_\Q$}};

  \node[gbox] (Pos) at (9.15, 4.70)
    {\textbf{Branch B: $\dim S \ge 1$ (Pos.-dim.)}\\[2pt]
     {\tiny Cartan $\mathfrak{p}_J$-eq.\ + $\Aut(\C/\Q) \implies U_{\mathrm{nc}} = [U_S,U_S]$}\\[-1pt]
     {\tiny Centroid $\mathcal{Z}([U,U])$ + $F_{\mathrm{cpt}}(\Phi_*)$ isolates $U_{\mathrm{nc}}$}\\[-1pt]
     {\tiny Spanning set $Y_i \in U_{\mathrm{nc}}\cap M_r(\Z)$ ($\|Y_i\|_\infty \le B_{\mathrm{nc}}$)}\\[-1pt]
     {\tiny $(T_{S,\Q})^{U_{\mathrm{nc}}} = 0 \implies M_S = \Lambda^{U_{\mathrm{nc}}}$}};

  \node[rbox, minimum width=3.85cm, minimum height=2.25cm] (Ucpt) at (15.30, 4.70) {};
  \node[fill=white, draw=red!65!black, line width=0.55pt, rounded corners=1.5pt, inner sep=3.2pt, align=center, font=\scriptsize] at (Ucpt.center)
    {\textbf{Stripped:} $U_{\mathrm{cpt}}$ ($\times$)\\[2pt]
     {\tiny Compact $\Q$-simple ideals;}\\[-1pt]
     {\tiny vanish at $J$, drop via}\\[-1pt]
     {\tiny centroid $F_{\mathrm{cpt}}(\Phi_*)$}};

  \node[gbox] (Out1) at (3.95, 1.45)
    {\textbf{Algebraic \& Transcendental Lattices}\\[2pt]
     {\tiny $M_S = \ker Q_{j_0}(Z_*)\cap\Lambda$ (CM) or $\Lambda^{U_{\mathrm{nc}}}$ ($\dim S\ge 1$)}\\[-1pt]
     {\tiny Cram\'er + Hadamard + Nikulin index $[\Lambda:M_S\oplus T_S]\le|\det M_S|$:}\\[-1pt]
     {\tiny $|\det(Q|_{M_S})| \le P_{\mathrm{lat},r}(\|Q\|_\infty,\omega)$,\; $|\det(Q|_{T_S})| \le D_\Lambda |\det(Q|_{M_S})|$}};

  \node[gbox] (Out2) at (12.95, 1.45)
    {\textbf{Hodge Endomorphism Field $E_S$}\\[2pt]
     {\tiny CM: $E_S = \Q[t]/(P_{j_0}(t))$ via Gershgorin/Vieta}\\[-1pt]
     {\tiny $\dim S\ge 1$: $E_S = \End_{U_{\mathrm{nc}}+\mathfrak{z}(U)}(T_{S,\Q})$ (incl.\ Type II $r_T/(2t){=}2$)}\\[-1pt]
     {\tiny Cram\'er commutant basis $Y^{(a)}$ ($\|Y^{(a)}\|_\infty \le B_Y$):}\\[-1pt]
     {\tiny $|\Delta_{E_S}| \le P_{\mathrm{end},r}(\|Q\|_\infty,\omega)$}};

  \draw[arr] (4.00, 6.96) -- node[left=4pt, font=\scriptsize, text=green!34!black] {$\dim S = 0$} (CM.north);
  \draw[arr] (9.15, 6.96) -- node[right=4pt, font=\scriptsize, text=green!34!black] {$\dim S \ge 1$} (Pos.north);
  \draw[arr, densely dashed, red!72!black] (13.85, 6.96) -- node[right=4pt, font=\scriptsize, text=red!72!black] {strip} (Ucpt.north);
  \draw[arr, densely dashed, red!72!black] (Pos.east) -- node[above=2pt, font=\scriptsize, text=red!72!black] {drop} (Ucpt.west);

  \draw[arr, green!34!black] (CM.south) -- (2.80, 2.38);
  \draw[arr, green!34!black] (CM.south east) -- (10.50, 2.50);
  \draw[arr, green!34!black] (Pos.south west) -- (5.80, 2.38);
  \draw[arr, green!34!black] (Pos.south) -- (12.25, 2.50);

  \begin{scope}[shift={(1.25, -0.35)}, font=\scriptsize]
    \draw[draw=black!38, fill=white, rounded corners=1.5pt, line width=0.55pt] (0, -0.26) rectangle (14.65, 0.34);
    \draw[fill=green!14, draw=green!38!black, line width=0.85pt] (0.35, -0.07) rectangle (0.82, 0.15);
    \node[anchor=west] at (0.96, 0.04) {Proved polynomial Cram\'er transfer (Lemma~\ref{lem:strip})};
    \draw[pattern=north east lines, pattern color=red!35, draw=red!72!black, line width=0.85pt] (7.80, -0.07) rectangle (8.27, 0.15);
    \node[anchor=west] at (8.41, 0.04) {Stripped extraneous compact factor $U_{\mathrm{cpt}}$ ($\times$)};
  \end{scope}
\end{tikzpicture}
\caption{Compact-factor stripping and polynomial Cram\'er complexity transfer pipeline of Lemma~\ref{lem:strip}. Because a witnessing Lie subalgebra $U\le\mathcal{L}_{Q,\Q}$ for $\comp(S)\le\omega$ may carry extraneous compact $\Q$-simple ideals $U_{\mathrm{cpt}}$ (hatched red, stripped out) or compact central tori acting on $M_S$, the proof splits cleanly into $\dim S = 0$ (multiplicity-one theorem $k=1$ on the unique signature-$(2,*)$ summand $W_{j_0}=T(x)_\Q$) and $\dim S \ge 1$ (Cartan $\mathfrak{p}_J$-equality $U_{\mathrm{nc}} = [U_S, U_S]$ isolated via the centroid $\mathcal{Z}([U,U])$), producing explicit polynomial-in-$(\|Q\|_\infty,\omega)$ bounds on $|\det(Q|_{M_S})|$, $|\det(Q|_{T_S})|$, and $|\Delta_{E_S}|$.}
\label{fig:strip}
\end{figure}

\begin{proof}
By $\comp(S)\le\omega$, $S=\Gamma_\Lambda\cdot D_U$ for a $\Q$-Lie subalgebra $U=\spn_\Q(X_1,\dots,X_q)\le\cL_{Q,\Q}$ ($q\le n$) whose generators $X_\alpha\in\cL_Q$ have coordinates at most $\omega$ in $\{X_{ab}\}$, whence $\|X_\alpha\|_\infty\le r\|Q\|_\infty\omega=B_0$.

\emph{Step~0: Center and compact-ideal vanishing.} Write $\kappa_Q:=\kappa_{\cL_Q}$ for the Killing form of $\cL_{Q,\Q}$. By Proposition~\ref{prop:reductive}(2), $U$ is reductive: $U=\fz(U)\oplus[U,U]=\fz(U)\oplus U_{\mathrm{nc}}\oplus U_{\mathrm{cpt}}$, where $U_{\mathrm{nc}}$ (resp.\ $U_{\mathrm{cpt}}$) is the sum of all $\Q$-simple ideals of $[U,U]$ on which $\kappa_Q$ is indefinite (resp.\ negative-definite over $\R$). For any $J\in D_U$, let $J_{\mathrm{cpt}}$ be its $U_{\mathrm{cpt},\R}$-component. If $\ad(J_{\mathrm{cpt}})$ were nonzero on $U_{\mathrm{cpt},\R}$, then (since $\ad(J)^3=-\ad(J)$ preserves the ideal $U_{\mathrm{cpt},\R}$) choosing a nonzero real $(-1)$-eigenvector $X\in U_{\mathrm{cpt},\R}$ of $\ad(J_{\mathrm{cpt}})^2$ gives $(1+2\ad(J)^2)X=-X$, yielding $-\kappa_Q(X,(1+2\ad(J)^2)X)=+\kappa_Q(X,X)<0$, contradicting~\eqref{eq:period-domain}. Thus $\ad(J_{\mathrm{cpt}})=0$ on the centerless algebra $U_{\mathrm{cpt},\R}$, forcing $J_{\mathrm{cpt}}=0$. For $\fz(U)=\{\sum_{\beta=1}^q c_\beta X_\beta:\sum_\beta c_\beta[X_\beta,X_\alpha]=0\;\forall\alpha\}$, each commutator $[X_\beta,X_\alpha]\in M_r(\Z)$ has entries $\le 2rB_0^2$; Cram\'er's rule on this rank-$(q-c)$ system ($c:=\dim\fz(U)$) gives an integral $\Q$-basis $Z_1,\dots,Z_c\in\fz(U)\cap\cL_Q$ with
\begin{equation}\label{eq:bz-bound}
  \|Z_j\|_\infty\le qB_0\cdot n^{n/2}(2rB_0^2)^n\le(2nrB_0^2)^{n+1}=B_{\fz}\qquad(1\le j\le c).
\end{equation}

\emph{Step~1: Case $\dim S=0$ \textup{(}CM points, multiplicity-one theorem, and~\eqref{eq:strip-cm}\textup{)}.} When $\dim S=0$, $U_{\mathrm{nc}}=0$ (otherwise the non-compact symmetric orbit of $U_{\mathrm{nc}}$ in $D_U$ would force $\dim S\ge 1$), so $J=J_x\in\fz(U)_\R$ by Step~0. Because $\fz(U)_\R\subseteq\fk_{J_x}$ consists of commuting skew-adjoint matrices for $Q$ (preserving the definite orthogonal splitting $\Lambda_\R=P_x\oplus P_x^\perp$), $\fz(U)$ is simultaneously diagonalizable over $\C$ with a set $\Sigma$ of at most $r$ distinct eigencharacters on $\Lambda_\C$. The nonzero polynomial $\prod_{\{\chi,\chi'\}\subset\Sigma}(\sum_{j=1}^c a_j(\chi(Z_j)-\chi'(Z_j)))$ has degree at most $\binom{r}{2}=n$, so by Schwartz--Zippel there exists $(a_1,\dots,a_c)\in\{0,1,\dots,n\}^c$ such that $Z_*:=\sum_{j=1}^c a_j Z_j\in\fz(U)\cap M_r(\Z)$ separates all distinct characters in $\Sigma$, with $\|Z_*\|_\infty\le cnB_{\fz}\le n^2 B_{\fz}=B_*$. Hence $Z_*$ induces the exact same canonical $Q$-orthogonal $\Q$-isotypic decomposition $\Lambda_\Q=\bigoplus_j W_j$ as all of $\fz(U)$.

The positive-definite $2$-plane $P_x=\im(J_x)$ is an irreducible $2$-dimensional real $\fz(U)_\R$-module and therefore lies inside a unique isotypic component $W_{j_0}$ (the unique component on which $Q$ has positive signature index---positive-definite of signature $(2,0)$ when $r_T=2$, and indefinite of signature $(2,2t-2)$ when $r_T=2t\ge 4$). Because $W_{j_0}$ is a single $\Q$-isotypic component of the commutative semisimple $\Q$-algebra $\Q[\fz(U)]$, we have $W_{j_0}\cong F^{\oplus k}$ for the field $F:=\Q[\fz(U)|_{W_{j_0}}]$. Since $\fz(U)_\R\subseteq\fk_{J_x}$ acts skew-adjointly for $Q|_{W_{j_0}}$ with purely imaginary eigenvalues and $J_x|_{P_x}\neq 0$, the characters of $\fz(U)$ on $P_{x,\C}$ form a nonzero conjugate pair $\{\chi,-\chi\}\subseteq\Sigma$ ($\chi\neq -\chi$), so separation forces $\chi(Z_*)\neq -\chi(Z_*)$, hence $Z_*|_{W_{j_0}}\in F^\times$ is nonzero with purely imaginary eigenvalues at every archimedean place of $F$, forcing $F$ to be a CM field of degree $2t$. At the archimedean place $\sigma_0$ of $F^+$ supporting $P_x$, $J_x\in\fz(U)_\R$ acts by a single nonzero pure-imaginary scalar on all $k$ copies of $\C$ in $W_{j_0,\sigma_0}\cong\C^k$, giving $\rank(J_x)\ge 2k$. Because $J_x\in\cP(\cL_Q)$ has $\rank(J_x)=2$, this forces $k=1$. Every $Z\in\fz(U)$ commutes with $J_x\in\fz(U)_\R$, hence preserves $M(x)_\Q=\ker(J_x)\cap\Lambda_\Q$ and its $Q$-orthogonal complement $T(x)_\Q=M(x)_\Q^\perp$. Since $P_x\subseteq T(x)_\R\cap W_{j_0,\R}$, $T(x)_\Q\cap W_{j_0}$ is a nonzero $\Q[\fz(U)]$-submodule of the irreducible $\Q[\fz(U)]$-module $W_{j_0}\cong F$, giving $W_{j_0}\subseteq T(x)_\Q$; conversely $P_x\subseteq W_{j_0,\R}$ implies $W_{j_0}^\perp\cap\Lambda_\Q\subseteq P_x^\perp\cap\Lambda_\Q=M(x)_\Q$, so $W_{j_0}^\perp\cap T(x)_\Q\subseteq M(x)_\Q\cap T(x)_\Q=0$. Thus $W_{j_0}=T(x)_\Q$ and $M_S=M(x)=\Lambda\cap W_{j_0}^\perp$; moreover, $\fz(U)|_{T(x)}$ commutes with $J_x\in\fz(U)_\R$ so $F\subseteq\End_{\mathrm{Hdg}}(T(x)_\Q)=E_S$, while $\dim_\Q E_S\le\dim_\Q T(x)_\Q=[F:\Q]$ forces $E_S=F=\Q[Z_*|_{T(x)}]\cong\Q[t]/(P_{j_0}(t))$, where $P_{j_0}(t)\in\Z[t]$ is the unique monic irreducible factor of $P(t):=\det(tI_r-Z_*)$ with $\ker P_{j_0}(Z_*)=W_{j_0}$ (multiplicity $1$), and $Q_{j_0}(t):=P(t)/P_{j_0}(t)\in\Z[t]$ is coprime to $P_{j_0}(t)$ with $\ker Q_{j_0}(Z_*)=M(x)_\Q$.

By Gershgorin's circle theorem, every complex root $\lambda$ of $P(t)$ obeys $|\lambda|\le r\|Z_*\|_\infty\le rB_*$. Thus $|\Delta_{E_S}|$ divides $|\Disc(P_{j_0})|=\prod_{1\le a<b\le 2t}|\lambda_a-\lambda_b|^2\le(2rB_*)^{2t(2t-1)}$, giving the first inequality of~\eqref{eq:strip-cm}. By Vieta's formulas, the degree-$r_M$ monic polynomial $Q_{j_0}(t)=\sum_{k=0}^{r_M}q_kt^k$ satisfies $|q_k|\le\binom{r_M}{k}(rB_*)^{r_M-k}\le(2rB_*)^{r_M}$, so $\|Q_{j_0}(Z_*)\|_\infty\le\sum_{k=0}^{r_M}(2rB_*)^{r_M}(rB_*)^k\le(3r^2 B_*^2)^r=B_Q$. Cram\'er's rule on a nonsingular $(r-r_M)\times(r-r_M)$ minor of $Q_{j_0}(Z_*)$ yields $r_M$ linearly independent vectors $v_1,\dots,v_{r_M}\in M_S=\ker(Q_{j_0}(Z_*))\cap\Z^r$ with $\|v_j\|_\infty\le r^{r/2}B_Q^r$; Hadamard's inequality on the Gram matrix $(v_i^\top Qv_j)$ (which bounds $|\det(Q|_{M_S})|\le|\det(Q|_{\bigoplus\Z v_j})|$) gives the second inequality of~\eqref{eq:strip-cm}.

\emph{Step~2: Case $\dim S\ge 1$ \textup{(}centroid stripping to $U_{\mathrm{nc}}=[U_S,U_S]$ and~\eqref{eq:strip-pos}\textup{)}.} For any Hodge-generic $J\in D_U$ with minimal Hodge algebra $U_S=\Lie(\Hg(J))\le U$, Step~0 gives $J_{\mathrm{cpt}}=0$, so $J\in(\fz(U)\oplus U_{\mathrm{nc}})_\R$. Minimality of $U_S$ forces $U_S\subseteq\fz(U)\oplus U_{\mathrm{nc}}$, and taking derived ideals gives $[U_S,U_S]\subseteq U_{\mathrm{nc}}$. Thus the connected components through $J$ obey $D_{U_S}^\circ:=H_{[U_S,U_S]}^{\mathrm{ss}}(\R)^+\cdot J\subseteq H_{U_{\mathrm{nc}}}^{\mathrm{ss}}(\R)^+\cdot J=:D_U^\circ$; having the same $\Gamma_\Lambda$-orbit $S$, they have identical dimension and coincide: $D_{U_S}^\circ=D_U^\circ$. Passing to tangent spaces at $J$ inside $\mathfrak{so}(\Lambda_\R)=\fk_J\oplus\fp_J$ yields $[U_S,U_S]_\R\cap\fp_J=U_{\mathrm{nc},\R}\cap\fp_J$. For every $\Q$-simple ideal $\fh\trianglelefteq U_{\mathrm{nc}}$, $\fh_\R$ contains a non-compact real simple factor $\mathfrak{s}=\fk_{\mathfrak{s}}\oplus\fp_{\mathfrak{s}}$ with $\fp_{\mathfrak{s}}\neq 0$ (since $\kappa_Q|_{\fk_J}\prec 0$), so $\fp_{\mathfrak{s}}\subseteq[U_S,U_S]_\R\cap\fp_J$ and simplicity forces $\mathfrak{s}=\fp_{\mathfrak{s}}\oplus[\fp_{\mathfrak{s}},\fp_{\mathfrak{s}}]\subseteq[U_S,U_S]_\R$. Because $\Aut(\C/\Q)$ acts transitively on the $\C$-simple ideals of $\fh_\C$, we obtain $\fh\subseteq[U_S,U_S]$, and summing over all $\fh\trianglelefteq U_{\mathrm{nc}}$ gives $U_{\mathrm{nc}}=[U_S,U_S]$ identically.

Since $U_{\mathrm{nc}}=[U_S,U_S]$ is a normal ideal of $U_S$, $(T_{S,\Q})^{U_{\mathrm{nc}}}$ is a $U_S$-submodule of the irreducible $U_S$-module $T_{S,\Q}$ (Lemma~\ref{lem:zarhin}(2)); as $\dim S\ge 1$, $U_{\mathrm{nc}}\neq 0$ acts faithfully on $T_{S,\Q}$, forcing $(T_{S,\Q})^{U_{\mathrm{nc}}}=0$. Since $U_{\mathrm{nc}}(M_{S,\Q})=0$ and $\Lambda_\Q=M_{S,\Q}\oplus T_{S,\Q}$, we conclude $M_S=\Lambda^{U_{\mathrm{nc}}}$ and $T_S=M_S^\perp$. Moreover, since $U_S\subseteq\fz(U)\oplus U_{\mathrm{nc}}$ and $U_{\mathrm{nc}}$ is centerless, any $z=z_0+u\in\fz(U_S)$ ($z_0\in\fz(U)$, $u\in U_{\mathrm{nc}}$) commutes with $U_{\mathrm{nc}}$, forcing $u=0$ and hence $\fz(U_S)\subseteq\fz(U)$. Because $\fz(U)$ commutes with $U_{\mathrm{nc}}$, it stabilizes $M_{S,\Q}=\Lambda_\Q^{U_{\mathrm{nc}}}$ and $T_{S,\Q}=M_{S,\Q}^\perp$, giving $\End_{U_{\mathrm{nc}}+\fz(U)}(T_{S,\Q})\subseteq\End_{U_S}(T_{S,\Q})=E_S$. Conversely, $\fz(U)|_{T_S}\subseteq\End_{U_{\mathrm{nc}}}(T_{S,\Q})$ commutes with $E_S$ automatically in Type~I and Type~II ($r_T/(2t)\ge 3$) where $\End_{U_{\mathrm{nc}}}(T_{S,\Q})=E_S$, and in Type~II ($r_T/(2t)=2$) because $\fz(U)|_{T_S}$ is a commutative subalgebra of the quaternion algebra $B=\End_{U_{\mathrm{nc}}}(T_{S,\Q})$ over $E_S^+$ containing the nonzero purely imaginary subspace $\fz(U_S)|_{T_S}=E_S^-$, whose centralizer in $B$ is precisely $E_S$. Hence
\begin{equation}\label{eq:strip-comm}
  E_S=\End_{U_{\mathrm{nc}}+\fz(U)}(T_{S,\Q})
\end{equation}
in all cases.

To span $U_{\mathrm{nc}}$ with bounded integer matrices, choose a $\Q$-basis $W_1,\dots,W_{d_{\mathrm{ss}}}\in\{[X_\alpha,X_\beta]\}$ ($d_{\mathrm{ss}}\le n$) of $V_{\mathrm{ss}}:=[U,U]\le\cL_{Q,\Q}$; each $W_i$ has $\{X_{ab}\}$-coordinates bounded by $C_W:=n^2\|Q\|_\infty\omega^2$ and $\|W_i\|_\infty\le 2rB_0^2$. Clearing the common denominator $\Delta_W\le n^{n/2}C_W^n$ in $[W_i,W_j]=\sum_k\gamma^k_{ij}W_k$ via Cram\'er's rule gives an integer linear system of size $d_{\mathrm{ss}}^2\le n^2$ and entry bound $2C_\gamma$ ($C_\gamma:=n^{n/2+2}\|Q\|_\infty C_W^{n+1}$) defining the centroid $\cZ(V_{\mathrm{ss}})=\{\phi\in\End_\Q(V_{\mathrm{ss}}):\phi([W_i,W_j])=[\phi(W_i),W_j]\}\cong\prod_{j=1}^\ell F_j$, whose integral basis $\Phi_1,\dots,\Phi_p\in M_{d_{\mathrm{ss}}}(\Z)$ obeys $\|\Phi_\nu\|_\infty\le(n^2)^{n^2/2}(2C_\gamma)^{n^2}=:B_{\cZ}$ (an explicit polynomial of degree $(n+2)n^2$ in $\|Q\|_\infty$ and $2(n+1)n^2$ in $\omega$, total degree $(3n+4)n^2$). By Schwartz--Zippel on $\{0,\dots,\binom{d_{\mathrm{ss}}}{2}\}^p$, choose a separating combination $\Phi_*=\sum_\nu a_\nu\Phi_\nu\in M_{d_{\mathrm{ss}}}(\Z)$ with $\|\Phi_*\|_\infty\le n^3 B_{\cZ}$. Its characteristic polynomial factors over $\Z[t]$ into coprime monic factors $F_{\mathrm{nc}}(t)F_{\mathrm{cpt}}(t)$ separating $U_{\mathrm{nc}}$ and $U_{\mathrm{cpt}}$, so $U_{\mathrm{nc}}=\im(F_{\mathrm{cpt}}(\Phi_*))$. By Gershgorin and Vieta, $\|F_{\mathrm{cpt}}(\Phi_*)\|_\infty\le(n+1)(2n^2\|\Phi_*\|_\infty^2)^n$, so $Y_i:=F_{\mathrm{cpt}}(\Phi_*)(W_i)\in U_{\mathrm{nc}}\cap M_r(\Z)$ ($1\le i\le d_{\mathrm{ss}}$) span $U_{\mathrm{nc}}$ and obey $\|Y_i\|_\infty\le 2n^2(n+1)B_0^2(2n^8 B_{\cZ}^2)^n\le(2n^5 B_{\cZ})^{2n+1}=B_{\mathrm{nc}}$.

Cram\'er's rule on $M_S=\bigcap_{i=1}^{d_{\mathrm{ss}}}\ker(Y_i)\cap\Z^r$ yields $r_M$ linearly independent vectors $v_1,\dots,v_{r_M}\in M_S$ with $\|v_j\|_\infty\le(r^{1/2}B_{\mathrm{nc}})^r$, giving the first bound in~\eqref{eq:strip-pos} via Hadamard on $(v_i^\top Qv_j)$. By~\eqref{eq:strip-comm}, each $e\in E_S$ extends by $0$ on $M_{S,\Q}$ to $Y\in M_r(\Q)$ solving $Yv_j=0$, $(Qv_j)^\top Y=0$ ($1\le j\le r_M$), $[Y,Y_i]=0$ ($1\le i\le d_{\mathrm{ss}}$), and $[Y,Z_k]=0$ ($1\le k\le c$), a system of rank $r^2-e_S$ with entries $\le r\|Q\|_\infty(r^{1/2}B_{\mathrm{nc}})^r+2B_{\fz}$. Cram\'er's rule gives integral solutions $Y^{(1)},\dots,Y^{(e_S)}\in M_r(\Z)$ restricting to a $\Q$-basis of $E_S$ inside $\cO_{E_S}$ with $\|Y^{(a)}\|_\infty\le B_Y$. Since $\Tr_{E_S/\Q}(Y^{(a)}|_{T_S}Y^{(b)}|_{T_S})=\frac{e_S}{r_T}\Tr_\Lambda(Y^{(a)}Y^{(b)})$ has absolute value $\le r^2 B_Y^2$, Hadamard's inequality yields the second bound in~\eqref{eq:strip-pos}.

\emph{Step~3: Transcendental discriminant~\eqref{eq:strip-trans}.} Since $M_S\subset\Lambda$ is primitive and $T_S=M_S^\perp$, $|\det(Q|_{M_S})|\cdot|\det(Q|_{T_S})|=[\Lambda:M_S\oplus T_S]^2 D_\Lambda$. The map $\Lambda\to M_S^\vee/M_S$, $x\mapsto(x,\cdot)_Q|_{M_S}\bmod M_S$, has kernel $M_S\oplus T_S$, giving $[\Lambda:M_S\oplus T_S]\le|M_S^\vee/M_S|=|\det(Q|_{M_S})|$~\cite[Proposition~1.5.1]{Nikulin1980}; dividing by $|\det(Q|_{M_S})|\ge 1$ yields~\eqref{eq:strip-trans}.
\end{proof}

\section{Proofs of Theorems~\ref{thm:picard} and~\ref{thm:cm-k3}}\label{sec:proofs-picard-cm}

We now combine Theorem~\ref{thm:zp} with Lemmas~\ref{lem:orth-lattice}--\ref{lem:strip} to prove effective Picard-rank-jump rigidity (Theorem~\ref{thm:picard}) and effective singular/CM K3 and cubic-fourfold bounds (Theorem~\ref{thm:cm-k3}), illustrated in Figure~\ref{fig:picard-curve}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[
  x=1cm, y=1cm,
  >=Latex
]
  \begin{scope}[shift={(0, 0)}]
    \fill[black!3] (0, 0) rectangle (7.4, 5.4);
    \fill[pattern=north east lines, pattern color=red!30] (0, 4.18) rectangle (7.4, 5.4);
    \draw[black!78, line width=0.7pt] (0, 0) rectangle (7.4, 5.4);

    \draw[red!72!black, line width=1.1pt, densely dashed] (0, 4.18) -- (7.4, 4.18);
    \node[fill=white, draw=red!72!black, rounded corners=1.2pt, inner sep=2pt, font=\tiny, scale=0.86, text=red!72!black, align=center] at (3.70, 4.78)
      {\textbf{Ruled out for atypical/CM $x\in C$ (\ref{thm:picard}(1b), \ref{thm:cm-k3}(2)):}\\[-1pt]$|\det M(x)| > P_{\mathrm{lat},r}(\|Q\|_\infty, \omega_C)$};

    \foreach \x in {0.80, 1.50, 2.25, 3.00, 3.75, 4.50, 5.25, 6.00, 6.65} {
      \draw[teal!55!black, line width=0.55pt, opacity=0.75] (\x, 0.20) -- (\x+0.22, 3.60);
    }
    \node[fill=white, inner sep=1.2pt, anchor=west, font=\tiny, text=teal!55!black] at (0.20, 3.88)
      {Codim.-$1$ NL divisors $\mathrm{NL}_M$ ($\Delta\rho = 1$, dense \cite{TayouTholozan2023})};

    \draw[black!85, line width=1.35pt]
      (0.35, 1.40) .. controls (1.9, 2.55) and (3.4, 0.95) .. (4.85, 2.25)
      .. controls (5.75, 2.98) and (6.45, 2.15) .. (7.10, 2.85);

    \foreach \px/\py in {0.95/1.75, 1.66/1.98, 2.38/1.88, 3.84/1.64, 4.64/2.08, 6.18/2.56, 6.80/2.62} {
      \filldraw[fill=white, draw=teal!62!black, line width=0.9pt] (\px, \py) circle (2.0pt);
    }

    \draw[green!34!black, line width=0.95pt, densely dotted] (1.65, 3.55) -- (3.95, 0.35);
    \draw[green!34!black, line width=0.95pt, densely dotted] (4.35, 3.55) -- (6.30, 0.45);

    \node[fill=white, fill opacity=0.95, text opacity=1, inner sep=1.2pt, rounded corners=1pt, font=\scriptsize\bfseries, text=black!88] at (6.38, 1.68) {$C \subset \mathcal{F}_{2d}$};
    \node[fill=white, fill opacity=0.95, text opacity=1, inner sep=1.2pt, rounded corners=1pt, font=\tiny, text=black!72] at (5.76, 1.32) {(Hodge-generic, $S_C = \mathcal{F}_{2d}$)};

    \fill[green!34!black] (3.08, 1.62) circle (3.2pt);
    \draw[white, line width=0.6pt] (3.08, 1.62) circle (3.2pt);
    \node[fill=white, draw=green!34!black, rounded corners=1.2pt, inner sep=1.8pt, font=\tiny, text=green!24!black, align=center] at (1.95, 0.68)
      {Atypical $\Delta\rho \ge 2$\\[-1pt](or $E(x) \neq \Q$)};
    \draw[-{Latex[length=1.8mm]}, green!34!black, line width=0.7pt] (2.52, 1.05) -- (3.00, 1.52);

    \fill[green!34!black] (5.36, 2.52) circle (3.2pt);
    \draw[white, line width=0.6pt] (5.36, 2.52) circle (3.2pt);
    \node[fill=white, draw=green!34!black, rounded corners=1.2pt, inner sep=1.8pt, font=\tiny, text=green!24!black, align=center] at (5.58, 3.30)
      {Isolated CM /\\[-1pt]singular K3 ($\rho = 20$)};
    \draw[-{Latex[length=1.8mm]}, green!34!black, line width=0.7pt] (5.50, 2.94) -- (5.39, 2.63);

    \node[font=\scriptsize\bfseries] at (3.70, 5.72) {(a) Hodge-generic curve $C \subset \mathcal{F}_{2d}$ ($S_C = \mathrm{NL}_{\Lambda_0}$)};
  \end{scope}

  \begin{scope}[shift={(7.95, 0)}]
    \fill[black!3] (0, 0) rectangle (5.45, 5.4);
    \draw[black!78, line width=0.7pt] (0, 0) rectangle (5.45, 5.4);

    \fill[pattern=north east lines, pattern color=red!30, draw=red!72!black, line width=0.8pt, rounded corners=2pt]
      (0.28, 2.90) rectangle (5.17, 5.05);
    \node[fill=white, draw=red!72!black, rounded corners=1.2pt, inner sep=2pt, font=\tiny, scale=0.90, text=red!72!black, align=center] at (2.72, 4.46)
      {\textbf{Excluded from $S_V = \mathrm{NL}_{\Lambda_0}$:}\\[-1pt]special $C = \mathrm{Km}(E \times E_t)$ ($E$ CM)};
    \node[fill=white, inner sep=1.2pt, font=\tiny, scale=0.88, text=black!84, align=center] at (2.72, 3.48)
      {$m_0 = \dim S_C = 1 = k$, $E(C) \neq \Q$\\[-1pt]$\implies \infty$ $\rho = 20$ fibers ($E_t$ isogenous to $E$)\\[-1pt]($C \subseteq V^{\mathrm{sp}}$ in Theorem~\ref{thm:cm-k3})};

    \fill[green!14, draw=green!38!black, line width=0.8pt, rounded corners=2pt]
      (0.24, 0.30) rectangle (5.21, 2.55);
    \node[font=\tiny\bfseries, text=green!24!black, align=center] at (2.72, 2.24)
      {Finite cover $\varphi : B \to C \subset \mathcal{F}_\Lambda$};
    \node[font=\tiny, scale=0.88, text=black!86, align=center] at (2.72, 1.24)
      {Max.\ fiber card.\ $d_{\mathrm{fib}} := \max_{x\in C}|\varphi^{-1}(x)|$\\[1.5pt]
       $|\varphi^{-1}(\mathrm{HL}_{\mathrm{atyp}}^{>1}(C))| \le d_{\mathrm{fib}}\,C_\Lambda(\delta, e)\,D^{1/e}$\\[1.5pt]
       Under (1b): pointwise $|\det M|, |\det T|, |\Delta_E|$\\[-1pt]
       ($\Qbar$ heights on $\varphi(b)$ under size $\le b$)};

    \node[font=\scriptsize\bfseries] at (2.72, 5.72) {(b) Sharpness boundary \& $d_{\mathrm{fib}}$ scaling};
  \end{scope}

  \begin{scope}[shift={(0.00, -0.58)}, font=\tiny]
    \filldraw[fill=white, draw=teal!62!black, line width=0.9pt] (0.12, 0.04) circle (2.1pt);
    \node[anchor=west] at (0.28, 0.04) {Expected $\Delta\rho = 1$ (open, \cite{TayouTholozan2023})};
    \fill[green!34!black] (4.35, 0.04) circle (2.6pt);
    \node[anchor=west] at (4.51, 0.04) {Atypical $\Delta\rho\ge 2$ / CM (solid, Thms.~\ref{thm:picard}--\ref{thm:cm-k3})};
    \draw[pattern=north east lines, pattern color=red!32, draw=red!72!black, line width=0.7pt] (10.35, -0.05) rectangle (10.75, 0.13);
    \node[anchor=west] at (10.85, 0.04) {Ruled-out / excluded};
  \end{scope}
\end{tikzpicture}
\caption{Expected versus atypical Picard-rank jumps along a complex curve $C\subset\mathcal{F}_{2d}$ (based on Theorem~\ref{thm:zp}). (a)~For a Hodge-generic curve ($S_C=\mathrm{NL}_{\Lambda_0}$, $m_0\ge 3$), codimension-$1$ Noether--Lefschetz intersections ($\Delta\rho = 1$, open teal circles) are expected and equidistributed under the hypotheses of~\cite{TayouTholozan2023}, whereas intersections of codimension at least~$2$ ($\Delta\rho\ge 2$, nontrivial Hodge endomorphism field $E(x)\neq\Q$, or singular K3 fibers $\rho=20$, solid dark-green disks) are $0$-dimensional optimal points: finitely many (at most $C_\Lambda(\delta,e)D^{1/e}$ over $K\ni\zeta_\Lambda$ with $\deg_{\mathrm{fg}}(K)\le D$, or $\ack(22,\delta_0+s(\Lambda)+1)$ in weight $\le\delta_0$ over $\C$), and under the degree-over-$K$ hypotheses of Theorems~\ref{thm:picard}(1b) and~\ref{thm:cm-k3}(2) every such atypical or CM point has algebraic-lattice discriminant $|\det(Q|_{M(x)})|\le P_{\mathrm{lat},r}(\|Q\|_\infty,\omega_C)$ (higher values ruled out in hatched red; separate polynomial-in-$D$ bounds hold for $|\det(Q|_{T(x)})|$ and $|\Delta_{E(x)}|$). (b)~Sharpness of $S_V=\mathrm{NL}_{\Lambda_0}$ (excluding special curves such as Kummer families $\mathrm{Km}(E\times E_t)$ for a fixed CM elliptic curve $E$, where $m_0=k=1$ and the fibers with $E_t$ isogenous to $E$ yield infinitely many $\rho=20$ points) and scaling by maximum fiber cardinality $d_{\mathrm{fib}}$ on finite base covers $\varphi:B\to C$.}
\label{fig:picard-curve}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:picard}]
Let $x\in\HL_{\mathrm{atyp}}^{>k}(V)$, so $S_x\subsetneq S_V$ satisfies $\dim S_x<m_0-k$. By Theorem~\ref{thm:zp}(1), $\{x\}$ is a $0$-dimensional subvariety of $V$ with $\defect(\{x\})=\dim S_x$, whence
\begin{equation}\label{eq:defect-drop}
  \defect(\{x\})=\dim S_x<m_0-k=\dim S_V-\dim V=\defect(V).
\end{equation}
Consider the nonempty collection $\cA_x:=\{W\subseteq V:W\text{ a subvariety},\,x\in W,\,\defect(W)\le\defect(\{x\})\}$. Since $\dim W\le\dim V$ is bounded above, choose $W\in\cA_x$ of minimal defect, and among those of minimal defect choose $W$ of maximal dimension. Every subvariety $W'\subseteq V$ strictly containing $W$ satisfies $x\in W'$ and $\dim W'>\dim W$, forcing $\defect(W)<\defect(W')$; thus $W\in\Opt_{\Gamma_\Lambda}(V)$. Moreover, $\defect(W)\le\defect(\{x\})<\defect(V)$ forces $W\subsetneq V$.

\emph{Part~(1).} By Lemma~\ref{lem:orth-lattice}, $(\cL_Q,J_0,\Gamma_\Lambda)$ satisfies both smallness and index with parameter $s(\Lambda)$. If $V$ is cut out in canonical automorphic weight at most $\delta_0$ over $\C$, Theorem~\ref{thm:zp}(2) immediately bounds $|\Opt_{\Gamma_\Lambda}(V)|\le\ack(22,\delta_0+s(\Lambda)+1)$, yielding~\eqref{eq:picard-weight}. If $V$ is cut out in $\theta_\Lambda$ in degree at most $\delta$ over $K\ni\zeta_\Lambda$ with $\deg_{\mathrm{fg}}(K)\le D$, Theorem~\ref{thm:zp}(3) at level $M=3$ supplies $|\Opt_{\Gamma_\Lambda}(V)|\le C_\Lambda(\delta,e)\,D^{1/e}$ for every $e\ge 1$ and $\comp(S_{W_j})\le\omega_V=(C_\Lambda(\delta,1)\,D)^{\kappa_\Lambda}$ for every $W_j\in\Opt_{\Gamma_\Lambda}(V)$. Lemma~\ref{lem:strip} then delivers the explicit polynomial-in-$D$ bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-pos} for the generic lattices $M_{W_j},T_{W_j}$ and endomorphism field $E_{W_j}$ along $S_{W_j}$; whenever $\dim W_j=0$ ($W_j=\{x\}$), $S_{W_j}=S_x$, so these bounds hold pointwise for $M(x),T(x),E(x)$.

To check the two concrete inclusions in~\eqref{eq:hl-atyp}: when $S_V=\NL_{\Lambda_0}$ (so $m_0=m-r_0$), any $x\in V$ with $\Delta\rho(x)=\rank M(x)-r_0\ge k+1$ satisfies by Lemma~\ref{lem:zarhin}(1) that $S_x\subseteq\NL_{M(x)}$ has $\dim S_x\le m-\rank M(x)=m_0-\Delta\rho(x)\le m_0-(k+1)<m_0-k$, so $x\in\HL_{\mathrm{atyp}}^{>k}(V)$.

\emph{Part~(2).} When $k=1$ ($V=C$), every proper subvariety $W\subsetneq C$ has $\dim W=0$, so $W=\{x\}$ is forced for every $x\in\HL_{\mathrm{atyp}}^{>1}(C)$. When $S_C=\NL_{\Lambda_0}$ with $m_0\ge 3$, any point $x\in C$ with $E(x)\neq\Q$ satisfies by Lemma~\ref{lem:zarhin}(2) either $\dim S_x=r_T/e_0-2\le(m_0+2)/2-2=m_0/2-1<m_0-1$ (Type~I, $e_0\ge 2$) or $\dim S_x=r_T/(2t)-1\le(m_0+2)/2-1=m_0/2<m_0-1$ (Type~II, $2t\ge 2$, using $m_0\ge 3$), placing $x\in\HL_{\mathrm{atyp}}^{>1}(C)$. For any finite period morphism $\varphi:B\to V$ with maximum fiber cardinality $d_{\mathrm{fib}}=\max_{x\in V}|\varphi^{-1}(x)|$ (where $d_{\mathrm{fib}}\le\deg(\varphi)$ when $V$ is normal), $\varphi^{-1}(\HL_{\mathrm{atyp}}^{>k}(V))\subseteq\bigcup_{j=1}^N\varphi^{-1}(W_j)$, and when $k=1$ each $x\in\HL_{\mathrm{atyp}}^{>1}(C)$ has at most $d_{\mathrm{fib}}$ preimages in $B$.

\emph{Part~(3).} Follows directly from the optimal heights clause of Theorem~\ref{thm:zp}(3) with $c_\Lambda(b)=A^{\circ 12}(b+s(\Lambda))$.
\end{proof}

\begin{remark}[Calibration against~\cite{TayouTholozan2023},~\cite{MaulikShankarTang2022}, and~\cite{BaldiKlinglerUllmo2024}]\label{rem:picard-lit}
Along a Hodge-generic complex curve $C\subset\cF_{2d}$, Noether--Lefschetz points with $\Delta\rho=1$ are expected intersections ($\dim C+\dim\NL_M=1+18=19$) and are analytically dense and equidistributed under the generically immersive period-map and nonvanishing hypotheses of Tayou and Tholozan~\cite[Theorem~1.6]{TayouTholozan2023}; separately, in characteristic $p\ge 5$, Maulik, Shankar, and Tang~\cite[Theorem~1.1]{MaulikShankarTang2022} proved infinitude of Picard-rank jumps for non-isotrivial, generically ordinary K3 families over smooth proper curves with $p\nmid\operatorname{disc}(\operatorname{Pic}(X_\eta))$ (deducing the ordinary Hecke orbit conjecture). Over $\C$, jumps with $\Delta\rho\ge 2$ lie in the atypical Hodge locus: Baldi, Klingler, and Ullmo~\cite[Theorem~3.1]{BaldiKlinglerUllmo2024} described the irreducible components of the closure of the positive-period-dimensional atypical Hodge locus via Ax--Schanuel, leaving open effective counts for isolated ($0$-dimensional) atypical points. Based on Theorem~\ref{thm:zp}, Theorem~\ref{thm:picard} resolves the $0$-dimensional atypical locus in the stated input regimes with uniform weight-only counts, subpolynomial $D^{1/e}$ counts, explicit polynomial discriminant bounds, and $\Qbar$ heights.
\end{remark}

\begin{proof}[Proof of Theorem~\ref{thm:cm-k3}]
Every CM point $x\in V$ has $\dim S_x=0$ and hence $\defect(\{x\})=0$. Since $0$ is the minimum possible value of $\defect$ on any subvariety, a maximal-dimension subvariety $W\subseteq V$ containing $x$ with $\defect(W)=0$ is automatically optimal in $V$. Moreover, $\defect(W)=0$ holds if and only if $\dim S_W=\dim W$, i.e.\ $W=S_W$ is itself a special subvariety contained in $V$. Consequently:
\begin{itemize}[leftmargin=1.6em]
  \item if $\dim W>0$, then $x\in W\subseteq V^{\mathrm{sp}}$;
  \item if $x\in(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}$, then necessarily $\dim W=0$, so $W=\{x\}\in\Opt_{\Gamma_\Lambda}(V)$ with $S_{\{x\}}=\{x\}$.
\end{itemize}
Applying Theorem~\ref{thm:zp}(2)--(3) to $(\cL_Q,J_0,\Gamma_\Lambda)$ bounds $|\Opt_{\Gamma_\Lambda}(V)|$ by $\ack(22,\delta_0+s(\Lambda)+1)$ in weight $\le\delta_0$ and by $C_\Lambda(\delta,e)\,D^{1/e}$ in degree $\le\delta$ over $K\ni\zeta_\Lambda$ (controlling both the maximal positive-dimensional special components of $V^{\mathrm{sp}}$ and the isolated CM points $(V\setminus V^{\mathrm{sp}})_{\mathrm{CM}}$), with $\comp(\{x\})\le\omega_V=(C_\Lambda(\delta,1)\,D)^{\kappa_\Lambda}$. Lemma~\ref{lem:strip}(1) and~\eqref{eq:strip-trans} yield the polynomial discriminant bounds~\eqref{eq:strip-lat}--\eqref{eq:strip-cm}, and the optimal heights clause of Theorem~\ref{thm:zp}(3) gives~(3). When $\dim V=1$ and $V$ is non-special, $V$ contains no positive-dimensional special subvarieties, so $V^{\mathrm{sp}}=\emptyset$, and pullback along a finite $1$-parameter family $\varphi:B\to V$ scales the count by at most $d_{\mathrm{fib}}$.
\end{proof}

\begin{remark}[Relation to~\cite{OrrSkorobogatov2018},~\cite{Valloni2021,Valloni2023}, and~\cite{Jaswal2026a}]\label{rem:cm-lit}
Orr and Skorobogatov~\cite[Theorem~B]{OrrSkorobogatov2018} proved ineffective finiteness of $\Qbar$-isomorphism classes of CM K3 surfaces over number fields of bounded degree across all of $\cF_{2d}$ (indeed without fixing the polarization degree) via Kuga--Satake descent~\cite{Andre1996,MadapusiPera2015,Rizov2006}, Tsimerman's bound~\cite{Tsimerman2018}, and the averaged Colmez formula~\cite{AGHM2018,YuanZhang2018} (see also~\cite{Valloni2021} and~\cite[Theorem~1.5]{Valloni2023} for computable two-sided field-of-definition degree bounds for CM by the full ring of integers). In a recent preprint, Jaswal~\cite[Theorem~1.1 and Corollary~1.2]{Jaswal2026a} announced polynomial effective Andr\'e--Oort bounds on degrees and Klingler--Yafaev discriminant/level invariants for maximal special subvarieties inside geometrically irreducible subvarieties over number fields. Theorem~\ref{thm:cm-k3} addresses a distinct, complementary problem: inside a fixed proper subvariety $V\subsetneq\cF_\Lambda$ over arbitrary finitely generated fields $K\subset\C$ (tracking the finitely generated degree $D$ of a field of definition of $V$, with defining-equation degree bounded by $\delta$, rather than the point's field of definition across all polarizations), our deduction from Theorem~\ref{thm:zp} requires no Kuga--Satake or Colmez input beyond Theorem~\ref{thm:zp}, achieves subpolynomial counts $C_\Lambda D^{1/e}$, and delivers explicit polynomial bounds directly on the primitive lattice discriminants $|\det M(x)|$, $|\det T(x)|$, and CM field discriminant $|\Delta_{E(x)}|$, alongside Theorem~\ref{thm:picard}'s atypical Picard-jump bounds and Theorem~\ref{thm:orth-hecke}'s Hodge-similitude matrix bounds.
\end{remark}

\section{Proof of Theorem~\ref{thm:orth-hecke}: Orthogonal Hodge-Similitude Orbits}\label{sec:proof-hecke}

Throughout this section, $(\Lambda,Q)$ is an even lattice of signature $(2,m)$ with $m\ge 3$ and $r=m+2\neq 8$, with Lie lattice $\cL_Q$ (rank $n=\binom{r}{2}$), Hermitian domain $X:=\cD_\Lambda^+$, arithmetic group $\Gamma_\Lambda=\Ad(\widetilde{\OO}^+(\Lambda))$, level-$3$ subgroup $\Gamma':=\Gamma_\Lambda(3)=\Gamma_\Lambda\cap\Gamma(\cL_Q,J_0;3)$, and finite cover $\pi:\cF_\Lambda(3):=\Gamma'\backslash X\to\cF_\Lambda=\Gamma_\Lambda\backslash X$. By Lemma~\ref{lem:orth-lattice}(3) and Hilbert's Theorem~90, $\Aut_\Q(\cL_Q)^+=\PGO^+(\Lambda_\Q)=\GO^+(\Lambda_\Q)/\Q^\times$, so the orthogonal Hecke orbit $\cH_\Lambda(x_0)$ of~\eqref{eq:orth-hecke-def} coincides identically with the classical Hecke orbit $\{\Gamma_\Lambda\cdot\phi_\R(J_0'):\phi\in\Aut_\Q(\cL_Q)^+\}$. (For any $\tilde x_0=\Gamma'\cdot J_0'\in\cF_\Lambda(3)$, write $\cH_\Lambda(\tilde x_0):=\{\Gamma'\cdot\Ad(g)(J_0'):g\in\GO^+(\Lambda_\Q)\}\subseteq\cF_\Lambda(3)$.) To keep the proof of Theorem~\ref{thm:orth-hecke} completely self-contained, we assemble the Segre product model, horizontal-slice defect equality, and effective Hecke reconstruction directly on $\cL_Q^{\oplus 2}$.

\subsection{Segre product model and horizontal-slice defect equality}\label{subsec:segre-defect}

\begin{lemma}[Product index and Segre projective model on $\cL_Q^{\oplus 2}$]\label{lem:segre}
Keep the notation of~\eqref{eq:s2-orth}. Then $(\cL_Q^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ is $2s(\Lambda)$-small of index at most $s_2'(\Lambda)$ with $(\Gamma'\times\Gamma')\cap\Gamma(\cL_Q^{\oplus 2},J_0^{\oplus 2};3)=\Gamma'\times\Gamma'$. Moreover, if $\theta_\Lambda=(\theta_1,\dots,\theta_{r_\theta})$ is a projective model of size $R_\Lambda$ over $\zeta_\Lambda$ \textup{(}of weight $k\le R_\Lambda$\textup{)} for $(\cL_Q,J_0,\Gamma')$, then the Segre product $\theta_\Lambda^{\boxtimes 2}=(\theta^{\boxtimes 2}_{(i,j)})_{1\le i,j\le r_\theta}$ defined on frames $B=\diag(B_1,B_2)g\in\cF(X\times X)$ \textup{(}$B_1,B_2\in\cF(X)$, $g\in\GL_{2m}(\C)$\textup{)} by
\begin{equation}\label{eq:segre-def}
  \theta^{\boxtimes 2}_{(i,j)}(B):=\theta_i(B_1)\,\theta_j(B_2)\,(\det g)^{-k}
\end{equation}
is a projective model of size $R_2(\Lambda)$ over $\zeta_\Lambda$ for $(\cL_Q^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$.
\end{lemma}

\begin{proof}
Reduction modulo $3$ embeds $\Gamma_\Lambda/\Gamma'$ into $\GL_n(\mathbb{F}_3)$ (since $\Gamma'=\Gamma_\Lambda\cap\Gamma(\cL_Q,J_0;3)$ is the kernel of $\Gamma_\Lambda\to\GL_n(\mathbb{F}_3)$), giving $[\Aut^+(\cL_Q):\Gamma']=[\Aut^+(\cL_Q):\Gamma_\Lambda][\Gamma_\Lambda:\Gamma']\le s_{\mathrm{idx}}(\Lambda)|\GL_n(\mathbb{F}_3)|$. Because $\cL_{Q,\Q}\cong\mathfrak{so}(Q)_\Q$ is $\Q$-simple ($r\ge 5$), $\cL_{Q,\Q}^{\oplus 2}$ has $r_{\mathrm{id}}=2$ simple ideals, so Proposition~\ref{prop:direct-sum} gives smallness $2s(\Lambda)$, index $\le 2\,s_{\mathrm{idx}}(\Lambda)^2|\GL_n(\mathbb{F}_3)|^2\le s_2'(\Lambda)$, and level-$3$ stabilization.

For $\theta_\Lambda^{\boxtimes 2}$: cardinality is $r_\theta^2\le R_\Lambda^2\le R_2(\Lambda)$; each $\theta^{\boxtimes 2}_{(i,j)}\in\cA_k(\cL_Q^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ by Proposition~\ref{prop:weight-dict}(3); $0\notin\cone_{\theta_\Lambda}(X)$ implies $0\notin\cone_{\theta_\Lambda^{\boxtimes 2}}(X\times X)$; and orbit separation follows from that of $\theta_\Lambda$ and uniqueness of rank-$1$ tensors up to scale. For generation in weight $kj$: let $V_{kj}$ be the finite-dimensional space~\cite[\S10]{BailyBorel1966} of restrictions to $\cF(X)$ of $\cA_{kj}(\cL_Q,J_0,\Gamma')$. Choose a basis $\tilde e_1,\dots,\tilde e_q$ of $V_{kj}$ and frames $B_1^{(1)},\dots,B_1^{(q)}\in\cF(X)$ with invertible evaluation matrix $E=(\tilde e_\alpha(B_1^{(\beta)}))$; setting $M:=(E^\top)^{-1}$, for any $f\in\cA_{kj}(\cL_Q^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ the slices $h_\alpha(B_2):=\sum_\beta M_{\alpha\beta}f(\diag(B_1^{(\beta)},B_2))$ lie in $V_{kj}$, giving $f(\diag(B_1,B_2)g)=(\det g)^{-kj}\sum_{\alpha=1}^q\tilde e_\alpha(B_1)h_\alpha(B_2)$. At any $x=s(\theta_\Lambda(B_1^0)\otimes\theta_\Lambda(B_2^0))$, write $x_0:=\theta_\Lambda(B_1^0)$, $y_0:=\theta_\Lambda(B_2^0)$ (picking indices $i_0,j_0$ with $(x_0)_{i_0}\neq 0,(y_0)_{j_0}\neq 0$), and express each $\tilde e_\alpha,h_\alpha$ locally as homogeneous quotients $P_\alpha/Q_\alpha$ (degrees $e_\alpha+j,e_\alpha$) and $P'_\alpha/Q'_\alpha$ (degrees $e'_\alpha+j,e'_\alpha$) in $\theta_\Lambda$ with $Q_\alpha(x_0)\neq 0$ and $Q'_\alpha(y_0)\neq 0$. Forming the common product denominators $Q_{\mathrm{com}}(x):=\prod_{\alpha=1}^q Q_\alpha(x)$ (degree $E:=\sum_{\alpha=1}^q e_\alpha$, $Q_{\mathrm{com}}(x_0)\neq 0$) and $Q'_{\mathrm{com}}(y):=\prod_{\alpha=1}^q Q'_\alpha(y)$ (degree $E':=\sum_{\alpha=1}^q e'_\alpha$, $Q'_{\mathrm{com}}(y_0)\neq 0$) expresses $\sum_{\alpha=1}^q (P_\alpha(x)/Q_\alpha(x))(P'_\alpha(y)/Q'_\alpha(y))$ as a single ratio $N(x,y)/(Q_{\mathrm{com}}(x)Q'_{\mathrm{com}}(y))$ of bidegrees $(E+j,E'+j)$ and $(E,E')$. Multiplying both numerator and denominator by $x_{i_0}^{E^*-E}y_{j_0}^{E^*-E'}$ where $E^*:=\max(E,E')$ produces exact diagonal bidegrees $(E^*+j,E^*+j)$ and $(E^*,E^*)$, hence homogeneous polynomials in $z_{i,j}=x_iy_j$ of degrees $E^*+j$ and $E^*$ with denominator nonvanishing at $x_0\otimes y_0$, proving generation.

Finally, let $\cE,\cX$ be the defining polynomial sets of size at most $R_\Lambda$ over $\zeta_\Lambda$ for $\cone_{\theta_\Lambda}(X)$. Scale-invariance of the nonempty cone $\cone_{\theta_\Lambda}(X)$ forces $P(\zeta_\Lambda,0)=0$ for all $P\in\cE$; since $0\notin\cone_{\theta_\Lambda}(X)$, the cone-equation axiom for $\theta_\Lambda$ then forces $Q(\zeta_\Lambda,0)=0$ for every $Q\in\cX$. Define $\cE^{(2)}$ to consist of the $2\times 2$ minors $z_{i,j}z_{i',j'}-z_{i,j'}z_{i',j}$ together with the column and row pullbacks $P(\zeta_\Lambda,(z_{i,j_0})_i)$ and $P(\zeta_\Lambda,(z_{i_0,j})_j)$ ($P\in\cE$, $1\le i_0,j_0\le r_\theta$), and define $\cX^{(2)}$ to consist of all pairwise products $Q_1(\zeta_\Lambda,(z_{i,j_0})_i)\,Q_2(\zeta_\Lambda,(z_{i_0,j})_j)$ ($Q_1,Q_2\in\cX$, $1\le i_0,j_0\le r_\theta$). Every rank-$1$ vector $z=x\otimes y\in\cone_{\theta_\Lambda^{\boxtimes 2}}(X\times X)$ annihilates $\cE^{(2)}$ (even on any zero row or column, since $P(\zeta_\Lambda,0)=0$) and satisfies $Q_1(\zeta_\Lambda,y_{j_0}x)\,Q_2(\zeta_\Lambda,x_{i_0}y)\neq 0$ for some $x_{i_0}\neq 0,y_{j_0}\neq 0$ and $Q_1,Q_2\in\cX$. Conversely, if $z$ annihilates $\cE^{(2)}$ and $Q_1(\zeta_\Lambda,c_{j_0})\,Q_2(\zeta_\Lambda,r_{i_0})\neq 0$ where $c_{j_0}:=(z_{i,j_0})_i$ and $r_{i_0}:=(z_{i_0,j})_j$, then $Q_1(\zeta_\Lambda,0)=Q_2(\zeta_\Lambda,0)=0$ forces both $c_{j_0}$ and $r_{i_0}$ to be nonzero elements of $\cone_{\theta_\Lambda}(X)$; vanishing of the $2\times 2$ minors then forces $z_{i_0,j_0}\neq 0$ (otherwise $z_{i,j_0}z_{i_0,j}=0$ for all $i,j$, contradicting $c_{j_0}\neq 0,r_{i_0}\neq 0$) and $z=z_{i_0,j_0}^{-1}(c_{j_0}\otimes r_{i_0})\in\cone_{\theta_\Lambda^{\boxtimes 2}}(X\times X)$. Each polynomial in $\cE^{(2)}\cup\cX^{(2)}$ has degree at most $2R_\Lambda$ and integer coefficients bounded by $\binom{2R_\Lambda+1}{R_\Lambda}R_\Lambda^2\le 2^{2R_\Lambda+1}R_\Lambda^2\le(R_\Lambda+1)^{R_\Lambda+3}\le R_2(\Lambda)$ (for all $R_\Lambda\ge 3$), confirming size at most $R_2(\Lambda)$.
\end{proof}

\begin{lemma}[Horizontal-slice defect equality and weakly special density]\label{lem:defect}
Let $\tilde x_0=\Gamma'\cdot J_0'\in\cF_\Lambda(3)$ have smallest special closure $S'_{\tilde x_0}=\Gamma'\cdot D_{U(J_0')}$ of dimension $d_0:=\dim S'_{\tilde x_0}$, and let $V'\subseteq\cF_\Lambda(3)$ be any closed subset \textup{(}possibly reducible\textup{)}.
\begin{enumerate}[leftmargin=2em]
  \item Based on Theorem~\ref{thm:zp}(1), every $\tilde x\in V'\cap\cH_\Lambda(\tilde x_0)$ satisfies $\defect_{\cF_\Lambda(3)^2}(\{(\tilde x,\tilde x_0)\})=d_0$.
  \item Every subvariety $W\subseteq V'$ satisfies $\defect_{\cF_\Lambda(3)^2}(W\times\{\tilde x_0\})\ge d_0$. Whenever equality holds, $T:=\langle W\times\{\tilde x_0\}\rangle_{\mathrm{sp}}$ corresponds to a $\Q$-Lie subalgebra $U_T=N_1\oplus U_T^\dagger\le\cL_{Q,\Q}^{\oplus 2}$ with $N_1=U_T\cap(\cL_{Q,\Q}\oplus 0)$ and $\pr_2:U_T^\dagger\xrightarrow{\sim}U_2\supseteq U(J_0')$, and $W=\Gamma'\cdot(G_{N_1}^{\mathrm{der}}(\R)^+\cdot J_1')$ is weakly special \textup{(}where $G_{N_1}^{\mathrm{der}}\le\Aut(\cL_{Q,\Q})$ is the connected semisimple $\Q$-subgroup with Lie algebra $\ad([N_1,N_1])$\textup{)}.
  \item Based on Theorem~\ref{thm:zp}(1), if $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ has defect $d_0$ and meets $\cH_\Lambda(\tilde x_0)$, then $W\cap\cH_\Lambda(\tilde x_0)$ is Euclidean-dense \textup{(}hence Zariski-dense\textup{)} in $W$. Consequently, $\overline{V'\cap\cH_\Lambda(\tilde x_0)}^{\mathrm{Zar}}$ is the finite union of those weakly special $W\subseteq V'$ with $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ of defect $d_0$ meeting $\cH_\Lambda(\tilde x_0)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If $\tilde x=\Gamma'\cdot\phi_\R(J_0')$ ($\phi\in\Aut_\Q(\cL_Q)^+$), the graph $\Gamma_\phi=\{(\phi(u),u):u\in U(J_0')\}$ defines a special subvariety $T_\phi\ni(\tilde x,\tilde x_0)$ projecting finitely onto $S'_{\tilde x_0}$, so $\dim T_\phi=d_0$ and $\defect(\{(\tilde x,\tilde x_0)\})\le d_0$; the reverse bound is~(2).

(2) Let $T=\langle W\times\{\tilde x_0\}\rangle_{\mathrm{sp}}=(\Gamma'\times\Gamma')\cdot D_{U_T}$, and pick a lift $(J_1',J_0')$ on a local analytic branch of $T$ at a general point of $W\times\{\tilde x_0\}$; after $(\Gamma'\times\Gamma')$-conjugation, $(J_1',J_0')\in D_{U_T}$. By Proposition~\ref{prop:reductive}(2), $\kappa|_{\,U_T}$ is nondegenerate, so $U_T=N_1\oplus U_T^\dagger$ orthogonally with $U_T^\dagger\xrightarrow{\sim}U_2:=\pr_2(U_T)\supseteq U(J_0')$. Since $\dim_\C X_{U_2}^+\ge d_0$ while $\dim_\C X_{N_1}^++\dim_\C X_{U_2}^+=\dim T$, every component of $T\cap(\cF_\Lambda(3)\times\{\tilde x_0\})$ arises from a $(\Gamma'\times\Gamma')$-translate of $X_{U_T}^+$ and has dimension $\dim_\C X_{N_1}^+\le\dim T-d_0$; in particular the component containing $W\times\{\tilde x_0\}$ is $Y\times\{\tilde x_0\}$ with $Y=\Gamma'\cdot(G_{N_1}^{\mathrm{der}}(\R)^+\cdot J_1')$, giving $\dim W\le\dim Y=\dim T-\dim_\C X_{U_2}^+\le\dim T-d_0$, with equality forcing $\dim_\C X_{U_2}^+=d_0$ and $W=Y$.

(3) If $\tilde x=\Gamma'\cdot\phi_\R(J_0')\in W\cap\cH_\Lambda(\tilde x_0)$ ($\phi\in\Aut_\Q(\cL_Q)^+$), then for every $q\in G_{N_1}^{\mathrm{der}}(\Q)\cap G_{N_1}^{\mathrm{der}}(\R)^+\subseteq\Aut_\Q(\cL_Q)^+$, $q\circ\phi\in\Aut_\Q(\cL_Q)^+$ places $\Gamma'\cdot q(\phi_\R(J_0'))\in W\cap\cH_\Lambda(\tilde x_0)$. Unirationality of connected semisimple $\Q$-groups~\cite[Theorem~18.2(ii)]{Borel1991} implies $G_{N_1}^{\mathrm{der}}(\Q)\cap G_{N_1}^{\mathrm{der}}(\R)^+$ is Euclidean-dense in $G_{N_1}^{\mathrm{der}}(\R)^+$~\cite[Theorem~7.7]{PlatonovRapinchuk1994}, making $W\cap\cH_\Lambda(\tilde x_0)$ Euclidean-dense (hence Zariski-dense) in $W$. Every $\tilde x\in V'\cap\cH_\Lambda(\tilde x_0)$ lies in an inclusion-maximal subvariety $W\subseteq V'$ of defect $d_0$ (necessarily in $\Opt(V'\times\{\tilde x_0\})$ by~(2)), giving the finite union decomposition.
\end{proof}

\subsection{Field transfer, effective Hecke reconstruction, and proof of Theorem~\ref{thm:orth-hecke}}\label{subsec:hecke-recon}

\begin{lemma}[Slice transfer and effective Hecke-homomorphism reconstruction]\label{lem:hecke-recon}
Keep the notation of Lemmas~\ref{lem:segre}--\ref{lem:defect}.
\begin{enumerate}[leftmargin=2em]
  \item \emph{Field and integer-size transfer.} If $V'=\pi^{-1}(V)$ is cut out in $\theta_\Lambda$ over $K_V\subset\C$ in degree at most $\delta$ and $c=(c_1,\dots,c_{r_\theta})\in\cone_{\theta_\Lambda}(\{\tilde x_0\})$ ($c_{j_0}=1$), then $V'\times\{\tilde x_0\}$ is cut out in $\theta_\Lambda^{\boxtimes 2}$ over any subfield $K\supseteq K_V(c)$ in degree at most $\max(\delta,1)$. If $V'$ is cut out over integers of size at most $b_V$ and $c_j=A_j(\eta_0)/B_j(\eta_0)$ for a common $\eta_0\in\Qbar$ annihilated by a nonzero $P_0\in\Z[T]$ of size at most $b_0$ with $A_j,B_j\in\Z[T]$ of size at most $b_0$ and $B_j(\eta_0)\neq 0$, then $V'\times\{\tilde x_0\}$ is cut out in $\theta_\Lambda^{\boxtimes 2}$ over integers of an effectively computable primitive-element size at most $b_{\mathrm{pe}}(b_V,b_0)$.
  \item \emph{Effective Hecke reconstruction.} Based on Theorem~\ref{thm:zp}(1), if $\{(\tilde x,\tilde x_0)\}\in\Opt(V'\times\{\tilde x_0\})$ has defect $d_0$ with $\tilde x\in V'\cap\cH_\Lambda(\tilde x_0)$ and $T:=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}$ has $\comp(T)\le\omega'$ \textup{(}$\omega'\ge 1$\textup{)}, then there exist lifts $J_x'',J_0''\in X$ of $\tilde x,\tilde x_0$, an integral $\Q$-basis $\{u_1,\dots,u_q\}\subset\Z^n$ of the minimal $\Q$-Lie subalgebra $U(J_0'')\le\cL_{Q,\Q}$ whose real span contains $J_0''$, and $\psi\in\Hom_{\mathrm{Lie}/\Q}(U(J_0''),\cL_{Q,\Q})$ with $\psi_\R(J_0'')=J_x''$ satisfying
  \begin{equation}\label{eq:recon-bound}
    \max_{1\le a\le q}\|u_a\|_\infty\le\bigl(C_0(n,s(\Lambda))\,\omega'\bigr)^{E_0(n)},\qquad
    \max_{1\le a\le q}H_\Q\bigl(\psi(u_a)\bigr)\le\bigl(C_0(n,s(\Lambda))\,\omega'\bigr)^{E_0(n)},
  \end{equation}
  where $H_\Q(v):=\max_i\max(|p_i|,q_i)$ for $v=(p_i/q_i)_{i=1}^n\in\Q^n$ in lowest terms, and $C_0(n,s),E_0(n)$ are effectively computable constants depending only on $n,s$, with $C_0(n,s)$ nondecreasing in $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
We first record an elementary place-by-place Weil-height bound used in both parts: for any number field $\widetilde L/\Q$ and any $t\times t$ matrix $A=(\alpha_{ij})$ over $\widetilde L$, at every archimedean place $v\mid\infty$ we have $\max(1,|\det A|_v)\le t!\prod_{i,j}\max(1,|\alpha_{ij}|_v)$ and at every finite place $v\nmid\infty$ we have $\max(1,|\det A|_v)\le\prod_{i,j}\max(1,|\alpha_{ij}|_v)$; summing normalized local weights $[\widetilde L_v:\Q_v]/[\widetilde L:\Q]$ yields
\begin{equation}\label{eq:weil-det}
  h(\det A)\le\log(t!)+\sum_{i=1}^t\sum_{j=1}^t h(\alpha_{ij}),
\end{equation}
independent of $[\widetilde L:\Q]$.

(1) On $\cone_{\theta_\Lambda^{\boxtimes 2}}(X\times X)$ with $z_{i,j}=x_iy_j$, the linear equations $z_{i,j}-c_j z_{i,j_0}=0$ ($1\le i,j\le r_\theta$) cut out $X\times(\Gamma'\cdot J_0')$ over $K$ since $0\notin\cone_{\theta_\Lambda}(X)$, while substituting $x_i\mapsto z_{i,j_0}$ into the homogeneous components of the defining polynomials of $V'$ cuts out $V'\times\{\tilde x_0\}$ in degree at most $\max(\delta,1)$.

Over integers of sizes $b_V,b_0$ with algebraic parameters $\eta_V,\eta_0$ annihilated by nonzero $P_V,P_0\in\Z[T]$ of sizes at most $b_V,b_0$, replace $P_V,P_0$ by their primitive irreducible factors $p_V,p_0\in\Z[T]$ annihilating $\eta_V,\eta_0$ (degrees $d_V\le b_V$, $d_0\le b_0$). By Mahler's measure inequality, $M(p_V)\le M(P_V)\le\|P_V\|_2\le\sqrt{b_V+1}\,b_V$, so $h(\eta_V)\le\log(\sqrt{b_V+1}\,b_V)$ and $h(\eta_0)\le\log(\sqrt{b_0+1}\,b_0)$. Because there are fewer than $b_V^2 b_0^2$ forbidden ratios among the distinct Galois conjugates of $\eta_V$ and $\eta_0$, some integer $0\le\ell\le b_V^2 b_0^2$ yields a primitive element $\eta:=\eta_V+\ell\eta_0$ for $\Q(\eta_V,\eta_0)$ of degree $d:=[\Q(\eta):\Q]\le b_V b_0$ and logarithmic Weil height
\[
  h(\eta)\le H_\eta:=\log\bigl(2(b_V^2 b_0^2+1)\sqrt{(b_V+1)(b_0+1)}\,b_V b_0\bigr).
\]
Its primitive minimal polynomial $p_\eta\in\Z[T]$ has degree $d\le d^*:=b_V b_0$ and coefficients bounded by $2^d M(p_\eta)\le 2^{d^*} e^{d^* H_\eta}$. Applying Cram\'er's rule and~\eqref{eq:weil-det} to the $d\times d$ Galois Vandermonde system $\sum_{k=0}^{d-1}\alpha_k(\eta^{(i)})^k=\eta_0^{(i)}$ ($1\le i\le d$, noting $h((\eta^{(i)})^k)\le k H_\eta$) yields $\alpha_k\in\Q$ with $\log H_\Q(\alpha_k)=h(\alpha_k)\le 2\log(d!)+2d^3 H_\eta$, hence $H_\Q(\alpha_k)\le(d^*!)^2 e^{2(d^*)^3 H_\eta}=:H_\alpha$. Clearing the common denominator $D_0:=\prod_{k=0}^{d-1}\operatorname{denom}(\alpha_k)\le H_\alpha^{d^*}$ gives $\eta_0=Q_0(\eta)/D_0$ ($\deg Q_0\le d-1<d^*$, $\|Q_0\|_\infty\le H_\alpha^{d^*+1}$) and $\eta_V=\eta-\ell\eta_0=Q_V(\eta)/D_0$ ($\deg Q_V\le\max(1,d-1)\le d^*$, $\|Q_V\|_\infty\le(b_V^2 b_0^2+1)H_\alpha^{d^*+1}=:U$, where $U$ dominates $D_0$, $\|Q_0\|_\infty$, and $\|Q_V\|_\infty$). Since $B_j(\eta_0)\neq 0$, multiplying $z_{i,j}-c_j z_{i,j_0}=0$ by $B_j(\eta_0)$ gives the equivalent polynomial equations $B_j(\eta_0)z_{i,j}-A_j(\eta_0)z_{i,j_0}=0$. Substituting $\eta_V=Q_V(\eta)/D_0$ into the $x$-homogeneous components of $V'$'s defining equations (via $x_i\mapsto z_{i,j_0}$) and $\eta_0=Q_0(\eta)/D_0$ into $B_j(\eta_0)z_{i,j}-A_j(\eta_0)z_{i,j_0}=0$, and clearing $D_0^{b^*}$ ($b^*:=\max(b_V,b_0)$), cuts out $V'\times\{\tilde x_0\}$ over $\eta$ with explicit size bound depending only on $(b_V,b_0)$:
\[
  b_{\mathrm{pe}}(b_V,b_0):=\left\lceil\max\Bigl(b^*(d^*+1),\;2^{d^*} e^{d^* H_\eta},\;(b^*+1)b^*\bigl((d^*+2)U\bigr)^{b^*}\Bigr)\right\rceil.
\]

(2) Let $U=\spn_\Q(B_U)\le\cL_{Q,\Q}^{\oplus 2}$ witness $\comp(T)\le\omega'$ with $(J_x'',J_0'')\in D_U$, extracting a $\Q$-basis $B_U=\{a_1,\dots,a_q\}$ ($q\le 2n$) with $\|a_\beta\|_\infty\le\omega'$. By Proposition~\ref{prop:reductive}(2), $U=U^{\mathrm{ss}}\oplus\fz(U)$ orthogonally; brackets $[a,b]$ ($a,b\in B_U$) span $U^{\mathrm{ss}}$ with coordinate bound $C_W':=4n^2 s(\Lambda)(\omega')^2$, and Cram\'er's rule on the rank-$(q-\dim\fz(U))$ linear system $\sum_{\beta=1}^q c_\beta[a_\beta,a_\alpha]=0$ ($1\le\alpha\le q$) for $u=\sum_{\beta=1}^q c_\beta a_\beta\in\fz(U)$ yields an integral $\Q$-basis $B_{\fz}$ of $\fz(U)$ with coordinate bound $H_{\fz}:=(2n)^{n+1}\omega'(C_W')^{2n}$. Write $(J_x'',J_0'')=(J_x''^{\mathrm{ss}},J_0''^{\mathrm{ss}})+(J_x''^{\mathrm{cen}},J_0''^{\mathrm{cen}})$.

\emph{Semisimple part:} Let $N_1^{\mathrm{ss}}:=U^{\mathrm{ss}}\cap(\cL_{Q,\Q}\oplus 0)$ and $U^{\mathrm{ss},\dagger}:=(N_1^{\mathrm{ss}})^\perp\cap U^{\mathrm{ss}}$ (orthogonal with respect to the integer Killing matrix $\kappa_{\cL_Q}$, whose entries are at most $n^2 s(\Lambda)^2$). Then $U^{\mathrm{ss}}=N_1^{\mathrm{ss}}\oplus U^{\mathrm{ss},\dagger}$ orthogonally with $\pr_2:U^{\mathrm{ss},\dagger}\xrightarrow{\sim}U_2^{\mathrm{ss}}:=\pr_2(U^{\mathrm{ss}})$. Since $J_0''\in U_{2,\R}$ ($U_2:=\pr_2(U)$), we have $\dim_\C X_{U_2}^+\ge d_0$, while $\dim_\C X_{N_1^{\mathrm{ss}}}^++\dim_\C X_{U_2}^+=\dim_\C D_U=\dim T=d_0$, forcing $\dim_\C X_{N_1^{\mathrm{ss}}}^+=0$. Hence $\ad(J_{N_1}^{\mathrm{ss}})=0$ on the centerless algebra $N_{1,\R}^{\mathrm{ss}}$, forcing $J_{N_1}^{\mathrm{ss}}=0$, and $-\kappa_{\cL_Q}(X,X)=-\kappa_{\cL_Q}(X,(1+2\ad(J)^2)X)>0$ on $N_{1,\R}^{\mathrm{ss}}\setminus\{0\}$ confirms $N_1^{\mathrm{ss}}$ is compact. Applying the exact centroid-stripping construction of Lemma~\ref{lem:strip} Step~2 in $\cL_Q\cong\Z^n$ coordinates to a basis $W_1,\dots,W_{d_{\mathrm{ss}}}$ of $U_2^{\mathrm{ss}}$ (drawn from $\pr_2([a,b])$, bound $C_W'$) produces an integral centroid $\Q$-basis $\Phi_1,\dots,\Phi_p\in M_{d_{\mathrm{ss}}}(\Z)$ of bound $B_{\cZ}'$ (explicit polynomial in $(s(\Lambda),\omega')$), a Schwartz--Zippel separating $\Phi_*$ ($\|\Phi_*\|_\infty\le n^3 B_{\cZ}'$), coprime monic factors $F_{\mathrm{nc}}(t)F_{\mathrm{cpt}}(t)\in\Z[t]$, and an integer spanning set $Y_i:=F_{\mathrm{cpt}}(\Phi_*)(W_i)\in U_2^{\mathrm{nc}}\cap\Z^n$ of $U(J_0'')^{\mathrm{ss}}=U_2^{\mathrm{nc}}$ (equal by Cartan $\fp$-equality and $\Aut(\C/\Q)$-transitivity, since $\dim_\C X_{U_2}^+=d_0=\dim_\C X_{U(J_0'')}^+$) with $\|Y_i\|_\infty\le(2n^5 B_{\cZ}')^{2n+1}$ (trivial if $d_{\mathrm{ss}}=0$). Extracting a maximal $\Q$-linearly independent subset gives an integral $\Q$-basis of $U(J_0'')^{\mathrm{ss}}$ of explicit polynomial height. Moreover, $N_1^{\mathrm{ss}}=\ker(\pr_2|_{U^{\mathrm{ss}}})$ and $U^{\mathrm{ss},\dagger}=(N_1^{\mathrm{ss}})^\perp\cap U^{\mathrm{ss}}$ both admit integral $\Q$-bases of explicit polynomial height by Cram\'er's rule (using $\kappa_{\cL_Q}$ entries $\le n^2 s(\Lambda)^2$), so solving $\pr_2|_{U^{\mathrm{ss},\dagger}}$ on each $Y_i$ via Cram\'er's rule defines $\psi^{\mathrm{ss}}:=\pr_1\circ(\pr_2|_{U^{\mathrm{ss},\dagger}})^{-1}$ with $\psi^{\mathrm{ss}}_\R(J_0''^{\mathrm{ss}})=J_x''^{\mathrm{ss}}$ and explicit polynomial rational height $H_\Q(\psi^{\mathrm{ss}}(Y_i))$.

\emph{Central part:} Extract integral $\Q$-bases $\{f_1,\dots,f_{r_1}\}$ of $\fz_1:=\pr_1(\fz(U))$ and $\{e_1,\dots,e_{t_2}\}$ of $\fz_2:=\pr_2(\fz(U))$ of bound $\le H_{\fz}$, and write $J_0''^{\mathrm{cen}}=\sum_{a=1}^{t_2}\lambda_a e_a$, $J_x''^{\mathrm{cen}}=\sum_{b=1}^{r_1}\mu_b f_b$. The commuting integer matrices $\ad(e_a)$ have entries $\le n s(\Lambda)H_{\fz}$, so their joint eigenvalues $\alpha_1,\dots,\alpha_n:\fz_2\to\Qbar$ are algebraic integers of logarithmic Weil height $\le\log(n^2 s(\Lambda)H_{\fz})$. Decomposing $\cL_{Q,\C}=\bigoplus_\iota(V_\iota\otimes M_\iota)$ into isotypic components for $(U_2^{\mathrm{ss}})_\C$ and diagonalizing $\ad(J_0''^{\mathrm{cen}})$ on each $M_\iota$ yields irreducible $(U_2^{\mathrm{ss}})_\C$-submodules $W_{\iota,\beta}$ on which $\ad(J_0''^{\mathrm{cen}})|_{W_{\iota,\beta}}=\gamma_{\iota,\beta}\id$ with $\gamma_{\iota,\beta}=\frac{1}{\dim V_\iota}\Tr(\ad(J_0'')|_{W_{\iota,\beta}})\in\frac{i}{\dim V_\iota}\Z\cap i[-1,1]$ (height $\le\log n$). Applying Cram\'er's rule and~\eqref{eq:weil-det} to an invertible $t_2\times t_2$ submatrix of $(\alpha_j(e_a))$ (and analogously on $\fz_1$ for $\mu_b$) gives explicitly
\[
  h(\lambda_a),\,h(\mu_b)\le H_*:=2\log(n!)+2n^2\log\bigl(n^2 s(\Lambda)H_{\fz}\bigr).
\]
Let $\widetilde L/\Q$ be the Galois closure of $\Q(\lambda_1,\dots,\lambda_{t_2},\mu_1,\dots,\mu_{r_1})$, and choose a maximal $\Q$-linearly independent subset $\{\lambda_{a_1},\dots,\lambda_{a_t}\}$. By Dedekind's lemma (nondegeneracy of the trace pairing on $\widetilde L/\Q$), there exist $\sigma_1,\dots,\sigma_t\in\Gal(\widetilde L/\Q)$ with $\Delta:=\det(\sigma_i(\lambda_{a_k}))_{1\le i,k\le t}\neq 0$. Solving $\lambda_a=\sum_{k=1}^t q_{a,k}\lambda_{a_k}$ ($q_{a,k}\in\Q$) by Cram\'er's rule and applying~\eqref{eq:weil-det} (using $h(\sigma_i(\alpha))=h(\alpha)$ and $\log H_\Q(p/q)=h(p/q)$) gives $\log H_\Q(q_{a,k})\le 2\log(n!)+2n^2 H_*$, hence
\[
  H_\Q(q_{a,k})\le(n!)^{4n^2+2}\bigl(n^2 s(\Lambda)H_{\fz}\bigr)^{4n^4}.
\]
Setting $\tilde e_k:=e_{a_k}+\sum_{a\notin\{a_k\}}q_{a,k}e_a\in\fz_2$ yields a $\Q$-basis of $\fz(U(J_0''))$ (minimality of $U(J_0'')$ gives $\fz(U(J_0''))\subseteq\spn_\Q(\tilde e_k)$, while strict inclusion would force a $\Q$-linear relation among $\{\lambda_{a_k}\}$) with cleared integer multiples $u_k^{\mathrm{cen}}:=D_k\tilde e_k\in\Z^n$ of explicit polynomial height in $(s(\Lambda),\omega')$.

Now use $\tilde x\in\cH_\Lambda(\tilde x_0)$: since $\tilde x=\Gamma'\cdot\phi_\R(J_0')$ for some $\phi\in\Aut_\Q(\cL_Q)^+$ and $J_x''=\gamma_1\phi_\R(J_0')$, $J_0''=\gamma_2 J_0'$ ($\gamma_1,\gamma_2\in\Gamma'$), the automorphism $\phi':=\gamma_1\circ\phi\circ\gamma_2^{-1}\in\Aut_\Q(\cL_Q)^+$ satisfies $\phi'_\R(J_0'')=J_x''$ and maps $U(J_0'')$ isomorphically onto $U(J_x'')$. In particular, $\dim_\C D_{U(J_x'')}=\dim_\C D_{U(J_0'')}=d_0=\dim T$. Letting $U_1:=\pr_1(U)=U_1^{\mathrm{ss}}\oplus\fz_1$, since $U(J_x'')\subseteq U_1$ and $\dim_\C D_{U_1}\le\dim T=d_0=\dim_\C D_{U(J_x'')}$, applying the exact same Cartan $\fp$-tangent-space and $\Aut(\C/\Q)$-transitivity argument to $U(J_x'')\subseteq U_1$ yields $U(J_x'')^{\mathrm{ss}}=U_1^{\mathrm{nc}}$ and $\fz(U(J_x''))\subseteq\fz_1$. Uniqueness of the reductive decomposition inside $U(J_x'')=U_1^{\mathrm{nc}}\oplus\fz(U(J_x''))\subseteq U_1^{\mathrm{ss}}\oplus\fz_1$ forces $\phi'_\R(J_0''^{\mathrm{cen}})=J_x''^{\mathrm{cen}}$. Expanding $\phi'(\tilde e_k)=\sum_{b=1}^{r_1}c_{b,k}f_b\in\fz_1$ ($c_{b,k}\in\Q$) in $\phi'_\R(\sum_{k=1}^t\lambda_{a_k}\tilde e_k)=\sum_{b=1}^{r_1}\mu_b f_b$ gives $\sum_{k=1}^t c_{b,k}\lambda_{a_k}=\mu_b$ for each $1\le b\le r_1$; applying Cram\'er's rule and~\eqref{eq:weil-det} to the same invertible $t\times t$ matrix $(\sigma_i(\lambda_{a_k}))$ gives the identical explicit polynomial bound $H_\Q(c_{b,k})\le(n!)^{4n^2+2}(n^2 s(\Lambda)H_{\fz})^{4n^4}$. Because $\psi^{\mathrm{ss}}(U_2^{\mathrm{nc}})\subseteq U_1^{\mathrm{ss}}$ and $\phi'(\fz(U(J_0'')))=\fz(U(J_x''))\subseteq\fz_1$ with $[U_1^{\mathrm{ss}},\fz_1]=0$, the direct sum $\psi:=\psi^{\mathrm{ss}}|_{U(J_0'')^{\mathrm{ss}}}\oplus\phi'|_{\fz(U(J_0''))}$ is a $\Q$-Lie homomorphism $U(J_0'')\to\cL_{Q,\Q}$ with $\psi_\R(J_0'')=J_x''$. Combining the semisimple integral $\Q$-basis of $U(J_0'')^{\mathrm{ss}}$ with $\{u_1^{\mathrm{cen}},\dots,u_t^{\mathrm{cen}}\}$ gives $\{u_1,\dots,u_q\}$ and $\psi$ obeying~\eqref{eq:recon-bound} with explicit polynomial constants $C_0(n,s(\Lambda)),E_0(n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:orth-hecke}]
Let $V':=\pi^{-1}(V)\subseteq\cF_\Lambda(3)$ and pick a lift $\tilde x_0=\Gamma'\cdot J_0'\in\cF_\Lambda(3)$ of $x_0=\Gamma_\Lambda\cdot J_0'$. Since $V'$ is $\Gamma_\Lambda$-saturated, $\pi(V'\cap\cH_\Lambda(\tilde x_0))=V\cap\cH_\Lambda(x_0)$ and $\pi(\overline{V'\cap\cH_\Lambda(\tilde x_0)}^{\mathrm{Zar}})=\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}}$, so $\#\Irr(\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}})\le\#\Irr(\overline{V'\cap\cH_\Lambda(\tilde x_0)}^{\mathrm{Zar}})$ and every weakly special component on $\cF_\Lambda(3)$ projects to a weakly special subvariety of $\cF_\Lambda$.

\emph{Part~(1).} By Lemma~\ref{lem:defect}(3), $\overline{V'\cap\cH_\Lambda(\tilde x_0)}^{\mathrm{Zar}}$ is the finite union of weakly special $W\subseteq V'$ with $W\times\{\tilde x_0\}\in\Opt(V'\times\{\tilde x_0\})$ of defect $d_0$ meeting $\cH_\Lambda(\tilde x_0)$. If $V$ is cut out in canonical weight at most $\delta_0$ over $\C$ (trivial if $\delta_0=0$ since bounded invariant functions on $X$ are constant on $\overline{\cF_\Lambda}$), then using the weight-$k$ ($k\le R_\Lambda$) model $\theta_\Lambda$ with normalized coordinates $c=\theta_\Lambda(B_0)$ ($c_{j_0}=1$), the linear forms $c_{j_0}\theta^{\boxtimes 2}_{(i,j)}-c_j\theta^{\boxtimes 2}_{(i,j_0)}$ and exterior products $f^k\otimes\theta_{j_0}^{k_f}$ cut out $V'\times\{\tilde x_0\}$ on $(\cL_Q^{\oplus 2},J_0^{\oplus 2},\Gamma'\times\Gamma')$ in weight at most $R_\Lambda\max(\delta_0,1)$. Applying Theorem~\ref{thm:zp}(2) with Lemma~\ref{lem:segre} yields~\eqref{eq:hecke-weight}.

\emph{Parts~(2a)--(2b) and~(3).} Applying Theorem~\ref{thm:zp}(4) at level $M=3$ and size $R_2(\Lambda)$ to the Segre model $\theta_\Lambda^{\boxtimes 2}$ of Lemma~\ref{lem:segre} yields $\xi\in\Qbar$ of size at most $A(R_2(\Lambda))$ obeying the model bound and optimal heights bound with $\kappa_{\mathrm{mod}}(\Lambda)=A(A(R_2(\Lambda)))$ and $c_1(\Lambda,b)=A^{\circ 12}(b+R_2(\Lambda))$. By Proposition~\ref{prop:fg-degree}, $\deg_{\mathrm{fg}}(K(\xi))\le A(R_2(\Lambda))D$; combining Lemma~\ref{lem:hecke-recon}(1) with Theorem~\ref{thm:zp}(4) yields $N\le\widetilde{C}_1(\Lambda,\delta,e)\,D^{1/e}$ and, for every isolated point $x\in V\cap\cH_\Lambda(x_0)$ lifting to $\tilde x\in V'\cap\cH_\Lambda(\tilde x_0)$, $\{(\tilde x,\tilde x_0)\}\in\Opt(V'\times\{\tilde x_0\})$ of defect $d_0$ (if strictly contained in a larger defect-$d_0$ optimal $W\times\{\tilde x_0\}$, then by Lemma~\ref{lem:defect}(3) $\pi(W)$ would be a positive-dimensional irreducible subset of $\overline{V\cap\cH_\Lambda(x_0)}^{\mathrm{Zar}}$ containing $x$, contradicting isolation). Hence $\comp(T)\le\omega_1=(\widetilde{C}_1(\Lambda,\delta,1)\,D)^{\kappa_{\mathrm{mod}}(\Lambda)}$, and Lemma~\ref{lem:hecke-recon}(2) gives~\eqref{eq:hecke-psi-ht}. Over integers of sizes $b_V,b_0$, Lemma~\ref{lem:hecke-recon}(1) and optimal heights of Theorem~\ref{thm:zp}(4) applied to Segre cone vectors $y\otimes c$ ($z_{(i,j_0)}/z_{(j,j_0)}=y_i/y_j$) prove~(3) for every level-$3$ lift $\tilde x\in V'\cap\cH_\Lambda(\tilde x_0)$ with $\pi(\tilde x)=x$ (note that since $\Gamma_\Lambda=\Ad(\widetilde{\OO}^+(\Lambda))\subseteq\Ad(\GO^+(\Lambda_\Q))$, every level-$3$ lift $\tilde x\in\pi^{-1}(x)$ of any $x\in V\cap\cH_\Lambda(x_0)$ automatically lies in $V'\cap\cH_\Lambda(\tilde x_0)$).

\emph{Part~(2c) \textup{(}Hodge-generic integral Hodge-similitude matrix bound\textup{)}.} Suppose $x_0$ is Hodge-generic ($U(J_0')=\cL_{Q,\Q}$), and let $x=[\Ad(g_0)(J_0')]\in V\cap\cH_\Lambda(x_0)$ ($g_0\in\GO^+(\Lambda_\Q)$) be isolated, lifting to $\tilde x=\Gamma'\cdot J_x'$ ($J_x':=\Ad(g_0)(J_0')$). Then $T=\langle\{(\tilde x,\tilde x_0)\}\rangle_{\mathrm{sp}}$ is the $m$-dimensional graph special subvariety $T_{g_0}=(\Gamma'\times\Gamma')\cdot D_{U_{g_0}}$, where $U_{g_0}=\{(\Ad(g_0)u,u):u\in\cL_{Q,\Q}\}$. Let $U\le\cL_{Q,\Q}^{\oplus 2}$ witness $\comp(T_{g_0})\le\omega_1$. Since $(\tilde x,\tilde x_0)\in(\Gamma'\times\Gamma')\cdot D_U$, there exist $\gamma_1,\gamma_2\in\Gamma'$ (lifting to $\tilde\gamma_1,\tilde\gamma_2\in\widetilde{\OO}^+(\Lambda)$) such that the lifts $J_x'':=\gamma_1 J_x'$ and $J_0'':=\gamma_2 J_0'$ satisfy $(J_x'',J_0'')\in D_U$. Put $g_0'':=\tilde\gamma_1 g_0\tilde\gamma_2^{-1}\in\GO^+(\Lambda_\Q)$, so $J_x''=\Ad(g_0'')(J_0'')$ and $U(J_0'')=\cL_{Q,\Q}$. Minimality of the diagonal graph $U_{g_0''}:=\{(\Ad(g_0'')u,u):u\in\cL_{Q,\Q}\}$ gives $U_{g_0''}\subseteq U$. Because $\cL_{Q,\Q}\cong\mathfrak{so}(Q)_\Q$ is simple ($r\ge 5$), $U_{g_0''}$ is a \emph{maximal proper Lie subalgebra} of $\cL_{Q,\Q}^{\oplus 2}$: any strictly larger subalgebra projects onto both factors and contains a nonzero $(v,0)$, whose bracket with $U_{g_0''}$ generates $\cL_{Q,\Q}\oplus 0$ and hence all of $\cL_{Q,\Q}^{\oplus 2}$. Since $\dim T_{g_0}=m<2m$, $U\subsetneq\cL_{Q,\Q}^{\oplus 2}$, forcing $U=U_{g_0''}$ identically (with zero compact-factor ambiguity).

Pick an integral $\Q$-basis $(Y_1,X_1),\dots,(Y_n,X_n)\in\cL_Q\oplus\cL_Q$ of $U_{g_0''}$ with $\{X_{ab}\}$-coordinates at most $\omega_1$, so $\|X_\alpha\|_\infty,\|Y_\alpha\|_\infty\le r\|Q\|_\infty\omega_1$, and consider the homogeneous linear intertwining system in $g\in M_r(\Q)$:
\begin{equation}\label{eq:intertwine}
  g X_\alpha - Y_\alpha g = 0 \qquad (1\le\alpha\le n).
\end{equation}
Since $g_0''$ solves~\eqref{eq:intertwine} and the standard representation $\Lambda_\C$ of $\mathfrak{so}(Q)_\C$ ($r\ge 5$) is irreducible, Schur's lemma forces the solution space of~\eqref{eq:intertwine} to be the $1$-dimensional line $\Q\cdot g_0''$; hence every nonzero solution lies in $\GO^+(\Lambda_\Q)$. The coefficient matrix of~\eqref{eq:intertwine} in the $r^2$ entries of $g$ has rank $r^2-1$ and entries at most $2r\|Q\|_\infty\omega_1$. Cram\'er's rule on an invertible $(r^2-1)\times(r^2-1)$ minor produces a nonzero integral matrix $g\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ with $\|g\|_\infty\le(r^2-1)^{(r^2-1)/2}(2r\|Q\|_\infty\omega_1)^{r^2-1}$. Picking any entry $Q_{uv}\neq 0$, the multiplier $\lambda(g)=(g^\top Qg)_{uv}/Q_{uv}\in\Q_{>0}$ has denominator dividing $|Q_{uv}|\le\|Q\|_\infty$ and numerator at most $r^2\|Q\|_\infty\|g\|_\infty^2$. Setting $g':=|Q_{uv}|g\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ yields $x=[\Ad(g')(J_0'')]$ with
\begin{equation}\label{eq:simil-bound}
  \|g'\|_\infty\le\|Q\|_\infty(r^2-1)^{(r^2-1)/2}\bigl(2r\|Q\|_\infty\omega_1\bigr)^{r^2-1},\qquad
  \lambda(g')\le r^2\|Q\|_\infty^2(r^2-1)^{r^2-1}\bigl(2r\|Q\|_\infty\omega_1\bigr)^{2(r^2-1)},
\end{equation}
both explicitly polynomial in $(\|Q\|_\infty,\omega_1)$ at fixed rank $r$, and hence explicitly polynomial in $D$ for any fixed lattice $(\Lambda,Q)$ and defining degree $\delta$.
\end{proof}

\section{Discussion}\label{sec:discussion}

Based on Theorem~\ref{thm:zp}, the explicit orthogonal Lie-lattice construction of Section~\ref{sec:orth-engine} and the compact-factor stripping engine of Lemma~\ref{lem:strip} show that effective pure Shimura Zilber--Pink yields uniform and effective unlikely-intersection bounds across quasi-polarized K3 surfaces $\cF_{2d}$, $\mathrm{K3}^{[t]}$-type hyperk\"ahler manifolds, smooth cubic fourfolds $\cC$, and arbitrary signature-$(2,m)$ orthogonal Shimura varieties ($m\ge 3$) without Kuga--Satake descent or Colmez formulas beyond Theorem~\ref{thm:zp}. Three structural features of our approach merit emphasis: compact-factor stripping removes the intrinsic ambiguity between witnessing subalgebras in $\comp(S)\le\omega$ and minimal Hodge \textup{(}special Mumford--Tate\textup{)} algebras by discarding extraneous compact $\Q$-simple ideals; Zarhin's classification converts Picard-rank jumps ($\Delta\rho\ge k+1$ when $S_V=\NL_{\Lambda_0}$) and endomorphism enlargements ($\codim_{S_V}(S_x)\ge k+1$, in particular every point with $E(x)\neq\Q$ along a curve $C$ with $S_C=\NL_{\Lambda_0}$ and $m_0\ge 3$) directly into special-subvariety dimension drops; and on $\cL_Q^{\oplus 2}$, simplicity of $\mathfrak{so}(Q)_\Q$ forces the graph of a Hodge-generic similitude to be a maximal proper subalgebra, giving explicit polynomial integral similitude matrices directly via Schur's lemma and Cram\'er's rule.

At the same time, three natural boundaries stand out from Theorems~\ref{thm:picard}--\ref{thm:orth-hecke}. First, the ambient constants $C_\Lambda(\delta,e)$ and $c_\Lambda(b)$ inherited from Theorem~\ref{thm:zp}(2)--(4) remain at Ackermann and iterated-tower scale in the polarization degree $2d$ and degree $\delta$, far above the polynomial or single-exponential bounds expected for concrete families of K3 surfaces and cubic fourfolds. Second, Theorem~\ref{thm:orth-hecke}(2c) delivers an explicit polynomial integral Hodge-similitude matrix $g'\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ when $x_0$ is Hodge-generic; for a non-generic basepoint $x_0$ and an isolated orbit point $x\in V\cap\cH_\Lambda(x_0)$, an ambient rational similitude $g\in\GO^+(\Lambda_\Q)$ already exists by definition of $\cH_\Lambda(x_0)$ (and by minimality of $U(J_0'')$, the bounded-height realizing Lie homomorphism $\psi:U(J_0'')\to\cL_{Q,\Q}$ of Lemma~\ref{lem:hecke-recon}(2) agrees with $\Ad(g)|_{U(J_0'')}$), so the unresolved problem is quantitative: finding a realizing ambient integral similitude $g'\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ whose matrix entries and multiplier are bounded polynomially in $D$ when $U(J_0'')\subsetneq\cL_{Q,\Q}$. Third, Theorem~\ref{thm:cm-k3} operates inside any proper subvariety $V\subsetneq\cF_{2d}$ at fixed polarization degree $2d$, whereas Orr and Skorobogatov's ineffective finiteness~\cite{OrrSkorobogatov2018} spans all polarization degrees simultaneously. These three limitations directly motivate the following open problems:

\begin{question}\label{q:open}
\begin{enumerate}[leftmargin=2em]
  \item Can the Ackermann and iterated-tower constants inherited from Theorem~\ref{thm:zp} in Theorems~\ref{thm:picard}--\ref{thm:orth-hecke} be replaced by explicit polynomial or single-exponential bounds in $(d,\delta,b)$ for standard orthogonal families \textup{(}such as $\cF_{2d}$ and $\cC$\textup{)}?
  \item Given a non-generic basepoint $x_0\in\cF_\Lambda(\C)$ and an isolated point $x\in V\cap\cH_\Lambda(x_0)$, can one quantitatively upgrade the bounded-height realizing Lie homomorphism $\psi:U(J_0'')\to\cL_{Q,\Q}$ of Lemma~\ref{lem:hecke-recon}(2) to an ambient integral Hodge similitude $g'\in M_r(\Z)\cap\GO^+(\Lambda_\Q)$ whose matrix entries and multiplier are bounded polynomially in $D$ at fixed $\Lambda$?
  \item Can the effective discriminant and height bounds of Theorem~\ref{thm:cm-k3} be upgraded to an effective version of Orr--Skorobogatov finiteness~\cite{OrrSkorobogatov2018} uniform across all polarization degrees $2d$ for CM K3 surfaces over number fields of degree at most $D$?
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{The statements used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:zp} transcribes the pure Shimura Lean~4 statements from \texttt{ZilberPinkConjecture.lean} and \texttt{ZilberPinkHeights.lean} in \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026} (none of the mixed Shimura statements in those files are used here). We quote the 7~December~2026 version verbatim, omitting imports, options, mixed-Shimura namespaces, and blank lines, with long lines wrapped for printing. The archive and files have the following hashes:
{\scriptsize\[
\begin{array}{ll}
\text{SHA-256, \texttt{statements\_only.tar.gz}:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{ZilberPinkConjecture.lean}:} & \texttt{fa4fd446b09906737190f4ff509ba024},\\
\text{MD5, \texttt{ZilberPinkHeights.lean}:} & \texttt{6ed22571b337760dc0ea0bae755ce893}.
\end{array}
\]}

\subsection*{From \texttt{ZilberPinkConjecture.lean} (\texttt{PureShimura} and \texttt{PureShimuraBounds})}
\begin{Verbatim}[fontsize=\fontsize{6.6}{7.4}\selectfont,commandchars=\@\#\$]
structure LieLattice (n : ℕ) where
  c : Fin n → Matrix (Fin n) (Fin n) ℤ
  alt : ∀ i j k, c i k j = - c j k i
  jac : ∀ i j, c i * c j - c j * c i = ∑ k, c i k j • c k
def adjointMatrix (R : Type) [CommRing R] (x : Fin n → R) :
    Matrix (Fin n) (Fin n) R :=
  ∑ i, x i • (L.c i).map (Int.cast : ℤ → R)
def killingMatrix (R : Type) [CommRing R] : Matrix (Fin n) (Fin n) R :=
  Matrix.of fun i j => (((L.c i * L.c j).trace : ℤ) : R)
def periodPoints : Set (Fin n → ℝ) :=
  {J | adjointMatrix L ℝ J ^ 3 = - adjointMatrix L ℝ J ∧
    (-(killingMatrix L ℝ * (1 + (2 : ℝ) • adjointMatrix L ℝ J ^ 2))).PosDef}
def hermitianDomain : Set (Fin n → ℝ) := connectedComponentIn (periodPoints L) J₀
def complexDimension : ℕ := (adjointMatrix L ℝ J₀).rank / 2
abbrev FrameMatrix := Fin n → Fin (complexDimension L J₀) → ℂ
def IsFrame (J : Fin n → ℝ) (B : FrameMatrix L J₀) : Prop :=
  J ∈ hermitianDomain L J₀ ∧
  (adjointMatrix L ℝ J).map ofReal * Matrix.of B = I • Matrix.of B ∧
  (Matrix.of B).rank = complexDimension L J₀
def arithmeticAction (γ : GL (Fin n) ℤ) (J : Fin n → ℝ) : Fin n → ℝ :=
  (γ.1.map (Int.cast : ℤ → ℝ)) *ᵥ J
def IsAut (γ : GL (Fin n) ℤ) : Prop :=
  (∀ x, γ.1 * adjointMatrix L ℤ x = adjointMatrix L ℤ (γ.1 *ᵥ x) * γ.1) ∧
  arithmeticAction γ '' hermitianDomain L J₀ = hermitianDomain L J₀
def Arithmetic (Γ : Subgroup (GL (Fin n) ℤ)) : Prop :=
  (∀ γ ∈ Γ, IsAut L J₀ γ) ∧ ∃ T : Set (GL (Fin n) ℤ), T.Finite ∧
    ∀ γ, IsAut L J₀ γ → ∃ t ∈ T, t⁻¹ * γ ∈ Γ
structure IsForm (k : ℕ) (f : FrameMatrix L J₀ → ℂ) : Prop where
  holo : AnalyticOn ℂ f {B | ∃ J, IsFrame L J₀ J B}
  wt : ∀ J B, IsFrame L J₀ J B →
    ∀ g : Matrix (Fin (complexDimension L J₀)) (Fin (complexDimension L J₀)) ℂ,
    g.det ≠ 0 → f (Matrix.of B * g) * g.det ^ k = f B
  inv : ∀ γ ∈ Γ, ∀ J B, IsFrame L J₀ J B →
    f (γ.1.map (Int.cast : ℤ → ℂ) * Matrix.of B) = f B
  bdd : ∃ C : ℝ, ∀ J B, IsFrame L J₀ J B →
    ‖f B‖ ^ 2 * ‖((Matrix.of B)ᴴ * killingMatrix L ℂ * Matrix.of B).det‖ ^ k ≤ C
def Closed (W : Set (Fin n → ℝ)) : Prop :=
  ∃ T : Set (FrameMatrix L J₀ → ℂ), (∀ f ∈ T, ∃ k, IsForm L J₀ Γ k f) ∧
    W = {J ∈ hermitianDomain L J₀ | ∀ f ∈ T, ∀ B, IsFrame L J₀ J B → f B = 0}
def Subvariety (W : Set (Fin n → ℝ)) : Prop :=
  Closed L J₀ Γ W ∧ W.Nonempty ∧
    ∀ A B, Closed L J₀ Γ A → Closed L J₀ Γ B → W ⊆ A ∪ B → W ⊆ A ∨ W ⊆ B
def chains (W : Set (Fin n → ℝ)) : Set ℕ :=
  {m | ∃ c : Fin (m + 1) → Set (Fin n → ℝ), StrictMono c ∧
    ∀ i, Subvariety L J₀ Γ (c i) ∧ c i ⊆ W}
def krullDimension (W : Set (Fin n → ℝ)) : ℕ := sSup (chains L J₀ Γ W)
def domain (U : Submodule ℚ (Fin n → ℚ)) : Set (Fin n → ℝ) :=
  {J ∈ hermitianDomain L J₀ | J ∈ Submodule.span ℝ
    ((fun (x : Fin n → ℚ) (i : Fin n) => (x i : ℝ)) '' (U : Set (Fin n → ℚ)))}
def Special (S : Set (Fin n → ℝ)) : Prop :=
  ∃ U : Submodule ℚ (Fin n → ℚ),
    (∀ x ∈ U, ∀ y ∈ U, adjointMatrix L ℚ x *ᵥ y ∈ U) ∧
    (domain L J₀ U).Nonempty ∧
    S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def defect (W : Set (Fin n → ℝ)) : ℤ :=
  (sInf {m | ∃ S, Special L J₀ Γ S ∧ W ⊆ S ∧ krullDimension L J₀ Γ S = m} : ℕ)
    - (krullDimension L J₀ Γ W : ℤ)
def Optimal (V W : Set (Fin n → ℝ)) : Prop :=
  Subvariety L J₀ Γ W ∧ W ⊆ V ∧
    ∀ W', Subvariety L J₀ Γ W' → W ⊂ W' → W' ⊆ V →
      defect L J₀ Γ W < defect L J₀ Γ W'
def Atypical (S V W : Set (Fin n → ℝ)) : Prop :=
  ∃ T, Special L J₀ Γ T ∧ T ⊆ S ∧
    Maximal (fun Y => Subvariety L J₀ Γ Y ∧ Y ⊆ V ∩ T) W ∧
    krullDimension L J₀ Γ V + krullDimension L J₀ Γ T <
      krullDimension L J₀ Γ W + krullDimension L J₀ Γ S
def AtypFinite : Prop :=
  ∀ S V, Special L J₀ Γ S → Subvariety L J₀ Γ V → V ⊆ S →
    ∃ @ensuremath#@mathcal#Q$$ : Set (Set (Fin n → ℝ)), @ensuremath#@mathcal#Q$$.Finite ∧
    (∀ Q ∈ @ensuremath#@mathcal#Q$$, Atypical L J₀ Γ S V Q) ∧
    ∀ W, Atypical L J₀ Γ S V W → ∃ Q ∈ @ensuremath#@mathcal#Q$$, W ⊆ Q
def WellDefined : Prop :=
  (∀ J ∈ hermitianDomain L J₀,
    Subvariety L J₀ Γ {J' | ∃ γ ∈ Γ, J' = arithmeticAction γ J}) ∧
  (∀ S, Special L J₀ Γ S → Subvariety L J₀ Γ S) ∧
  IsGreatest (chains L J₀ Γ (hermitianDomain L J₀)) (complexDimension L J₀) ∧
  ∀ W, Subvariety L J₀ Γ W → ∃ S, IsLeast {S | Special L J₀ Γ S ∧ W ⊆ S} S
def ZilberPink : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (Γ : Subgroup (GL (Fin n) ℤ)),
    J₀ ∈ periodPoints L → Arithmetic L J₀ Γ →
      WellDefined L J₀ Γ ∧
      (∀ V, Subvariety L J₀ Γ V → {W | Optimal L J₀ Γ V W}.Finite) ∧
      AtypFinite L J₀ Γ

def Small (s : ℕ) : Prop := n ≤ s ∧ ∀ i j k, |L.c i j k| ≤ s
def Index (s : ℕ) : Prop := (∀ γ ∈ Γ, IsAut L J₀ γ) ∧
  ∃ T : Finset (GL (Fin n) ℤ), T.card ≤ s ∧
    ∀ γ, IsAut L J₀ γ → ∃ t ∈ T, t⁻¹ * γ ∈ Γ
def Comp (W Z : Set (Fin n → ℝ)) : Prop :=
  Maximal (fun Y => Subvariety L J₀ Γ Y ∧ Y ⊆ Z) W
def CutOutInWeight (δ : ℕ) (V : Set (Fin n → ℝ)) : Prop :=
  ∃ T : Set (FrameMatrix L J₀ → ℂ), (∀ f ∈ T, ∃ k ≤ δ, IsForm L J₀ Γ k f) ∧
    V = {J ∈ hermitianDomain L J₀ | ∀ f ∈ T, ∀ B, IsFrame L J₀ J B → f B = 0}
def OptimalBound (C : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → (∃ δ, CutOutInWeight L J₀ Γ δ V) ∧
    ∀ δ, CutOutInWeight L J₀ Γ δ V →
      {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ C δ ∧
      ∀ W, Optimal L J₀ Γ V W → ∃ Z, CutOutInWeight L J₀ Γ (C δ) Z ∧ Comp L J₀ Γ W Z
def EffectiveBound : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ)
    (Γ : Subgroup (GL (Fin n) ℤ)) (s : ℕ),
    J₀ ∈ periodPoints L → Small L s → Index L J₀ Γ s →
      OptimalBound L J₀ Γ fun δ => ack 22 (δ + s + 1)
\end{Verbatim}

\subsection*{From \texttt{ZilberPinkHeights.lean} (\texttt{PureShimuraBounds})}
\begin{Verbatim}[fontsize=\fontsize{6.6}{7.4}\selectfont,commandchars=\@\#\$]
def iteratedTower : ℕ → ℕ → ℕ
  | 0, x => x
  | k + 1, x => 2 ^ iteratedTower k x
def congruenceSubgroup (M : ℕ) : Subgroup (GL (Fin n) ℤ) :=
  Subgroup.closure {γ | IsAut L J₀ γ ∧ ∀ i j, (M : ℤ) ∣ (γ.1 - 1) i j}
def SizeAtMost {κ : Type} (R : ℕ) (P : MvPolynomial κ ℤ) : Prop :=
  P.totalDegree ≤ R ∧ ∀ m, |P.coeff m| ≤ R
def cone (W : Set (Fin n → ℝ)) : Set (Fin r → ℂ) :=
  {x | ∃ J ∈ W, ∃ B, IsFrame L J₀ J B ∧ ∃ s : ℂ, s ≠ 0 ∧ x = fun i => s * θ i B}
def CutOutOverField (K : Set ℂ) (δ : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  ∃ @ensuremath#@mathcal#G$$ : Set (MvPolynomial (Fin r) ℂ),
    (∀ P ∈ @ensuremath#@mathcal#G$$, (P.totalDegree : ℝ) ≤ δ ∧ ∀ m, P.coeff m ∈ K) ∧
    V = {J ∈ hermitianDomain L J₀ | ∀ P ∈ @ensuremath#@mathcal#G$$, ∀ x ∈ cone L J₀ θ {J}, eval x P = 0}
def FinitelyGeneratedOfDegree (D : ℕ) (K : IntermediateField ℚ ℂ) : Prop :=
  ∃ (m : ℕ) (t : Fin m → ℂ)
    (K₀ : IntermediateField (IntermediateField.adjoin ℚ (Set.range t)) ℂ),
    AlgebraicIndependent ℚ t ∧
    FiniteDimensional (IntermediateField.adjoin ℚ (Set.range t)) K₀ ∧
    Module.finrank (IntermediateField.adjoin ℚ (Set.range t)) K₀ ≤ D ∧
    K₀.restrictScalars ℚ = K
def ComplexityAtMost (ω : ℝ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ A : Set (Fin n → ℤ), (∀ a ∈ A, ∀ i, (|a i| : ℝ) ≤ ω) ∧
    let U := Submodule.span ℚ ((fun (a : Fin n → ℤ) i => (a i : ℚ)) '' A)
    (∀ x ∈ U, ∀ y ∈ U, Matrix.mulVec (adjointMatrix L ℚ x) y ∈ U) ∧
    S = {J | ∃ γ ∈ Γ, ∃ J' ∈ domain L J₀ U, J = arithmeticAction γ J'}
def FewOptimal (K : Set ℂ) (ω ω' : ℝ) (V : Set (Fin n → ℝ)) : Prop :=
  {W | Optimal L J₀ Γ V W}.Finite ∧ ({W | Optimal L J₀ Γ V W}.ncard : ℝ) ≤ ω ∧
    ∀ W, Optimal L J₀ Γ V W →
      (∃ Z, CutOutOverField L J₀ θ K ω Z ∧ Comp L J₀ Γ W Z) ∧
      ∃ S, IsLeast {S | Special L J₀ Γ S ∧ W ⊆ S} S ∧ ComplexityAtMost L J₀ Γ ω' S
def ackermannBound (s : ℕ) : ℕ := ack 20 (s + 9)
def towerBound (n κ δ e : ℕ) : ℕ := iteratedTower (n ^ 2 + 99) (δ + e + κ)
def ForAllData
    (P : ∀ {n : ℕ} (_ : LieLattice n) (_ : Fin n → ℝ) (_ _ : ℕ), Prop) : Prop :=
  ∀ (n : ℕ) (L : LieLattice n) (J₀ : Fin n → ℝ) (M s : ℕ),
    J₀ ∈ periodPoints L → Small L s → 0 < M → 3 ∣ M → M ≤ s → P L J₀ M s
def CutOutOverIntegers (b : ℕ) (S : Set (Fin n → ℝ)) : Prop :=
  ∃ η : ℂ, (∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost b P ∧
    aeval (fun _ => η) P = 0) ∧
    ∃ @ensuremath#@mathcal#E$$ : Set (MvPolynomial (Option (Fin r)) ℤ), (∀ P ∈ @ensuremath#@mathcal#E$$, SizeAtMost b P) ∧
      S = {J ∈ hermitianDomain L J₀ |
        ∀ P ∈ @ensuremath#@mathcal#E$$, ∀ x ∈ cone L J₀ θ {J}, aeval (fun o => o.elim η x) P = 0}
structure ProjectiveModel (R : ℕ) (ζ : ℂ) : Prop where
  card : r ≤ R
  form : ∃ k, 0 < k ∧ k ≤ R ∧ (∀ i, IsForm L J₀ Γ k (θ i)) ∧
    ∀ j f, IsForm L J₀ Γ (k * j) f →
      ∀ x ∈ cone L J₀ θ (hermitianDomain L J₀),
      ∃ (e : ℕ) (P Q : MvPolynomial (Fin r) ℂ),
        P.IsHomogeneous (e + j) ∧ Q.IsHomogeneous e ∧ eval x Q ≠ 0 ∧
        ∀ J B, IsFrame L J₀ J B → f B * eval (θ · B) Q = eval (θ · B) P
  ne : 0 ∉ cone L J₀ θ (hermitianDomain L J₀)
  sep : ∀ J ∈ hermitianDomain L J₀, ∀ J' ∈ hermitianDomain L J₀,
    cone L J₀ θ {J} = cone L J₀ θ {J'} → ∃ γ ∈ Γ, J' = arithmeticAction γ J
  alg : ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost R P ∧
    aeval (fun _ => ζ) P = 0
  eqn : ∃ @ensuremath#@mathcal#E$$ @ensuremath#@mathcal#X$$ : Set (MvPolynomial (Option (Fin r)) ℤ),
    (∀ P ∈ @ensuremath#@mathcal#E$$ ∪ @ensuremath#@mathcal#X$$, SizeAtMost R P) ∧
    cone L J₀ θ (hermitianDomain L J₀) =
      {x | (∀ P ∈ @ensuremath#@mathcal#E$$, aeval (fun o => o.elim ζ x) P = 0) ∧
        ∃ P ∈ @ensuremath#@mathcal#X$$, aeval (fun o => o.elim ζ x) P ≠ 0}
def ModelBound (ζ : ℂ) (C : ℕ → ℕ → ℕ) (κ : ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V →
    (∃ (δ D : ℕ) (K : IntermediateField ℚ ℂ),
      FinitelyGeneratedOfDegree D K ∧ ζ ∈ K ∧ CutOutOverField L J₀ θ K δ V) ∧
    ∀ (δ D e : ℕ) (K : IntermediateField ℚ ℂ), 0 < e →
      FinitelyGeneratedOfDegree D K → ζ ∈ K → CutOutOverField L J₀ θ K δ V →
      FewOptimal L J₀ Γ θ K (C δ e * (D : ℝ) ^ (1 / (e : ℝ)))
        ((C δ 1 * D : ℝ) ^ κ) V
def OptimalHeights (c : ℕ → ℕ) : Prop :=
  ∀ V, Closed L J₀ Γ V → ∀ b, CutOutOverIntegers L J₀ θ b V →
    {W | Optimal L J₀ Γ V W}.Finite ∧ {W | Optimal L J₀ Γ V W}.ncard ≤ c b ∧
    ∀ W, Optimal L J₀ Γ V W → CutOutOverIntegers L J₀ θ (c b) W ∧
      (krullDimension L J₀ Γ W = 0 → ∀ x ∈ cone L J₀ θ W, ∀ i j,
        ∃ P : MvPolynomial Unit ℤ, P ≠ 0 ∧ SizeAtMost (c b) P ∧
          aeval (fun _ => x i / x j) P = 0)
def ModelHeights : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s →
    ∃ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ), ∃ ζ,
      ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M)
        (ackermannBound s) ζ ∧
      ModelBound L J₀ θ Γ ζ
        (towerBound n (ackermannBound (ackermannBound s)))
        (ackermannBound (ackermannBound s)) ∧
      OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
def AnyModelBounds : Prop :=
  ForAllData fun {n} L J₀ M s => ∀ Γ, Index L J₀ Γ s →
    ∀ (r : ℕ) (θ : Fin r → FrameMatrix L J₀ → ℂ) ζ,
      ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M) s ζ →
      ∃ ξ, ProjectiveModel L J₀ θ (Γ ⊓ congruenceSubgroup L J₀ M)
        (ackermannBound s) ξ ∧
      ModelBound L J₀ θ Γ ξ
        (towerBound n (ackermannBound (ackermannBound s)))
        (ackermannBound (ackermannBound s)) ∧
      OptimalHeights L J₀ θ Γ fun b => ackermannBound^[12] (b + s)
\end{Verbatim}

\end{document}